\documentclass[11pt,oneside,openany]{book}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[paperwidth=8.27in,paperheight=11.69in,inner=.9in,outer=.9in,top=.91in,bottom=.91in,headheight=15pt,headsep=18pt,footskip=30pt]{geometry}
\usepackage{xcolor,microtype,enumitem,booktabs,array,fancyhdr}
\definecolor{ink}{RGB}{24,46,66}
\definecolor{sea}{RGB}{0,93,93}
\definecolor{rust}{RGB}{174,78,32}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,pdfdisplaydoctitle,bookmarksnumbered]{hyperref}
\setlist{itemsep=3pt,topsep=6pt,leftmargin=*}
\allowdisplaybreaks[2]
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\thepage}}
\makeatletter
\def\@makechapterhead#1{\vspace*{7pt}{\parindent\z@\raggedright\normalfont
\ifnum\c@secnumdepth>\m@ne\if@mainmatter
{\sffamily\bfseries\color{sea}\large\@chapapp\ \thechapter\par}\vskip 10pt\fi\fi
{\color{ink}\huge\bfseries #1\par}\nobreak\vskip 22pt}}
\def\@makeschapterhead#1{{\parindent\z@\raggedright\color{ink}\huge\bfseries #1\par}\nobreak\vskip 22pt}
\makeatother
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{chapter}
\pdftrailerid{}
\hypersetup{pdftitle={The arithmetic of Shannon capacity and the delay of zero-error gains},pdfauthor={David Ganz},pdfsubject={Zero-error information theory},pdfkeywords={Shannon capacity, graph powers, algebraic numbers, zero-error codes, stopping times}}
\begin{document}
\frontmatter
\hypersetup{pageanchor=false}
\begin{titlepage}
\setlength{\parindent}{0pt}
{\sffamily\bfseries\color{sea} INFORMATION THEORY \quad / \quad GRAPH THEORY}\par
\vspace{16pt}{\color{sea}\hrule height 1.1pt}\vspace{19pt}
{\fontsize{25}{30}\selectfont\bfseries\color{ink}The arithmetic of Shannon capacity\\and the delay of zero-error gains\par}
\vspace{18pt}
{\large David Ganz}\hfill{\small 15 December 2026}\par
\vspace{3pt}{\small\color{sea}Contributor}\par
\vspace{19pt}{\sffamily\bfseries\color{sea}Abstract}\par\medskip
For a finite graph with independence number $R$ and Shannon capacity $R+\Delta$, how much arithmetic information about $\Delta$ can remain invisible in the first strong powers? We construct families with prescribed algebraic excesses in which the first code larger than the $R$-letter product code appears at length of order $R/\Delta$. Until a constant fraction of this length, even the lists of codes within a linear additive loss of the optimum agree across mixed products.

\medskip
In a fixed real embedding of a number field of degree $d$, a denominator $K$ yields order $K^d$ distinct gains with successive differences comparable to $K^{-d}$. The first $m$ positive gains remain indistinguishable from zero through lengths of order $RK^d/m$. For suitable squarefree $K$, almost all gains in every initial segment have degree $d$ and least integral denominator $K$. Both the number of such gains and the length of agreement can grow stretched exponentially in the graph order.

\medskip
We also give effective order bounds for prescribed algebraic values, matching logarithmic costs in a perfect substitution class, and a construction for arbitrary decreasing tables of algebraic excesses under edge additions. The proofs combine stationary interpolation, a strict inequality for codes with blanks, and codes obtained by stopping a walk at a return.
\vfill
{\color{sea}\hrule height .5pt}\medskip
{\small\textbf{MSC 2020}\quad 05C69, 94A15, 11R04, 60G40\par
\par}
\end{titlepage}\hypersetup{pageanchor=true}
\tableofcontents
\mainmatter
\chapter{How long can a capacity gain stay hidden?}

An alphabet contains $R$ letters that can be distinguished without error. They supply $R^n$ words at every length $n$. Suppose that using the full alphabet increases the asymptotic number of choices per position to $R+\Delta$. Two questions arise. Which exact values of $\Delta$ can occur? When must a code first beat $R^n$?

For the pentagon one sees both answers at length two. In general the answers can be far apart. We will realize algebraic numbers of arbitrarily large degree as excesses and control the interval of lengths over which the distinguished letters still give the unique best code. In particular the degree itself can enter the exponent in the length estimate.

\section{The tradeoff}

Write $\Theta(J)$ for Shannon capacity in multiplicative units and $\alpha(J)$ for the independence number of a graph $J$. With $R=\alpha(J)$ put
\[
 \Delta(J)=\Theta(J)-R,\qquad
 n_*(J)=\min\{n\ge1:\alpha(J^n)>R^n\},
\]
where powers are strong and the empty minimum is infinite. The number $n_*$ concerns the first strict gain. Attaining the capacity exactly in a finite power is a separate question.

\begin{theorem}[Order, degree and agreement length]\label{thm:flagship}
Fix a number field $F\subset\mathbb R$ of degree $d$ and $\varepsilon>0$. For every sufficiently large integer $N$ there are integers $R=\lfloor N/3\rfloor$ and $K$ with
\[
 \log K\asymp
 \frac{N^{1/3}}{(\log N)^{2/3}(\log\log N)^{2/3+\varepsilon}}
\]
and connected diameter-two graphs $J_0,\ldots,J_{M-1}$ on the same $N$ letters, $M=K(2K-1)^{d-1}$. They have a common independent set $I$ of size $R$, independence number $R$ and capacities $R+\Delta_j$ with
\[
 0=\Delta_0<\Delta_1<\cdots<\Delta_{M-1}<\Delta_M=1,
 \qquad \Delta_{j+1}-\Delta_j\asymp K^{-d}.
\]
Here $1$ is an added endpoint. Each excess belongs to $F$ and $K\Delta_j$ is integral over $\mathbb Z$. For $1\le m<M$ the following hold.
\begin{enumerate}
\item In every mixed product of $n\le c NK^d/m$ graphs selected from $J_0,\ldots,J_m$, all codes larger than $R^n-bN$ are exactly the subsets of $I^n$ of those sizes, for fixed $c,b>0$.
\item The member $J_m$ satisfies
\[
 n_*(J_m)\asymp NK^d/m,\qquad
 \tfrac12-o(1)\le\Delta_m n_*(J_m)/R\le u_*+o(1),
\]
where $0.85403<u_*<0.85404$ is the root from Theorem~\ref{thm:stopping}.
\item Among the first $m$ positive gains all but $O(m/\log\log K)$ have degree $d$, least integral denominator $K$ and primitive minimal polynomial with leading coefficient $K^d$. If $m=o(K^{d/2})$, all the first $m$ positive gains have degree $d$ over $\mathbb Q$ for large $N$.
\end{enumerate}
\end{theorem}

\begin{proof}
Take $x$ equal to the displayed scale for $\log K$, and $K$ the product of the primes in $(x/2,x]$. The prime number theorem gives $\log K\sim x/2$. By Lemma~\ref{lem:cost}, the cost $B(K)$ in \eqref{eq:costK} is $O_\varepsilon(N/(\log\log N)^{2\varepsilon})=o(N)$. Use Theorem~\ref{thm:mesh} with $\zeta=1$, Corollary~\ref{cor:meshdegree} and Theorem~\ref{thm:sieve}. In the mixed bound one may take $\eta=1/4$ and decrease $c$ using $\Delta_m\ll mK^{-d}$.
\end{proof}

For example, in a real quadratic field the first $\lfloor K^{2/3}\rfloor$ positive gains are quadratic irrationals. They give the same lists as zero gain for order $NK^{4/3}$ uses. The smallest gain takes order $NK^2$ uses to appear. The denominator conclusion is uniform over prefixes. Discarding the exceptions still leaves the same delay estimates up to constant factors. Corollary~\ref{cor:escape} shows why the choice of graphs matters here. Realizing just one of the retained excesses using perfect substitutions from the fixed complementary pair would cost at least a positive power of $K$ in vertices.

These statements keep the labels of the codewords. They remain true when one can mix the channels in any order with repetitions.

For these families there is also a useful way to read the result in reverse. At length $n$, the number of positive members still agreeing with zero through that length is of order $NK^d/n$ when $N\ll n\ll NK^d$ with $n/N\to\infty$ and $n/(NK^d)\to0$. Indeed the mixed bound includes an initial segment of that order, and the individual upper bounds exclude every index beyond a constant times it. The result quantifies the information in near-optimal code lists. It gives no restriction on computations using the entire adjacency matrix. Even returning $R$ approximates all these capacities to within one.

\section{Prescribing a value and prescribing a family}

Theorem~\ref{thm:flagship} picks its own values. A prescribed input requires different arithmetic. We give three ways of controlling that cost.

\begin{itemize}
\item For a finite list of nonnegative real algebraic numbers, stationary polynomials give a common exact realization after adding sufficiently large integer shifts (Theorem~\ref{thm:residues}). Joins turn the shifts into independence numbers. Theorem~\ref{thm:awalk} allows the entire list to be indexed by subsets, with each coordinate adding edges, whenever the target table is decreasing under inclusion. It also gives the exact size of the largest code that uses a letter outside $I$ in the stated short range.
\item Theorem~\ref{thm:effective} gives explicit sufficient order in terms of field data and denominators, with absolute constants in the delay estimate. In the substitution class generated by the fixed complementary pair, Theorem~\ref{thm:direction} determines the logarithm of the minimum order up to constant factors. For bounded conjugates in a fixed field it grows as $\sqrt{\log k}+\log\operatorname{rad}(k)$ for least integral denominator $k\ge2$.
\item Theorem~\ref{thm:arithdelay} treats every numerator of an arbitrary denominator, including its power of two. Theorem~\ref{thm:mesh} uses the same rational ingredients in several directions simultaneously. Proposition~\ref{prop:meshcost} bounds the savings possible with fixed multipliers.
\end{itemize}

The distinction between constructions matters. A lower bound for perfect substitutions from a fixed pair does not limit graphs in which the constituents vary with the primes. The near-optimal agreement results likewise concern explicit families. A universal estimate for $n_*$ in terms of order and excess remains open here.

\section{Why the two questions meet}

Give the two complementary graphs prices $t$ and $63/t$. A disjoint sum of products has a price function of $\log t$. At an interior minimum, choosing a summand in proportion to its price gives a centered integer step, the number of first factors minus the number of second factors. Thus the derivative condition used to realize an algebraic number also creates a random walk with zero drift.

At a return of this walk the factors can be paired. A diagonal code on each pair realizes the product of its prices. Waiting for a suitably late return produces an improvement. In the reverse direction a mild conditioning toward a return makes the price inequality strict even for words that leave some positions blank. The strictness is of order $1/n$ per occupied position. It competes with a fractional gain $\Delta/R$ per position. This is the source of the scale $R/\Delta$.

The extra arithmetic factors must work in both arguments. They are chosen to have the same price at the two ends of the interval for $t$, so that they contribute no drift. Their finite powers can still lose words. Chapter~\ref{ch:mesh} removes small grid indices and groups equal factors before using a return. This makes the loss negligible even when the number of available algebraic values grows with the order.

\section{Relation to earlier questions}

Alon and Lubetzky \cite{AlonLubetzky} showed how much a fixed prefix of independence numbers can miss in multiplicative terms. Here the missed amount may tend to zero while the prefix grows with the order. The stronger test that records optimizing sets is central to \cite{Davis}. The comparison with an extra channel in Chapter~\ref{ch:aux} is related to independence ratios under products \cite{Relative}. Access structures for privileged users \cite{Users} give another setting in which a prescribed family of combinations has a capacity advantage. Our Boolean coordinates act by edge additions on a single alphabet.

Substitution and products have been investigated from several directions, including lexicographic products \cite{Lex} and graph polynomials \cite{Lavi}. The arithmetic question leads us to exact evaluation for a particular substitution class. Questions about continuity in the asymptotic spectrum distance \cite{Limits} and computability with real channel descriptions \cite{Boche} concern other sources of information about a channel. We work with finite confusability graphs and exact codes throughout.

\section{Conventions and two elementary bounds}

All graphs are finite, simple and nonempty unless an empty summand is being omitted. Two letters are confusable when equal or adjacent. A code is an independent set. In a product of alphabets each pair of different words in a code must be distinguishable somewhere, so one coordinate must have distinct nonadjacent letters. This is the strong product, written by juxtaposition or $\boxtimes$. We write $+$ for disjoint union, $mF$ for $m$ disjoint copies, and $F\vee H$ for the join, which adds all cross edges. The graph $E_s$ consists of $s$ isolated vertices. The zeroth power is $E_1$. We use natural logarithms unless a base is displayed.

The maximum code size is $\alpha(F)$ and we write $\alpha_j(F)=\alpha(F^j)$. In multiplicative units the zero-error capacity of Shannon \cite{Shannon} is
\[
 \Theta(F)=\lim_{j\to\infty}\alpha_j(F)^{1/j}
          =\sup_{j\ge1}\alpha_j(F)^{1/j}.
\]
Indeed for any fixed $k$ one can concatenate $\lfloor j/k\rfloor$ optimal blocks of length $k$ and fill the remaining slots with a fixed symbol. This gives the lower limit inequality for each $k$. The upper bound is immediate. Alphabet size bounds the sequence of roots from above. Taking a logarithm to base two converts these numbers to bits per use. For background on the channel interpretation and on graph powers see \cite{KO,GraphPowers}.

Concatenating codes on different graphs and permuting coordinates gives $\Theta(FH)\ge\Theta(F)\Theta(H)$. Also
\[
 \Theta(F_1+\cdots+F_m)\ge\sum_i\Theta(F_i).
\]
To check this, fix $0<t_i<\Theta(F_i)$. There are constants $0<c_i\le1$ such that $\alpha_j(F_i)\ge c_i t_i^j$ for all $j\ge0$, by convergence. Partition a power of the union by the sequence of summands used. Different sequences already distinguish their words. On each sequence use a product of codes, grouping positions of the same kind. Summing gives at least $(\prod c_i)(\sum t_i)^j$ words. Take roots and increase the $t_i$ to capacity. These lower bounds justify polynomial evaluation in one direction. The challenge throughout is the upper bound.

\section{What the existing bounds tell us}

The pentagon illustrates the two sides of the problem. Index its vertices cyclically modulo five. The words $(i,2i)$ form a five-word code on two copies. The matching upper bound of Lov\'asz \cite{Lovasz} gives capacity $\sqrt5$, strictly above independence number two. His positive semidefinite method and the field-dependent rank method of Haemers \cite{Haemers} supply complementary restrictions on products. Fractional versions of the latter are developed in \cite{Bukh}. We will specify the matrices and the fields whenever the distinction matters. The spectral viewpoint of Zuiddam \cite{Zuiddam} expresses capacity as a minimum over multiplicative and additive parameters. Vrana \cite{Vrana} gives a refinement that tracks distributions. In the explicit families here we can work directly with finite codes.

Alon \cite{Alon} showed that a union can have much larger capacity than the sum of the individual capacities. Keevash and Long \cite{Keevash} bound this behavior on a normalized logarithmic scale. Schrijver \cite{Schrijver} proves that strict gain on a union of two graphs is equivalent to strict gain on their product. Lavi and Sason \cite{Lavi} treat polynomials of graphs and conditions for exact evaluation. In our constructions exact evaluation will be proved simultaneously for families of graphs, even though some of their constituent graphs have a strict gain when combined.

The binary symplectic graphs are a classical family. Abiad and Haemers \cite{Abiad} study their adjacency ranks under switching. Our use of the 63-vertex example for capacity follows Mergen \cite{Mergen}. We use his complementary pair and give all required matrix and code arguments. We also use the distinction between optimal values and the actual optimizing sets emphasized by the initial-powers construction \cite{Davis}. That construction treats a large multiplicative gap with bounded auxiliary graphs. Our questions require exact control of the excess and of the codes that survive below the optimum.

\chapter{One parameter for a graph expression}\label{ch:foundation}
A single complementary pair will supply all algebraic residues. Its two best one-sided estimates come from different fields. To use both simultaneously we keep track of the imbalance between the numbers of the two factors, down to individual words.

\section{The two endpoint bounds}
Use the symplectic example of Mergen \cite{Mergen}. Let $V$ be the even-weight subspace of $\mathbb F_2^7$. Its dot product is alternating and nondegenerate, since the orthogonal complement in the ambient space is generated by the odd-weight all-ones vector $\mathbf1$. On the 63 nonzero vectors define $G$ by adjacency of distinct orthogonal vectors and $H$ by adjacency at dot product one.

\begin{theorem}\label{thm:pair}
Both graphs admit a random clique covering each vertex with probability $1/9$. For all nonnegative integers $i,j$,
\[
 \alpha(G^iH^j)=\Theta(G^iH^j)=\min\{7^i9^j,9^i7^j\}=63^{\min(i,j)}7^{|i-j|}.
\]
\end{theorem}
\begin{proof}
A fitting matrix has diagonal one and zero at distinct nonadjacent pairs. Its restriction to a code is an identity matrix. Tensor products fit strong products. Hence ranks over a common field give multiplicative upper bounds, the method of Haemers \cite{Haemers}. Over the reals one can instead use a symmetric fitting matrix $C$ with $tC\succeq J$, where $J$ is all ones and the order is positive semidefinite \cite{Lovasz}. Tensoring preserves the inequalities since all factors are positive semidefinite. Restricting to a code of size $s$ gives $t I_s\succeq J_s$, hence $s\le t$.

The seven vectors $\mathbf1+e_i$ are independent in $G$. The binary matrix with entries $1+x\cdot y$ is the Gram matrix of the vectors $\mathbf1+x$ in seven coordinates. Its diagonal is one and its entries vanish on distinct nonneighbors of $G$. Restricting tensor powers to independent sets gives $\alpha(G^i)=7^i$.

The seven nonzero vectors in the span of $e_1+e_2,e_3+e_4,e_5+e_6$ are independent in $H$. The adjacency matrix $A$ of $H$ has row sum 32 and $A^2=16I+16J$, since two distinct nonzero vectors define independent linear forms. Here $J$ is all ones. Consequently $I+A/4\succeq J/7$, by considering constants and their orthogonal complement. The matrix on the left has unit diagonal and zeros on distinct nonneighbors. Tensoring the positive semidefinite inequality and restricting to an independent set proves $\alpha(H^j)=7^j$.

Both graphs are vertex transitive under symplectic transformations by extension to symplectic bases, and each has a seven-element clique by complementarity. Each therefore has a distribution on cliques covering every vertex with probability $1/9$. Restricting any independent set in $G^iH^j$ to a random product of such cliques on its $H$ positions gives an injective projection to an independent set on the $G$ positions. Taking expectations and then reversing the roles gives
\[
\alpha(G^iH^j)\le\min(7^i9^j,9^i7^j)=63^{\min(i,j)}7^{|i-j|}.
\]
Equality follows by repeating any of the 63 labels on each paired $G,H$ position and using seven independent letters on every remaining position.

Scaling both exponents proves the capacity assertion.
\end{proof}

\begin{example}
The product has capacity $63$ although each factor has capacity seven. The union has capacity $2\sqrt{63}$ by the formula below. In length two, the union allows $2\cdot49+2\cdot63=224$ words, below $(2\sqrt{63})^2=252$. The loss occurs on the patterns using the same graph twice.
\end{example}

\section{Codes with blanks}
A blank never distinguishes two words. At a specified coordinate a word uses a letter of the prescribed graph. A partial code must distinguish each pair at a coordinate specified by both.
Write $S(w)$ for the specified positions of a word $w$.
\begin{lemma}\label{lem:blank}
Suppose $Z_1,\ldots,Z_n$ have positive prices $t_1,\ldots,t_n$ with
\[
 \Theta\Big(\prod_i Z_i^{a_i}\Big)\le\prod_i t_i^{a_i}
 \qquad(a_i\in\mathbb Z_{\ge0}).
\]
Every partial code $\mathcal A$ in this layout satisfies
\begin{equation}\label{eq:partial}
 \sum_{w\in\mathcal A}\prod_{i\in S(w)}t_i^{-1}\le1 .
\end{equation}
\end{lemma}
\begin{proof}
Concatenate $k$ words from $\mathcal A$ and partition the resulting
partial code by the vector $a$ counting the occupied slots of each
original position $i$ among the $k$ copies. Fix a class $\mathcal B$
and put $U=\prod_i Z_i^{a_i}$. We claim $|\mathcal B|\le\Theta(U)$.

Delete the positions of types $i$ for which $a_i=0$. For every other
type append blank slots until its total number of slots is $M a_i$,
where $M=k+1$. Concatenate $\ell$ members of $\mathcal B$. For
\emph{each} such concatenation fill its blank slots of each type in
order, using a code of maximum size on $U^{(M-1)\ell}$. The locations
of the blanks may depend on the concatenation. Different concatenations
keep a distinction in their occupied slots. Different fillings of one
concatenation are distinguished in the slots that were blank. Hence
\[
 |\mathcal B|^\ell\,\alpha(U^{(M-1)\ell})\le\alpha(U^{M\ell}).
\]
Taking $\ell$th roots and passing to the limit gives the claim, with
the empty product interpreted as a one-vertex graph.

The contribution of this class to the $k$th power of the sum in
\eqref{eq:partial} is $|\mathcal B|\prod_i t_i^{-a_i}\le1$.
There are at most $(k+1)^n$ classes. Taking $k$th roots and letting
$k$ tend to infinity proves the lemma.
\end{proof}

\section{Perfect templates}
Write $\mathcal P$ for the polynomial graphs $P(G,H)$ with nonnegative integer coefficients and $P\ne0$. We also use a larger class.

Begin with one vertex and the symplectic pair $G,H$ of Theorem~\ref{thm:pair}. Allow arbitrary repetitions of the following operations.

\begin{itemize}\item Take a strong product.
\item For a nonempty perfect graph $B$, replace each vertex $i$ by a previously constructed graph $F_i$. Keep its internal edges. Join two different blocks completely exactly when their vertices in $B$ are adjacent.

\end{itemize}This allows arbitrary disjoint unions, joins, and universal padding. A perfect graph has chromatic number equal to clique number on every induced subgraph. We call the resulting class $\mathcal C$.

Associate a positive function on $[7,9]$ to each expression. Start with $1,x,63/x$ respectively. Multiply functions for strong products. At substitution use
\[
f_B(x)=\max_{S\ {\rm independent\ in}\ B}\sum_{i\in S} f_i(x).
\]
\begin{theorem}\label{thm:price}
For every such expression $F$, put $T=\min_{7\le x\le9} f_F(x)$ and $d=\lfloor\log_7 T\rfloor$. Then $\Theta(F)=T$. More precisely,
\[
 \tfrac12(7/9)^{2d\sqrt n}T^n\le\alpha(F^n)\le T^n\qquad(n\ge1).
\]
In particular $\Theta(P(G,H))=\min_x P(x,63/x)$. A finite collection satisfies $\Theta(\prod F_i)=\prod\Theta(F_i)$ precisely when the functions have a common minimizer. In that case every nonzero polynomial with nonnegative integral coefficients evaluates exactly on the capacities.
\end{theorem}
\begin{proof}

\textbf{Upper bound.} Fix $x$ and consider any code in the expression. Independently at every substitution node select a random clique of the template such that vertex $i$ belongs with probability $f_i(x)/f_B(x)$. Such a distribution exists by the stable set polytope theorem \cite{Chvatal,Perfect} applied to the complement, also perfect. Indeed the nonnegative inclusion vector sums to at most one on each independent set of $B$. The empty clique is allowed.

Unfold the expression as a tree, giving distinct copies to repeated subexpressions. A letter chooses one child at each visited substitution and both children at each visited product. Retain it if every choice at a visited substitution belongs to the selected clique there. If it visits $g$ leaves of type $G$ and $h$ of type $H$, its probability of retention is
\[
\frac{x^g(63/x)^h}{f_F(x)}
\]
by cancellation of child weights against parent weights. Read the retained letters as partial words on all $G,H$ leaves with unvisited positions left blank. Any two retain a distinguishing position. In fact two different selected children at a substitution are completely joined, so distinction there must arise within a common child. A product must have a distinguishing factor. Descending gives a common specified leaf that distinguishes the letters.

For such partial words the two bounds in Theorem~\ref{thm:pair} and Lemma~\ref{lem:blank} give sums at most one for weights $7^{-g}9^{-h}$ and $9^{-g}7^{-h}$. H\"older interpolation gives the same for $x^{-g}(63/x)^{-h}$. Taking expectations bounds the code size by $f_F(x)$. Apply the argument to $n$ independent copies of the whole expression to obtain $\alpha_n(F)\le f_F(x)^n$.

\textbf{Lower bound.} Distributing sums and products over finite maxima expresses $f_F$ as the maximum of finitely many functions $P(x,63/x)$ with nonnegative integer coefficients in $P$. Each is realized by an induced subgraph $P(G,H)$, since an independent set of a template gives a disjoint union. Omit empty choices. In the variable $y=\log x$ each function is convex. Write $x_0$ for a minimizer of the maximum and $T_0=f_F(x_0)$.

At $x_0$ every monomial $X^iY^j$ of any such polynomial satisfies $7^{i+j}\le T_0$. Put $d=\lfloor\log_7 T_0\rfloor$. For an active polynomial at the minimum give its labeled terms probability $x_0^i(63/x_0)^j/T_0$, repeating terms according to multiplicity. The mean of $i-j$ equals the derivative with respect to $y$ divided by $T_0$.

At an interior minimum there are at most two active polynomials needed for a convex combination of means equal to zero. Indeed the right derivative of a finite maximum is the largest active derivative and the left derivative the smallest. At seven use one active mean that is nonnegative and at nine one that is nonpositive.

Draw one of these polynomials in each of $n$ positions independently with the indicated mixture, then draw a term by the preceding law. For each fixed sequence of polynomials their product is an induced subgraph of $F^n$. Its independence number is the sum of the exact mixed-power weights of the term patterns. Dividing by $T_0^n$ gives the expected ratio of the actual weight to the interpolated one. This also gives a lower bound on $\alpha_n(F)/T_0^n$ after averaging over polynomial choices.

The sum of imbalances differs from its mean by at most $2d\sqrt n$ with probability at least one half, by Chebyshev's inequality, with the constant case immediate. At an endpoint all imbalance in the favorable direction costs nothing. By the mixed-power formula the ratio on the event is at least $(7/9)^{2d\sqrt n}$. We have proved the minimization formula and the uniform estimate
\[
0\le T-\alpha_n(F)^{1/n}
\le T\left(\frac{\log 2}{n}+\frac{2d\log(9/7)}{\sqrt n}\right).
\]
For the final claims minimize the product of positive functions on a compact interval and evaluate any polynomial at the common minimizer. Concatenation and the union lower bound give the other inequality.
\end{proof}

\newpage
\begin{figure}[!ht]
\centering\small
\setlength{\unitlength}{1pt}
\begin{picture}(400,134)
\color{ink}
\put(96,123){\makebox(0,0){\textsf{Polynomial sum}}}
\qbezier(24.00,20.00)(96.00,20.00)(168.00,20.00)
\qbezier(24.00,20.00)(24.00,64.50)(24.00,109.00)
\put(24,8){\makebox(0,0){$7$}}
\put(96,8){\makebox(0,0){$8$}}
\put(168,8){\makebox(0,0){$9$}}
\put(89,91){\makebox(0,0){$x+63/x$}}
\color{sea}\linethickness{1pt}
\qbezier(24.00,90.95)(25.00,89.06)(26.00,87.17)
\qbezier(26.00,87.17)(27.00,85.34)(28.00,83.52)
\qbezier(28.00,83.52)(29.00,81.76)(30.00,80.00)
\qbezier(30.00,80.00)(31.00,78.31)(32.00,76.62)
\qbezier(32.00,76.62)(33.00,74.99)(34.00,73.37)
\qbezier(34.00,73.37)(35.00,71.81)(36.00,70.24)
\qbezier(36.00,70.24)(37.00,68.75)(38.00,67.25)
\qbezier(38.00,67.25)(39.00,65.82)(40.00,64.38)
\qbezier(40.00,64.38)(41.00,63.01)(42.00,61.64)
\qbezier(42.00,61.64)(43.00,60.33)(44.00,59.03)
\qbezier(44.00,59.03)(45.00,57.78)(46.00,56.53)
\qbezier(46.00,56.53)(47.00,55.34)(48.00,54.16)
\qbezier(48.00,54.16)(49.00,53.03)(50.00,51.90)
\qbezier(50.00,51.90)(51.00,50.83)(52.00,49.77)
\qbezier(52.00,49.77)(53.00,48.76)(54.00,47.75)
\qbezier(54.00,47.75)(55.00,46.80)(56.00,45.85)
\qbezier(56.00,45.85)(57.00,44.95)(58.00,44.06)
\qbezier(58.00,44.06)(59.00,43.22)(60.00,42.38)
\qbezier(60.00,42.38)(61.00,41.60)(62.00,40.82)
\qbezier(62.00,40.82)(63.00,40.09)(64.00,39.37)
\qbezier(64.00,39.37)(65.00,38.69)(66.00,38.02)
\qbezier(66.00,38.02)(67.00,37.41)(68.00,36.79)
\qbezier(68.00,36.79)(69.00,36.22)(70.00,35.66)
\qbezier(70.00,35.66)(71.00,35.15)(72.00,34.64)
\qbezier(72.00,34.64)(73.00,34.18)(74.00,33.72)
\qbezier(74.00,33.72)(75.00,33.31)(76.00,32.91)
\qbezier(76.00,32.91)(77.00,32.55)(78.00,32.20)
\qbezier(78.00,32.20)(79.00,31.89)(80.00,31.59)
\qbezier(80.00,31.59)(81.00,31.33)(82.00,31.08)
\qbezier(82.00,31.08)(83.00,30.87)(84.00,30.67)
\qbezier(84.00,30.67)(85.00,30.51)(86.00,30.36)
\qbezier(86.00,30.36)(87.00,30.25)(88.00,30.14)
\qbezier(88.00,30.14)(89.00,30.09)(90.00,30.03)
\qbezier(90.00,30.03)(91.00,30.01)(92.00,30.00)
\qbezier(92.00,30.00)(93.00,30.04)(94.00,30.07)
\qbezier(94.00,30.07)(95.00,30.16)(96.00,30.24)
\qbezier(96.00,30.24)(97.00,30.37)(98.00,30.50)
\qbezier(98.00,30.50)(99.00,30.67)(100.00,30.84)
\qbezier(100.00,30.84)(101.00,31.06)(102.00,31.28)
\qbezier(102.00,31.28)(103.00,31.55)(104.00,31.81)
\qbezier(104.00,31.81)(105.00,32.12)(106.00,32.43)
\qbezier(106.00,32.43)(107.00,32.78)(108.00,33.13)
\qbezier(108.00,33.13)(109.00,33.53)(110.00,33.92)
\qbezier(110.00,33.92)(111.00,34.36)(112.00,34.80)
\qbezier(112.00,34.80)(113.00,35.28)(114.00,35.76)
\qbezier(114.00,35.76)(115.00,36.28)(116.00,36.80)
\qbezier(116.00,36.80)(117.00,37.37)(118.00,37.93)
\qbezier(118.00,37.93)(119.00,38.54)(120.00,39.14)
\qbezier(120.00,39.14)(121.00,39.79)(122.00,40.44)
\qbezier(122.00,40.44)(123.00,41.12)(124.00,41.81)
\qbezier(124.00,41.81)(125.00,42.54)(126.00,43.26)
\qbezier(126.00,43.26)(127.00,44.03)(128.00,44.80)
\qbezier(128.00,44.80)(129.00,45.60)(130.00,46.41)
\qbezier(130.00,46.41)(131.00,47.25)(132.00,48.10)
\qbezier(132.00,48.10)(133.00,48.98)(134.00,49.86)
\qbezier(134.00,49.86)(135.00,50.78)(136.00,51.70)
\qbezier(136.00,51.70)(137.00,52.66)(138.00,53.62)
\qbezier(138.00,53.62)(139.00,54.62)(140.00,55.61)
\qbezier(140.00,55.61)(141.00,56.65)(142.00,57.68)
\qbezier(142.00,57.68)(143.00,58.75)(144.00,59.82)
\qbezier(144.00,59.82)(145.00,60.92)(146.00,62.03)
\qbezier(146.00,62.03)(147.00,63.17)(148.00,64.31)
\qbezier(148.00,64.31)(149.00,65.49)(150.00,66.67)
\qbezier(150.00,66.67)(151.00,67.88)(152.00,69.09)
\qbezier(152.00,69.09)(153.00,70.34)(154.00,71.59)
\qbezier(154.00,71.59)(155.00,72.87)(156.00,74.15)
\qbezier(156.00,74.15)(157.00,75.47)(158.00,76.78)
\qbezier(158.00,76.78)(159.00,78.13)(160.00,79.49)
\qbezier(160.00,79.49)(161.00,80.87)(162.00,82.25)
\qbezier(162.00,82.25)(163.00,83.67)(164.00,85.09)
\qbezier(164.00,85.09)(165.00,86.54)(166.00,87.99)
\qbezier(166.00,87.99)(167.00,89.47)(168.00,90.95)
\color{rust}
\put(91.482,30.0){\circle*{6}}
\color{ink}\linethickness{.4pt}
\put(304,123){\makebox(0,0){\textsf{Graph join}}}
\qbezier(232.00,20.00)(304.00,20.00)(376.00,20.00)
\qbezier(232.00,20.00)(232.00,64.50)(232.00,109.00)
\put(232,8){\makebox(0,0){$7$}}
\put(304,8){\makebox(0,0){$8$}}
\put(376,8){\makebox(0,0){$9$}}
\put(304,97){\makebox(0,0){$\max(x,63/x)$}}
\color{sea}\linethickness{1pt}
\qbezier(232.00,68.20)(233.00,67.57)(234.00,66.95)
\qbezier(234.00,66.95)(235.00,66.33)(236.00,65.72)
\qbezier(236.00,65.72)(237.00,65.10)(238.00,64.49)
\qbezier(238.00,64.49)(239.00,63.88)(240.00,63.27)
\qbezier(240.00,63.27)(241.00,62.67)(242.00,62.07)
\qbezier(242.00,62.07)(243.00,61.47)(244.00,60.87)
\qbezier(244.00,60.87)(245.00,60.28)(246.00,59.68)
\qbezier(246.00,59.68)(247.00,59.09)(248.00,58.50)
\qbezier(248.00,58.50)(249.00,57.92)(250.00,57.33)
\qbezier(250.00,57.33)(251.00,56.75)(252.00,56.17)
\qbezier(252.00,56.17)(253.00,55.60)(254.00,55.02)
\qbezier(254.00,55.02)(255.00,54.45)(256.00,53.88)
\qbezier(256.00,53.88)(257.00,53.31)(258.00,52.74)
\qbezier(258.00,52.74)(259.00,52.18)(260.00,51.62)
\qbezier(260.00,51.62)(261.00,51.06)(262.00,50.50)
\qbezier(262.00,50.50)(263.00,49.94)(264.00,49.39)
\qbezier(264.00,49.39)(265.00,48.84)(266.00,48.29)
\qbezier(266.00,48.29)(267.00,47.74)(268.00,47.20)
\qbezier(268.00,47.20)(269.00,46.65)(270.00,46.11)
\qbezier(270.00,46.11)(271.00,45.57)(272.00,45.03)
\qbezier(272.00,45.03)(273.00,44.50)(274.00,43.97)
\qbezier(274.00,43.97)(275.00,43.43)(276.00,42.90)
\qbezier(276.00,42.90)(277.00,42.38)(278.00,41.85)
\qbezier(278.00,41.85)(279.00,41.33)(280.00,40.80)
\qbezier(280.00,40.80)(281.00,40.29)(282.00,39.77)
\qbezier(282.00,39.77)(283.00,39.25)(284.00,38.74)
\qbezier(284.00,38.74)(285.00,38.22)(286.00,37.71)
\qbezier(286.00,37.71)(287.00,37.20)(288.00,36.70)
\qbezier(288.00,36.70)(289.00,36.19)(290.00,35.69)
\qbezier(290.00,35.69)(291.00,35.19)(292.00,34.69)
\qbezier(292.00,34.69)(293.00,34.19)(294.00,33.69)
\qbezier(294.00,33.69)(295.00,33.20)(296.00,32.70)
\qbezier(296.00,32.70)(297.00,32.21)(298.00,31.72)
\qbezier(298.00,31.72)(299.00,31.49)(300.00,31.25)
\qbezier(300.00,31.25)(301.00,31.74)(302.00,32.22)
\qbezier(302.00,32.22)(303.00,32.71)(304.00,33.20)
\qbezier(304.00,33.20)(305.00,33.68)(306.00,34.17)
\qbezier(306.00,34.17)(307.00,34.65)(308.00,35.14)
\qbezier(308.00,35.14)(309.00,35.63)(310.00,36.11)
\qbezier(310.00,36.11)(311.00,36.60)(312.00,37.09)
\qbezier(312.00,37.09)(313.00,37.57)(314.00,38.06)
\qbezier(314.00,38.06)(315.00,38.54)(316.00,39.03)
\qbezier(316.00,39.03)(317.00,39.52)(318.00,40.00)
\qbezier(318.00,40.00)(319.00,40.49)(320.00,40.97)
\qbezier(320.00,40.97)(321.00,41.46)(322.00,41.95)
\qbezier(322.00,41.95)(323.00,42.43)(324.00,42.92)
\qbezier(324.00,42.92)(325.00,43.40)(326.00,43.89)
\qbezier(326.00,43.89)(327.00,44.38)(328.00,44.86)
\qbezier(328.00,44.86)(329.00,45.35)(330.00,45.84)
\qbezier(330.00,45.84)(331.00,46.32)(332.00,46.81)
\qbezier(332.00,46.81)(333.00,47.29)(334.00,47.78)
\qbezier(334.00,47.78)(335.00,48.27)(336.00,48.75)
\qbezier(336.00,48.75)(337.00,49.24)(338.00,49.72)
\qbezier(338.00,49.72)(339.00,50.21)(340.00,50.70)
\qbezier(340.00,50.70)(341.00,51.18)(342.00,51.67)
\qbezier(342.00,51.67)(343.00,52.15)(344.00,52.64)
\qbezier(344.00,52.64)(345.00,53.13)(346.00,53.61)
\qbezier(346.00,53.61)(347.00,54.10)(348.00,54.59)
\qbezier(348.00,54.59)(349.00,55.07)(350.00,55.56)
\qbezier(350.00,55.56)(351.00,56.04)(352.00,56.53)
\qbezier(352.00,56.53)(353.00,57.02)(354.00,57.50)
\qbezier(354.00,57.50)(355.00,57.99)(356.00,58.47)
\qbezier(356.00,58.47)(357.00,58.96)(358.00,59.45)
\qbezier(358.00,59.45)(359.00,59.93)(360.00,60.42)
\qbezier(360.00,60.42)(361.00,60.90)(362.00,61.39)
\qbezier(362.00,61.39)(363.00,61.88)(364.00,62.36)
\qbezier(364.00,62.36)(365.00,62.85)(366.00,63.34)
\qbezier(366.00,63.34)(367.00,63.82)(368.00,64.31)
\qbezier(368.00,64.31)(369.00,64.79)(370.00,65.28)
\qbezier(370.00,65.28)(371.00,65.77)(372.00,66.25)
\qbezier(372.00,66.25)(373.00,66.74)(374.00,67.22)
\qbezier(374.00,67.22)(375.00,67.71)(376.00,68.20)
\color{rust}
\put(299.482,31.0){\circle*{6}}
\color{ink}\linethickness{.4pt}
\end{picture}
\caption{The sum $G+H$ has a stationary minimum. The join $G\vee H$ has a crossing, where the two active derivatives have opposite signs. Both minima occur at $\sqrt{63}$. Vertical scales differ.}
\end{figure}

\section{A local change with a uniform effect}
\begin{lemma}\label{lem:edit}
Three edges incident to a common vertex can be added to $H$ to obtain $Z$ with $\alpha(Z)=7$ and constant random clique coverage $1/(9-1/210)$. In all mixed products and disjoint sums of monomials simultaneous upper prices are
\[
 t_G=x,\quad t_H=63/x,\quad t_Z=(63/x)(1-1/1890)^\lambda,
 \quad \lambda=\frac{\log(9/x)}{\log(9/7)} .
\]
These bounds apply to partial codes as in Lemma~\ref{lem:blank}.
\end{lemma}
\begin{proof}
Let $C$ be the clique of seven vectors $\mathbf1+e_i$. The sum $v$ of the first three members has dot product zero with those three and one with the other four. It is nonzero and outside $C$. Add the three edges from $v$ to the first three members. The resulting graph $Z$ contains an eight-clique $B=C\cup\{v\}$. Independence stays seven since a symplectic image of the displayed independent set can avoid $v$.

We claim that $Z$ has a fractional clique cover of weight at most $9-1/210$. Let $\mathcal C$ be the symplectic orbit of $C$ and let $h$ count its members through a given vertex. Write $\chi_Q$ for a set indicator. Then
\[
L=\frac1h\sum_{Q\in\mathcal C}\chi_Q\chi_Q^{\mathsf T}
=I+\frac{3}{16}A\succeq \frac14 I .
\]
Indeed ordered adjacent pairs are transitive by extension of a symplectic pair to a basis. Off-diagonal counts therefore follow by dividing six neighbors in a clique by the 32 possible neighbors. The spectral bound follows from $A^2$ above.

For $\varepsilon=1/30$ assign each $Q$ weight $(1-\varepsilon\chi_Q^{\mathsf T} L^{-1}\chi_B)/h$ and $B$ weight $\varepsilon$. These weights are nonnegative by $4\sqrt{7\cdot8}<30$ and the operator norm bound on $L^{-1}$. Their coverage vector is exactly $\mathbf1-\varepsilon L L^{-1}\chi_B+\varepsilon\chi_B=\mathbf1$. Summing the coverages gives total weight $9-\varepsilon/7$.

In a mixed product $G^iH^jZ^s$ the clique argument now gives the bound $7^i9^j(9-1/210)^s$. The opposite endpoint gives $9^i7^{j+s}$ by $H\subset Z$ on the same vertices. Set $\lambda=\log(9/x)/\log(9/7)$, so $x=7^\lambda9^{1-\lambda}$. Taking the weighted geometric mean replaces the price $63/x$ of every edited copy by
\[
\frac{63}{x}(1-1/1890)^\lambda .
\]
Expand powers and products of sums by component patterns before applying the bound. This verifies precisely the repeated-product hypothesis of Lemma~\ref{lem:blank}.
\end{proof}

\section{When can a finite power attain the minimum?}

The minimization proof also gives a finite-length classification. A term $X^iY^j$ has imbalance $i-j$. Write $a_n=\alpha(P(G,H)^n)$, $T=\Theta(P(G,H))$, and let $t$ minimize $P(x,63/x)$ on $[7,9]$. Use the labeled-term probabilities of Theorem~\ref{thm:price}, and let $S_n$ sum $n$ independent imbalances. There is now no mixing of polynomial choices. We have the exact identity
\begin{equation}\label{eq:exactwalk}
 \frac{a_n}{T^n}=\mathbb E\left[
 (7/t)^{S_n}\mathbf1_{\{S_n\ge0\}}+
 (9/t)^{S_n}\mathbf1_{\{S_n<0\}}\right].
\end{equation}

\begin{proposition}\label{prop:finite}
Some positive power attains capacity if and only if all imbalances are weakly of one sign. In that case every power does. When both signs occur the following alternatives describe the normalized sizes.
\begin{enumerate}
\item At an endpoint with nonzero mean they tend to one with exponentially small error.
\item At an endpoint with zero mean they tend to $1/2$.
\item At an interior minimum they have order $n^{-1/2}$. More precisely, let $d$ be the greatest common divisor of the differences of the possible imbalances, $a$ any one of them, and $\sigma^2$ their variance under the labeled law. Then
\[
 \frac{\sqrt n\,a_n}{T^n}
 =\frac{d}{\sigma\sqrt{2\pi}}
 \sum_{\substack{j\in\mathbb Z\\j\equiv na\bmod d}}
       \min\{(7/t)^j,(9/t)^j\}+o(1).
\]
\end{enumerate}
\end{proposition}
\begin{proof}
If the support lies to one side of zero choose the appropriate endpoint. If there are both signs, strings repeating just one term give both strict signs at every length, so at least one event incurs a strict loss. At a left endpoint the mean is nonnegative. If positive, for small $s>0$ the exponential moment $\mathbb E e^{-s S_1}$ is less than one by differentiation at zero. Its $n$th power bounds the probability of a negative sum. If the mean is zero, the central limit theorem \cite{Feller} gives probability tending to one half on the nonnegative side. The contribution on the negative side vanishes by first cutting off at $-M$, using the central limit theorem on the bounded window and then letting $M$ grow. At the right endpoint reverse the signs.

In the interior the mean vanishes. For completeness the lattice estimate needed in \eqref{eq:exactwalk} follows from Fourier inversion. For $\phi(u)=\mathbb E e^{\mathrm i u S_1}$ the only point of modulus one in $[-\pi/d,\pi/d]$ is zero, since equality in the triangle inequality forces all phase differences to vanish. On the permitted residue class,
\[
 \Pr(S_n=j)=\frac{d}{2\pi}\int_{-\pi/d}^{\pi/d}
    \phi(u)^n e^{-\mathrm i uj}\,du .
\]
This follows by integrating each exponential, since every possible difference $S_n-j$ is a multiple of $d$. Away from a neighborhood of zero the integrand decays geometrically. Near zero,
$\phi(u)=1-\sigma^2u^2/2+O(|u|^3)$,
so after scaling by $\sqrt n$ a Gaussian majorant applies. Dominated convergence gives $\sqrt n\Pr(S_n=j)=d/(\sigma\sqrt{2\pi})+o(1)$ for bounded permitted $j$ and the integral gives a uniform bound for all $j$. Both tails of the multiplier in \eqref{eq:exactwalk} are geometric. Truncate and pass to the limit. There are only finitely many residue classes and their sums are strictly positive.
\end{proof}

\begin{example}
For $G+H$ the walk takes fair unit steps. Put $q=\sqrt{7/9}$. For even $n$ the sum in the proposition is $(1+q^2)/(1-q^2)$, and for odd $n$ it is $2q/(1-q^2)$. Thus two different leading constants persist even though the roots have a common limit. The distinction comes entirely from the parity of the diagonal pairing.
\end{example}

\chapter{A common minimum for algebraic values}
\label{ch:commonminimum}

For a polynomial $P$ in two variables write
\[
   p(x)=P(x,63/x),\qquad x>0.
\]
We call $p$ the profile of $P$.  Throughout this chapter graph polynomials
have nonnegative integer coefficients and are nonzero.  Their constants
count isolated vertices.  Intermediate interpolation polynomials may
have signed coefficients.

\begin{theorem}[Simultaneous realization]\label{thm:residues}
Let $\xi_1,\ldots,\xi_s$ be a finite nonempty list of real algebraic
numbers.  Fix any nonempty open subinterval $U$ of $(7,9)$.  There are a
point $t\in U$ generating $\mathbb Q(\xi_1,\ldots,\xi_s)$ and integer
thresholds $b_i$ with the following property.  For any integers
$n_i\ge b_i$ there are graph polynomials $P_i$ whose profiles have a
unique minimum at $t$, with
\[
   \Theta(P_i(G,H))=n_i+\xi_i .
\]
For every graph polynomial $Q$ in $s$ variables, the same choices
$F_i=P_i(G,H)$ satisfy
\[
   \Theta(Q(F_1,\ldots,F_s))
   = Q(n_1+\xi_1,\ldots,n_s+\xi_s).
\]
Conversely every $\Theta(P(G,H))$ is algebraic.
\end{theorem}

The location of the minimum matters.  If two profiles have distinct
unique minimizers, their sum on the compact interval $[7,9]$ has minimum
strictly greater than the sum of their minima.  In that situation the
disjoint union gains capacity beyond the sum of its two values by
Theorem~\ref{thm:price}.  Here we prescribe one common point before
interpolating the values.

\section{A generator with controlled conjugates}

Write $K=\mathbb Q(\xi_1,\ldots,\xi_s)$, regarded as a subfield of
$\mathbb R$ with its given embedding, and let $d=[K:\mathbb Q]$.
We need two kinds of control on a generator of $K$.  The signs below
will permit a positive correction.  The invertibility condition will
permit an integral correction of the derivative.

\begin{lemma}\label{lem:commongen}
Given $U$ as in Theorem~\ref{thm:residues} and a positive integer $h_0$,
one can choose $t\in K\cap U$ of degree $d$ and a degree-$d$ polynomial
$g\in\mathbb Z[X]$ irreducible over $\mathbb Q$ and vanishing at $t$
such that
\begin{enumerate}
\item $\mathcal R=\mathbb Z[t]$ contains $\xi_1,\ldots,\xi_s$,
      $1/h_0$ and $1/g'(t)$,
\item every coefficient of $g^2$ from degree zero through $2d$ is
      strictly positive except that of degree one, which is strictly
      negative.
\end{enumerate}
Given also any finite set $D\subset\mathbb Z$, the nonzero integers
$g(u)$, $u\in D$, may be required to be pairwise coprime.
\end{lemma}

\begin{proof}
Fix $\tau\in U$.  Consider a tuple of roots with first coordinate
$\tau$ and remaining coordinates all $-A$, where $A$ is large and
positive.  Up to multiplication by a positive scalar the square of the
associated polynomial is
\[
    (X-\tau)^2(1+X/A)^{2d-2}.
\]
Its constant coefficient is positive, and its linear coefficient tends
to $-2\tau$.  For $2\le j\le 2d$ its coefficient at degree $j$ is
\[
    \binom{2d-2}{j-2} A^{-(j-2)}
      + O_{\tau,d}(A^{-(j-1)}).
\]
Fix $A$ large enough to give all the required signs.  These strict
inequalities persist on a relatively open neighborhood of the tuple
among tuples respecting complex conjugation.  Restrict the neighborhood
so that the first coordinate lies in $U$.

Here is the archimedean approximation argument in detail.  We use the
usual embedding description of a number field
\cite[Chap.~I]{Neukirch}.  Choose $\theta$ by taking a rational linear
combination of the generators which separates the $d$ embeddings.
Each coincidence between distinct embeddings excludes only a proper
rational linear subspace of the coefficient space, and finitely many
such subspaces cannot cover it.  Thus $1,\theta,\ldots,\theta^{d-1}$
is a basis.  Its matrix of embedding values is a nonsingular Vandermonde
matrix.  Any tuple respecting complex conjugation can be interpolated by
a polynomial of degree less than $d$ with real coefficients in this
matrix, since conjugation preserves the interpolation conditions and
the solution is unique.  Approximation of those coefficients by rationals
proves density of the embedding tuples of elements of $K$.

Within our open neighborhood avoid all equalities between distinct
coordinates and all differences of distinct coordinates in
$\{u-v:u,v\in D\}$.  Each excludes a proper real affine subspace
also when the two coordinates are a conjugate pair.  We can therefore
take $\gamma\in K$ with tuple satisfying these conditions.
It generates $K$ by distinctness.  Write $\gamma=\beta/h$ with
$h\ge1$ an integer and $\beta$ an algebraic integer, by clearing the
denominators in a monic equation for $\gamma$.  Let $m$ be the monic
minimal polynomial of $\beta$.  We shall take a large positive integer
$M$ and set
\begin{equation}\label{eq:scaledgenerator}
     N_0=Mh,\qquad t=\frac{1+M\beta}{N_0},\qquad
     g(X)=M^d m\left(\frac{N_0 X-1}{M}\right).
\end{equation}
The shift from each conjugate of $\gamma$ to the corresponding one of
$t$ is $1/N_0$.  Thus a large $M$ preserves the signs and the
distinguished interval.  The displayed polynomial is integral and
irreducible over $\mathbb Q$ up to a nonzero scalar.

First impose divisibility of $M$ by $h_0 h$ and by the denominators of
the coordinates of all $\xi_i$ and of $1/m'(\beta)$ in the power basis
of $\beta$.  Since $m$ is monic, $g(0)\equiv(-1)^d\bmod M$, and every
positive-degree coefficient of $g$ is divisible by $N_0$.  Every prime
factor of $N_0$ divides $M$.  Consequently $\gcd(g(0),N_0)=1$.  The
relation $g(t)=0$ gives $g(0)\in N_0\mathcal R$, whence the integer
B\'ezout identity gives $1/N_0\in\mathcal R$.  In particular
$\beta=(N_0t-1)/M\in\mathcal R$, so all the specified power-basis
expansions belong to $\mathcal R$.  Finally
$g'(t)=N_0 M^{d-1}m'(\beta)$ is a unit there.

For the optional coprimality, put
\[
    q_u(Z)=Z^d m(hu-1/Z)\in\mathbb Z[Z] .
\]
Each has constant term $(-1)^d$.  A common complex zero $z$ for $q_u$
and $q_v$ with $u\ne v$ would be nonzero and give two conjugates
of $\gamma$ differing by $u-v$, since these would be
$u-1/(hz)$ and $v-1/(hz)$.  Thus a polynomial B\'ezout identity over
$\mathbb Q$ gives, after clearing denominators, a nonzero integer
$k_{uv}$ in the ideal generated by the two polynomials in
$\mathbb Z[Z]$.  Require $M$ to be divisible also by all $k_{uv}$.
Every prime dividing both $q_u(M)$ and $q_v(M)$ would divide $M$,
which is impossible by the constant terms.  None of $g(u)=q_u(M)$
vanishes, since $g$ is irreducible and its root $t$ lies strictly
between seven and nine and can be chosen different from eight.
\end{proof}

\section{Correcting the derivative without losing the value}

Choose $B_i\in\mathbb Z[X]$ with $B_i(t)=\xi_i$.  By
Lemma~\ref{lem:commongen} we can interpolate
$C_i(t)=B_i'(t)/g'(t)$ by a second integer polynomial.  Then
\begin{equation}\label{eq:interpolatejet}
 D_i=B_i-gC_i,\qquad D_i(t)=\xi_i,\qquad D_i'(t)=0 .
\end{equation}
We shall use a common correction with a negative constant coefficient.
Its existence is the reason for controlling the signs of $g^2$.

\begin{lemma}\label{lem:positivitycorrection}
For each $J\ge1$ there are integers $a,w>0$, $m\ge J$ and
$v_1,\ldots,v_m>0$ for which
\begin{equation}\label{eq:positivitycorrection}
    V(X)=-a+\sum_{j=1}^m v_j X^j+w\,63/X,\qquad
    V(t)=V'(t)=0 .
\end{equation}
\end{lemma}
\begin{proof}
Form the Laurent polynomial
\[
    X^{-1} g(X)^2\sum_{\ell=0}^J \delta^\ell X^\ell
\]
for a small positive rational $\delta$.  The coefficients at degrees
$-1,1,\ldots,2d-1$ stay positive by continuity at $\delta=0$.
For degree $j>2d-1$ up to $2d-1+J$ the lowest contributing power of
$\delta$ has exponent $j-(2d-1)$, and its coefficient is the positive
leading coefficient of $g^2$.  A single sufficiently small $\delta$
works for all degrees.  The double zero at $t$ persists, and evaluating
there shows that the constant coefficient is negative.  Multiply by
a positive integer clearing denominators and making the coefficient
of $X^{-1}$ divisible by 63.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:residues}]
Choose $J$ at least one and at least all the degrees in
\eqref{eq:interpolatejet}.  For every sufficiently large positive
integer $q$, all nonconstant coefficients of $D_i+qV$ at degrees
$-1,1,\ldots,m$ are strictly positive.  If $c_i=D_i(0)$, then
\begin{equation}\label{eq:rawcomponent}
    D_i(x)+qV(x)=c_i-aq+f_{i,q}(x),\qquad
    f_{i,q}(x)=\sum_{j=1}^m v_{ij}(q)x^j+qw\,63/x
\end{equation}
with $v_{ij}(q)=[X^j]D_i+qv_j$.  In particular
\[
   f_{i,q}(t)=aq-c_i+\xi_i,\qquad f_{i,q}'(t)=0 .
\]
Fix such a $q$ and take $b_i=aq-c_i$.  Replace $63/x$ in $f_{i,q}$
by $Y$ and add the nonnegative integer $n_i-b_i$ to obtain $P_i(X,Y)$.
The second derivative of $P_i(e^u,63e^{-u})$ in $u$ is the sum of
its nonconstant terms multiplied by the squares of their exponents,
hence is strictly positive.  Its derivative vanishes at $\log t$.
This proves the asserted unique minimum.  All profiles attain their
minima there, so monotonicity of $Q$ on the positive orthant gives a
minimum there also for the composite profile.  Theorem~\ref{thm:price}
applies to the expanded polynomial.

Conversely a constant profile or a minimum at an endpoint yields a
rational value.  An interior minimizer of a nonconstant profile is
a root of a nonzero polynomial over $\mathbb Q$ obtained by clearing
powers of $x$ from its derivative.  The value there is algebraic.
\end{proof}

\begin{corollary}\label{cor:residues}
The capacities of graph polynomials in $G,H$ map onto precisely the
real algebraic residues in $\mathbb R/\mathbb Z$.  Their pairwise
differences form $\overline{\mathbb Q}\cap\mathbb R$.  Every number
field with a specified real embedding has a generator that is a graph
capacity in that embedding.
\end{corollary}
\begin{proof}
For differences, apply Theorem~\ref{thm:residues} to $\xi$ and zero
with the same shift.  For the last assertion take any primitive
element and shift by an integer.
\end{proof}

For every $P_i$ produced above and every $r\ge1$ one has the strict
inequality $\alpha(P_i(G,H)^r)<\Theta(P_i(G,H))^r$.  Indeed one
component pattern chooses a bare $G$ in each position.  Its exact
contribution $7^r$ is strictly smaller than $t^r$, while every other
pattern contributes at most its value at $t$ by Theorem~\ref{thm:pair}.
Thus even a positive integral capacity can arise from this construction
without attainment at any finite length.

\begin{example}
Two irrational capacities can have an integral product that is
never attained.  Take
\[
      P(X,Y)=X^2+16Y,\qquad Q(X,Y)=63X+4Y^2 .
\]
Both profile derivatives vanish at $t=\sqrt[3]{504}\in(7,9)$.
Their values there are $3t^2$ and $189t/2$, respectively.  Each
has degree three over $\mathbb Q$, since $504$ is not a cube.
The capacity of $P(G,H)Q(G,H)$ is their product $142884$.
In every power the component pattern choosing $G^2$ from $P$ and
a bare $G$ from $Q$ at each use has positive imbalance.  Its strict
loss at $t$ proves nonattainment at every finite length.
\end{example}

\chapter{Identical initial powers in the polynomial family}
\label{ch:polynomialprefix}

Initial independence numbers can behave irregularly
\cite{AlonLubetzky}.  In the polynomial family a large positive
exponent in one position can force the same endpoint of the mixed
formula in every short product containing that position.  This permits
additional comparisons in auxiliary channels.

\begin{theorem}[Equal orders and bounded comparisons]\label{thm:prefix}
Fix integers $L\ge1$ and $h\ge0$ and a finite list of real algebraic
numbers $\xi_1,\ldots,\xi_s$.  There are graph polynomials
$F_i=P_i(G,H)$ of equal order with
$\Theta(F_i)\equiv\xi_i\pmod 1$.  For every $1\le r\le L$ and
every graph polynomial $B(G,H)$ whose monomials $G^uH^v$ satisfy
$v-u\le h$, the number
\[
         \alpha\bigl(B(G,H) F_{i_1}\cdots F_{i_r}\bigr)
\]
is independent of $i_1,\ldots,i_r$.  The capacities of the $F_i$
evaluate all nonnegative integer polynomials exactly as in
Theorem~\ref{thm:residues}.

Alternatively one may prescribe $\Theta(F_i)=a_0+b_0\xi_i$ for
common integers $a_0$ and $b_0>0$, chosen in the construction, with
all the same comparison and evaluation conclusions.
\end{theorem}

In particular one may choose $B=1$.  The comparison also allows
arbitrarily many auxiliary copies of $G$, and as many copies of $H$
as those copies of $G$ plus $h$.  The construction gives no bound
uniform in $L$ or $h$ on the order needed for these conclusions.

\section{Lifting integer representatives}

Use Lemma~\ref{lem:commongen} with $h_0=42$ and $D=\{0,7,63\}$.
Set $k=L+h$ and
\[
     W(X)=X^k(X-7)(X-63).
\]
We show that the natural homomorphism
\begin{equation}\label{eq:integersurject}
         \mathbb Z\longrightarrow\mathcal R/W(t)^2\mathcal R
\end{equation}
is onto and has finite image.  Both properties are useful.  Finiteness
alone permits a common scaling, while surjectivity permits individual
shifts without scaling.

For $u\in D$ set $I_u=(t-u)\mathcal R$.  Modulo $I_u$ every element
of $\mathcal R$ is represented by an integer by substitution of $u$ for
$t$.  Also $g(u)\in I_u$ since $g(t)=0$.  Suppose $t\equiv r\bmod I_u^j$
for an integer $r$ and some $j\ge1$.  Taylor expansion gives
\[
     g(r)+g'(r)(t-r)\equiv0\pmod{I_u^{j+1}},
\]
since $2j\ge j+1$.  Modulo $I_u$ choose an integer $c$ representing
$1/g'(t)$.  Then $cg'(r)-1\in I_u$, and multiplication of the
congruence by $c$ gives
\[
     t\equiv r-cg(r)\pmod{I_u^{j+1}}.
\]
It follows inductively that every $\mathcal R/I_u^j$ is generated
by the integers.  It is a quotient of $\mathbb Z/g(u)^j\mathbb Z$.

For distinct $u,v\in D$ the difference $u-v$ is a unit in
$\mathcal R$ because all its prime factors divide 42.  Hence the
three ideals are pairwise comaximal, as are their positive powers.
The Chinese remainder theorem identifies the target of
\eqref{eq:integersurject} with the product of the quotients for
$I_0^{2k}$, $I_7^2$ and $I_{63}^2$.  Their additive orders are
pairwise coprime by the last part of Lemma~\ref{lem:commongen}.
The integer version of the same theorem therefore gives a single
integer representative for every tuple.  This proves the claim.

\section{Keeping all short products fixed}

\begin{proof}[Proof of Theorem~\ref{thm:prefix}]
By \eqref{eq:integersurject} choose integers $n_i$ with
$\zeta_i=\xi_i+n_i\in W(t)^2\mathcal R$.  For the alternative
assertion instead take $\zeta_i=b_0\xi_i$ with $b_0$ the order
of the finite quotient.  Write $B_i=W^2 C_i$ for an integer polynomial
with $B_i(t)=\zeta_i$.  Since $B_i'(t)\in W(t)\mathcal R$ and
$g'(t)$ is a unit, some $E_i\in\mathbb Z[X]$ satisfies
\[
       E_i(t)=\frac{B_i'(t)}{W(t)g'(t)} .
\]
Here $W(t)\ne0$.  Then $D_i=B_i-WgE_i$ is divisible by $W$, takes
value $\zeta_i$ at $t$, and has derivative zero there.

Use one common correction $qV$ from Lemma~\ref{lem:positivitycorrection}
and one sufficiently large common integer $a_0$ to transform
$D_i+qV+a_0$ into graph polynomials
\[
        P_i(X,Y)=z+w_0Y+A_i(X),\qquad A_i(0)=0 .
\]
As before their capacities equal $a_0+\zeta_i$ and all minimize
at $t$.  Here $z,w_0$ are common to the list.  The polynomials $A_i$
have identical terms of degrees less than $k$, and $A_i(7)$ and
$A_i(63)$ do not depend on $i$.  The latter evaluation gives equality
of orders because $|V(F_i)|=P_i(63,63)$.

Let $P_{\rm low}$ consist of the common terms obtained by discarding
$X^j$ for $j\ge k$.  In the product in the theorem, patterns using
only $P_{\rm low}$ in the $r$ variable factors already contribute a
common amount.  In any other pattern some factor contributes at
least $k$ to the difference of the two exponents.  The other $r-1$
factors contribute at worst $-(r-1)$, and the auxiliary factor contributes
at worst $-h$.  The total is at least $k-(r-1)-h\ge1$.  For each of
these patterns Theorem~\ref{thm:pair} evaluates its independence number
at $(7,9)$.  Their combined contribution is therefore
\[
     B(7,9)\left(\prod_{\ell=1}^r P_{i_\ell}(7,9)
                   -P_{\rm low}(7,9)^r\right),
\]
which is also common.  This proves all the assertions.
\end{proof}

Applying the affine version to $0,1,\xi$ shows that every nonzero real
algebraic number is a ratio of two nonzero capacity differences in a
single family passing all these comparisons.  The individual shifts in
the residue version need not agree.  To obtain exact unscaled differences
with a common shift while also controlling the optimal words themselves,
we next allow joins.

\chapter{A finite-length bound for several joined alphabets}
\label{ch:commonpartial}

This chapter supplies the quantitative step for hiding algebraic
differences.  In a single channel use there will be a choice among
several alphabets, each with its own polynomial.  Distinctions count
only when both inputs use the same alphabet.  Splitting this use into
several positions with blanks will preserve all distinctions.  The
resulting number of positions will cost a constant factor in the length
bound.

\section{An estimate with nonidentical positions}

Fix $7<t<9$ and $m\ge1$.  In position $\nu$ take a graph $X_\nu$
that is a disjoint sum of labeled copies of
\[
       1,\quad G,G^2,\ldots,G^m,\quad H .
\]
Here $1$ denotes the one-vertex graph.  Call a summand $C$ and set
$d_C=0,j,-1$ for $1,G^j,H$, respectively.  Its value $p_C$ is
$1,t^j,63/t$, respectively.  Put $T_\nu=\sum_{C\subset X_\nu}p_C$,
summing over labeled summands, even for repeated copies.  Suppose
\begin{equation}\label{eq:meanzeroprices}
    \sum_{C\subset X_\nu} d_C p_C=0,\qquad
    \sum_{\substack{C\subset X_\nu\\ d_C=0}} p_C\le T_\nu/2 .
\end{equation}
The first condition is stationarity of the profile at $t$.  The second
allows a small number of isolated vertices, which we shall use to
equalize integer shifts.

A partial word specifies one letter in each position of a set $S$ and
leaves the other positions blank.  In a partial code two words must be
distinguished in a position specified in both.  We write $S(w)$ for
the specified set of a word $w$.

\begin{lemma}\label{lem:correlatedpartial}
There is $\epsilon=\epsilon(t,m)>0$ such that for every $\ell\ge1$
and every partial code $\mathcal A$ on these $\ell$ positions,
\begin{equation}\label{eq:correlatedpartial}
    \sum_{w\in\mathcal A}
    \left(1+\epsilon\,\frac{|S(w)|}{\ell}\right)
          \prod_{\nu\in S(w)} T_\nu^{-1}\le1 .
\end{equation}
The constant is independent of the multiplicities of the summands.
\end{lemma}

\begin{proof}
First fix a summand label $C_\nu$ at every position.  Keep the words
matching these labels wherever they are specified.  Write $g,h$ for
the total number of elementary $G,H$ coordinates specified by a retained
word.  We have two bounds on the same collection,
\begin{equation}\label{eq:twopartialprices}
       \sum_{\rm retained}7^{-g}9^{-h}\le1,\qquad
       \sum_{\rm retained}9^{-g}7^{-h}\le1 .
\end{equation}
Indeed the two endpoint estimates in Theorem~\ref{thm:pair} hold for
products with arbitrary repetitions, so Lemma~\ref{lem:blank} applies
separately to each.  More concretely, for the first inequality test
each $H$ position by a random clique covering each letter with
probability $1/9$, independently.  A word survives its specified tests
with probability $9^{-h}$.  Survivors must be distinguished in their
specified $G$ positions.  If $g_0$ is the total number of elementary
$G$ positions in the fixed labels, filling the blanks from a seven-letter
independent set yields $7^{g_0-g}$ words per survivor in a code of
size at most $7^{g_0}$.  Take expectations and then exchange the roles
of the two graphs.

For the moment choose the labels independently with probabilities
$p_C/T_\nu$.  Put
\[
    u=\log(t/7),\quad v=\log(9/t),\quad
    \lambda=\frac{v}{u+v},\quad
    B(x)=\lambda e^{ux}+(1-\lambda)e^{-vx}.
\]
A partial word with total difference $D=g-h$ contributes
$B(D)\prod_{\nu\in S(w)}T_\nu^{-1}$ in expectation to the convex
combination of \eqref{eq:twopartialprices} with coefficients
$\lambda,1-\lambda$.  The factor $B$ has $B(0)=1$, $B'(0)=0$
and $B''>0$.  Thus for every nonzero integer $D$ we have
$B(D)\ge1+\gamma$, where
$\gamma=\min(B(-1),B(1))-1>0$.

For $D=0$ the two endpoint bounds have given no gain.  We change
the law in two steps.  First, at position $\nu$ let $\rho_\nu$ be
the original probability that $d_C=0$.  Multiply the probabilities
of these labels by $1+\delta/\ell$, and those of all others by
\[
       1-\frac{\rho_\nu}{1-\rho_\nu}\frac{\delta}{\ell}.
\]
Here $0<\delta\le1/4$ will be fixed below.  The probabilities still
sum to one, and their $d_C$ mean is still zero.  The latter multiplier
is at least $1-\delta/\ell$ by \eqref{eq:meanzeroprices}.

Second, relative to this modified independent law use the density
\begin{equation}\label{eq:correlateddensity}
  1+\beta\left(\operatorname{Re}
       \prod_{\nu=1}^{\ell}(1+\mathrm i z d_{C_\nu})-1\right),
  \qquad
  z=\frac{1}{10m\sqrt{\ell}},\quad
  \beta=\frac{\gamma}{10(1+\gamma)} ,
\end{equation}
where $\mathrm i^2=-1$.  Its expectation is one because the factors
are independent and each has mean one.  The modulus of the product
is at most $\exp(\ell z^2m^2/2)<2$, so the density is positive.
Conditional on the labels in $S(w)$, the expected density is the same
expression restricted to those positions.  Denote this conditional
expectation by $K(w)$.

Let $r$ be the number of specified positions with nonzero $d_C$, and
$s$ the number with $d_C=0$.  If $D\ne0$, then
\[
       B(D)K(w)\ge(1+\gamma)(1-3\beta)\ge1+\gamma/2.
\]
For $D=0$ put $A=\sum_{\nu\in S(w)} z^2d_{C_\nu}^2$.  We have
$rz^2\le A\le1/100$.  The restricted product in
\eqref{eq:correlateddensity} has modulus at least
$\exp(A/4)\ge1+A/4$ by $\log(1+x)\ge x/2$ for $0\le x\le1$.
Its argument is a sum of arctangents whose linear terms cancel.
Since $|\arctan x-x|\le |x|^3/3$ and $|zd_C|\le1/10$, the absolute
value of this sum is at most $A/30$.  Consequently its real part
is at least
\[
     (1+A/4)(1-A^2/1800)\ge1+A/5 .
\]
It follows in both cases that
\[
      B(D)K(w)\ge1+c\,r/\ell,\qquad
      c=\min\{\gamma/2,\ \beta/(500m^2),\ 1\}.
\]
Now take $\delta=c/4$.  Including the change from the original
probabilities, the factor multiplying
$\prod_{\nu\in S(w)}T_\nu^{-1}$ in the averaged bound is at least
\begin{align*}
     (1+c r/\ell)(1-\delta/\ell)^r(1+\delta/\ell)^s
     &\ge (1+c r/\ell)(1-\delta r/\ell)(1+\delta s/\ell)\\
     &\ge 1+\delta(r+s)/\ell .
\end{align*}
For the last step use $r/\ell\le1$ and $c\le1$.  Averaging
\eqref{eq:twopartialprices} proves \eqref{eq:correlatedpartial}
with $\epsilon=\delta$.  The small increase in the probabilities of
the isolated vertices is essential for words for which $r=0<s$.
\end{proof}

\section{A choice among alphabets at each use}

For each physical position $i$ take between one and $k_0$ graphs
$X_{i,a}$ as above, called branches, and form
\[
     Y_i=\bigvee_a X_{i,a},\qquad
     J_i=E_R\vee Y_i .
\]
A join places all possible edges between different summands.  Denote
the independent side of size $R$ by $I$, identifying its labels in
all positions.  Assume
\begin{equation}\label{eq:pricecontrol}
         R\le T_{i,a}\le R+\Delta
\end{equation}
for all branches.  The next estimate will later be applied before any
edge additions.

\begin{lemma}\label{lem:branchstrict}
Set $\eta=\epsilon/k_0$, with $\epsilon$ from
Lemma~\ref{lem:correlatedpartial}.  Suppose $j\Delta/R\le \eta/4$.
On any $d$ of the $j$ physical positions, $1\le d\le j$, every
partial code $\mathcal A$ on the $Y_i$ with no all-blank word
satisfies
\[
      \sum_{w\in\mathcal A}R^{-|S(w)|}
       \le1-\frac{\kappa}{d},\qquad
      \kappa=\frac{\eta}{2(1+\eta)} .
\]
\end{lemma}
\begin{proof}
Introduce a position for each pair $(i,a)$ in the chosen layout.
A letter of $X_{i,a}$ specifies just the corresponding position
among the branches at $i$.  A blank specifies none.  Two letters
distinguished in $Y_i$ necessarily lie in the same branch.  Thus this
operation gives a partial code of length $\ell\le k_0d$ without changing
the number of specified letters of any word.  Apply
\eqref{eq:correlatedpartial} there.  For $r=|S(w)|\ge1$ we have
\[
  (1+\Delta/R)^r\le e^{r\Delta/R}
       \le 1+\frac{\eta r}{2d},\qquad
  \frac{1+\eta r/(2d)}{1+\eta r/d}\le1-\kappa/d .
\]
The first inequality on the exponential uses $r\Delta/R\le1/4$.
These bounds and \eqref{eq:pricecontrol} give the stated result by
comparing each summand.
\end{proof}

\section{The cost of leaving the independent side}

\begin{proposition}\label{prop:joinedsecond}
Under the preceding assumptions, for $R$ sufficiently large in terms
of $\kappa$, the largest code in $J_1\cdots J_j$ containing any word
outside $I^j$ has size
\begin{equation}\label{eq:exactsecond}
      R^j-\min_{1\le i\le j}\{R-\alpha(Y_i)\}.
\end{equation}
The loss is at least $\kappa R$.  In particular $I^j$ is the unique
maximum code.  More generally, in any code with deficit less than
$\kappa R^2/3$ from $R^j$, each word has at most one coordinate outside
$I$.  The words with such a coordinate replace disjoint full lines
of $I^j$ by independent sets of letters in the corresponding $Y_i$.
\end{proposition}

\begin{proof}
For a code $\mathcal D$ write $M=|Z|$ where $Z=I^j\setminus\mathcal D$.
A word with outside positions $S$ forbids every pure word agreeing
with it off $S$.  These $R^{|S|}$ pure words form a coordinate subcube
of $Z$.  Thus if $M=0$ there is nothing to prove about the structure
and no outside word is possible.

For each $y\in Z$ keep the words agreeing with $y$ at all their pure
positions and erase their pure positions to blanks.  All distinctions
between retained words occur where both letters lie outside $I$, so
this gives an injective projection to a partial code with no all-blank
word.  Let $d(y)$ count the directions in which the whole coordinate
line through $y$ belongs to $Z$.  All specified positions of all
retained words lie in these directions.  If $d(y)=0$ there are no
retained words.  Otherwise use Lemma~\ref{lem:branchstrict} restricted
to the $d(y)$ directions.  Summing over $Z$ counts each outside word
with total weight $R^{|S|}R^{-|S|}=1$, yielding
\begin{equation}\label{eq:outsidecharge}
       R^j-|\mathcal D|\ge
       \kappa\sum_{y\in Z}\frac{1}{\max(1,d(y))}.
\end{equation}

Let $U$ be uniform on $Z$, with $U_{-i}$ denoting all its coordinates
other than $i$.  We use the entropy chain rule and the fact that
conditioning reduces entropy \cite[Chap.~2]{CoverThomas}.  Given
$U_{-i}$ the missing coordinate is uniform on its fiber, contributing
$\log R$ in a full fiber and at least zero in all other fibers.  Hence
\[
    (\log R)\mathbb E d(U)\le\sum_i H(U_i\mid U_{-i})
       \le\sum_i H(U_i\mid U_1,\ldots,U_{i-1})=\log M .
\]
Using $1/\max(1,x)\ge1/(1+x)$ and convexity in
\eqref{eq:outsidecharge} gives
\[
        R^j-|\mathcal D|\ge\frac{\kappa M}{1+\log_R M}.
\]
This bound is increasing for $M\ge1$ and $R\ge3$.  A word with two or
more outside positions would force $M\ge R^2$, hence a deficit of
at least $\kappa R^2/3$.

For smaller deficit each outside word excludes one full line of
pure words.  Two distinct excluded lines cannot intersect.  If they
did, the partial code at an intersection point would contain words
with disjoint singleton supports.  For a fixed line in direction $i$
all replacements agree off $i$, so at most $\alpha(Y_i)$ of them are
possible.  Conversely one can replace one full line by a maximum
independent set of $Y_i$, keeping every pure word off that line,
since the latter differ in a pure position outside direction $i$.
This gives \eqref{eq:exactsecond} when $\kappa R^2/3>R$.  Finally
Lemma~\ref{lem:branchstrict} with $d=1$ bounds
$\alpha(Y_i)/R\le1-\kappa$.
\end{proof}

\chapter{Prescribing capacity under edge additions}
\label{ch:monotone}

Adding edges can only remove codes.  We show that this elementary
monotonicity is sufficient to prescribe an entire finite table of
algebraic excesses, provided the common independence number can be
chosen large enough.  The number of edges per operation is bounded
independently of the desired length of agreement.  The size constants
may depend on the whole table.

For a graph $F$ and a set $D$ of missing edges let $F[D]$ have the same
vertices and edge set $E(F)\cup D$.  Write $[s]=\{1,\ldots,s\}$.

\begin{theorem}[Prescribed monotone table]\label{thm:monotone}
Let $f:2^{[s]}\longrightarrow\overline{\mathbb Q}\cap[0,\infty)$
satisfy $f(A)\ge f(B)$ whenever $A\subseteq B$.  There are constants
$C,b>0$ depending only on this finite table such that, for integers
\[
       L\ge1,\qquad n\ge CL,\qquad N\ge n+CL ,
\]
there exist a graph $F$ of order $N$, a set $I$ of $n$ of its vertices
and pairwise disjoint sets $D_1,\ldots,D_s$ of missing edges satisfying
\begin{equation}\label{eq:edgescontrol}
      |D_i|\le 3\sum_{A\subseteq[s]:\,i\notin A}
                          \lceil1000 f(A)\rceil .
\end{equation}
For $S\subseteq[s]$ put $F_S=F[\bigcup_{i\in S}D_i]$.  Then
\begin{equation}\label{eq:tableexact}
      \alpha(F_S)=n,\qquad \Theta(F_S)=n+f(S).
\end{equation}
Every nonzero polynomial with nonnegative integer coefficients in
the $F_S$ evaluates exactly on their capacities.

Every graph $F[D]$ with $D\subseteq\bigcup_iD_i$ is connected of
diameter two.  In every product of $1\le j\le L$ such graphs, with
arbitrary choices and repetitions, the codes of size greater than
$n^j-bL$ are precisely all subsets of $I^j$ of those sizes.  Thus
$I^j$ is the unique maximum code, even when individual edge additions
within the sets are performed in any order.
\end{theorem}

The capacity formula concerns the completed operations.  During a
partial operation the finite-length conclusion continues to hold,
while monotonicity sandwiches the capacity between the adjacent
completed choices.

\section{From common upper bounds to exact arithmetic}

We record the elementary closure argument to specify which upper
bounds must hold also after editing.  On a family of graphs, say that
a list of positive numbers $T_X$ bounds all products if
$\alpha(X_1\cdots X_r)\le\prod_iT_{X_i}$ for every finite list with
repetitions.  The empty product has value one.

\begin{lemma}\label{lem:pricedclosures}
If numbers bound all products, the property is preserved on adjoining
disjoint sums with the sum of their numbers, products with the product
of their numbers and joins with the maximum of their numbers.
Whenever each graph in a family has capacity equal to its assigned
number, every graph polynomial in the family evaluates exactly on
those capacities.
\end{lemma}
\begin{proof}
Products require only regrouping.  For sums expand by the chosen
summand in each position and add the bounds.  For a join split a
position into a separate position for each of its alternatives.  An
input specifies its own alternative and leaves all others blank.
Any distinguishing position gives two specified letters in the same
alternative.  Applying Lemma~\ref{lem:blank} to the expanded partial
code bounds the sum of the products of the reciprocal numbers, with
one factor for each original position.  Replacing each number at a
split position by the maximum decreases these reciprocal weights.
This proves the claim, including products containing both split and
unsplit positions.

For exactness the upper bound follows by taking arbitrary powers.
The lower bound for products follows from concatenating codes.
For a sum $X+Y$ and $0<x<\Theta(X)$, $0<y<\Theta(Y)$ there are
constants $c_X,c_Y>0$ with $\alpha(X^r)\ge c_X x^r$ and
$\alpha(Y^r)\ge c_Y y^r$ for every $r\ge0$, by convergence of the
roots.  Expanding the $r$th power of the sum gives a code of size at
least $c_Xc_Y(x+y)^r$.  Take roots and then increase $x,y$ to the
capacities.  For joins use the inclusion of each alternative as an
induced subgraph.  Iterating these lower bounds proves exactness.
\end{proof}

\section{Construction of the table}

\begin{proof}[Proof of Theorem~\ref{thm:monotone}]
We first describe the alphabets before adding isolated and universal
vertices.  Choose the common point of Theorem~\ref{thm:residues}
in $(7,15/2)$ for the full list $\xi_A=f(A)$.  Retain the entire
family \eqref{eq:rawcomponent}, before selecting a fixed $q$.  In that
formula $c_A$ may depend on $A$ whereas $a,w,m$ are common.
Let $c_*=\min_A c_A$ and
\[
       R=aq-c_* .
\]
For every sufficiently large integer $q$ form the branch
\begin{equation}\label{eq:monotonebranch}
       X_A= E_{c_A-c_*}
            +\sum_{j=1}^m v_{Aj}(q)\,G^j
            +qw\,H .
\end{equation}
Empty summands are omitted.  Its profile at $t$ has value
$T_A=R+f(A)$ and derivative zero.  Thus $\Theta(X_A)=T_A$.
The number of isolated vertices in this display is independent of $q$.
For all large $q$ both conditions in \eqref{eq:meanzeroprices} hold
for every branch.  This is where the treatment of zero differences
in Lemma~\ref{lem:correlatedpartial} lets us use one common $R$.

Form
\[
          J=E_R\vee\left(\bigvee_{A\subseteq[s]}X_A\right).
\]
The copies of $H$ in a branch are distinct labeled summands.  For
each $i\notin A$ reserve $\lceil1000 f(A)\rceil$ of these copies,
with disjoint reservations for different $i$.  This is possible
for all sufficiently large $q$, since the total needed per branch
is fixed and $w>0$.  In every copy reserved for $i$ put the three
missing edges of Lemma~\ref{lem:edit} into $D_i$.  This gives
\eqref{eq:edgescontrol} and disjointness.  The edges remain missing
in $J$ because joining different branches does not affect any pair
within the same copy.

\paragraph{Capacity after a choice of operations.}
Use the common exponent
$\lambda=\log(9/t)/\log(9/7)>1/2$.  The bounds of
Lemma~\ref{lem:edit} assign $t$ to $G$, $63/t$ to $H$, and
\[
           (63/t)(1-1/1890)^\lambda
\]
to a copy of $H$ after the three additions.  They bound all products
of these graphs together, by geometric interpolation of the same
two endpoint inequalities.  Relative to an unedited copy the
decrease in this upper bound is at least
\[
       \frac{63}{t}\frac{\lambda}{1890}>\frac1{1000},
\]
using concavity of the power $\lambda$.  Consequently
Lemma~\ref{lem:pricedclosures} bounds every edited branch by the sum
of the corresponding numbers in \eqref{eq:monotonebranch}.

After completing exactly the operations in $S$, a branch $A$ with
$S\subseteq A$ is unchanged.  If $S\not\subseteq A$, choose
$i\in S\setminus A$.  The reservations for this $i$ alone lower the
bound to at most $R$ whenever $f(A)>0$, and if $f(A)=0$ it was
already $R$.  The maximum over the independent side and all branches
is therefore
\[
       \max\{R,\ \max_{A\supseteq S}(R+f(A))\}=R+f(S).
\]
The unaffected branch $A=S$ attains this capacity.  In particular
the upper bounds on all products of the $J[\bigcup_{i\in S}D_i]$
are exact as capacities, even for mixtures of different $S$.

\paragraph{Length and order.}
Now take $q=q_0 L$ with $q_0$ a sufficiently large fixed positive
integer.  Use $k_0=2^s$ and $\Delta=f(\varnothing)$ in
Lemma~\ref{lem:branchstrict}.  Since $R=aq_0L-c_*$ and $a>0$, we
can ensure all preceding size conditions, $R\ge a q_0L/2$,
$L\Delta/R\le\eta/4$, and the size requirement of
Proposition~\ref{prop:joinedsecond} simultaneously for every $L\ge1$.
Before editing, every power through length $L$ has the pure code on
$E_R$ as unique maximum and loses at least $\kappa R$ words if any
branch letter occurs.  Adding any subset of the designated edges in
each position preserves the pure code and can only remove other codes.
The same bound thus holds for every such mixed product.

Adjoin $n-R$ isolated vertices by disjoint union.  By increasing $C$
we can ensure $n\ge R$ for $n\ge CL$.  The pure side together with
these vertices forms $I$ of size $n$.  The capacity increases by $n-R$
by Lemma~\ref{lem:pricedclosures}.  At each finite length, partition
the product according to the positions using the new isolated letters
and the particular letters used there.  The parts are disjoint with
no edges between different parts.  Their pure maxima sum to $n^j$
by the binomial formula.  Any outside word costs at least $\kappa R$
in its own part and no part can exceed its pure maximum.

Each $X_A$ has order $O(q)$, since the degrees are fixed and each
multiplicity is affine in $q$.  The order before the final padding is
$n+\sum_A |V(X_A)|=n+O(L)$.  Increase $C$ once more to permit at
least one universal vertex when padding to any $N\ge n+CL$.  Such
vertices are adjacent to each other and to every old letter.  A
universal occurrence cannot supply a distinction, so replacing it by
any old letter preserves every distinction.  This proves equality of
all mixed independence numbers before and after padding, and the
claim about graph polynomials follows by expanding the powers of
any such polynomial into mixed products.  Moreover if a code uses
a universal occurrence, replace that occurrence by a branch letter
and all other universal occurrences by old letters.  The resulting
code has the same size and incurs the preceding loss.  Taking
$b=\kappa a q_0/2$ proves the claimed bound.  A universal vertex
gives diameter at most two, and two distinct vertices in $I$ give
diameter at least two, after ensuring $n\ge2$.
\end{proof}

\begin{example}[A threshold for the number of operations]
Given $1\le k\le s$, take $f(S)=\sqrt2$ for $|S|<k$ and $f(S)=0$
otherwise.  The first $k-1$ completed operations in any order leave
the capacity exactly $n+\sqrt2$.  The next brings it to $n$.  All
initial optimal codes and the specified near-optimal codes persist.
For this example one may retain only the branches indexed by the
$(k-1)$-element sets.  Every smaller $S$ is contained in such a set,
and for $|S|\ge k$ all branches have upper bound at most $R$.
\end{example}

\section{A smaller construction for additive tables}

\begin{theorem}[Independent erasures]\label{thm:switches}
For any finite nonempty list of nonnegative real algebraic numbers
$\xi_1,\ldots,\xi_s$, all conclusions of Theorem~\ref{thm:monotone}
hold for the table
\[
         f(S)=\sum_{i\notin S}\xi_i
\]
with the smaller edge counts
$|D_i|=3\lceil1000\xi_i\rceil$.  Each $D_i$ is supported on vertices
disjoint from those of all other operations.
\end{theorem}

\begin{proof}
Use \eqref{eq:monotonebranch} with the list of $s$ values $\xi_i$
in place of the table, taking the same $t,q,R$ across the list.
For each $i$ form $J_i=E_R\vee X_i$ with a private copy of $E_R$.
Use the stated number of edges on $\lceil1000\xi_i\rceil$ bare
copies of $H$ in $X_i$.  The capacities of $J_i$ before and after
its operation are $R+\xi_i$ and $R$ by the same product bounds
and the lower bounds from $X_i$ and $E_R$, respectively.
Take the disjoint sum of these $s$ joins, followed by $n-sR$
isolated vertices and the final universal padding.  The constants
can be increased so that $sR\le n$ and at least one padding vertex
is available.  Lemma~\ref{lem:pricedclosures} gives the capacity
table and the mixed arithmetic.

For the finite code bound partition a product according to the chosen
summand in each position, treating each new isolated letter as a
summand.  In each part the nontrivial positions form a product of the
$J_i$ with arbitrary repetitions.  Proposition~\ref{prop:joinedsecond}
applies before editing with $k_0=1$ and $\Delta=\max_i\xi_i$.  Thus
every part using an outside letter loses at least $\kappa R$ words
from its pure maximum.  The maxima sum to $n^j$, and the same padding
and deletion-of-codes arguments as above finish the proof.
\end{proof}

\begin{corollary}[Exact excesses on one labeled set]\label{cor:onealphabet}
Given a finite list of nonnegative real algebraic numbers and integers
$L,n,N$ as above with sufficiently large list-dependent $C$, there
are connected diameter-two graphs $F_i$ of order $N$ with
\[
       \alpha(F_i)=n,\qquad \Theta(F_i)=n+\xi_i .
\]
They have the same pure and near-optimal codes in every mixed product
through length $L$, and all graph polynomials evaluate exactly on their
capacities.  At most $3\lceil1000\xi_i\rceil$ specified edge additions
bring $\Theta(F_i)$ to $n$ while preserving those codes.
\end{corollary}
\begin{proof}
In Theorem~\ref{thm:switches} perform all operations except $i$
to obtain $F_i$.  The remaining operation gives the last assertion.
\end{proof}

For $\xi_i>0$ at least one individual edge in this last operation
decreases capacity by at least $\xi_i/(3\lceil1000\xi_i\rceil)$, by
summing successive decreases.  The argument identifies the set of
edges and guarantees the existence of such a step.  For an increasing
list $0=\zeta_0<\zeta_1<\cdots<\zeta_s$, applying the additive theorem
to $\xi_i=\zeta_i-\zeta_{i-1}$ and performing operations in descending
order realizes the entire list in reverse along one chain of graphs.

In particular $0,1,\sqrt2,\sqrt[3]2$ can be realized as the excesses
along a single chain, ordered by size.  Taking $n=\lfloor N/2\rfloor$
and $L=\lfloor N/(3C)\rfloor$ for large $N$ makes both the length of
agreement and the allowed additive loss proportional to $N$.
The constants here depend on the specified algebraic list.

\chapter{Rational values from one critical point}\label{ch:digits}
The qualitative construction allows the shift to depend on the entire list. For a denominator with repeated small prime factors it pays to use a rational critical point and distribute the required precision among several powers.

\begin{theorem}\label{thm:digits}
Suppose $a\ge2$, $m\ge1$ are integers and the denominator of a rational $r$ divides $a^m$. Put $t=7+1/a$. If
\[
r\ge 20(m+2)a^2 t^{m+1},
\]
then a graph of Shannon capacity exactly $r$ exists on at most
\[
\lfloor r\rfloor+100(m+2)a^2 63^{m+1}
\]
vertices. Three specified additional edges at a common vertex reduce the capacity by at least $1/1000$, with no change to the independence number. There is also a one-edge pair on the same number of vertices with capacities $r$ and strictly below $r$ and with equal independence numbers. The latter choice of edge is existential.

\end{theorem}
In particular, for $k=p^e$ with $p$ fixed prime, \textbf{every} reduced rational of denominator $k$ above a threshold $\exp(O(\sqrt{\log k}))$ occurs. The graph needs only $\lfloor r\rfloor+\exp(O(\sqrt{\log k}))$ vertices. Thus some rational capacities have denominators larger than every fixed polynomial in the order of the graph. This also holds for connected diameter-two graphs by adding one universal vertex. Such a vertex never distinguishes two letters, hence replacing it by any old letter preserves codes.

\section{Interpolating an arbitrary residue}
\begin{proof}[Proof of Theorem~\ref{thm:digits}]

Write $b=7a+1$, so $t=b/a$. Choose digits $0\le d_i<a$ for $1\le i\le m$ with
\[
D(X)=\sum_{i=1}^m d_i X^i,\qquad D(t)\equiv r\pmod1.
\]
To do so, represent $a^m r$ modulo $a^m$ by $\sum_i d_i b^i a^{m-i}$. Starting with $i=m$ and descending, each digit corrects the next base-$a$ place because $b$ is a unit modulo $a$.

We now choose $S(X)=\sum_{i=0}^m s_i X^i$ with nonnegative integer coefficients such that
\[
\sum_{i=0}^m s_i b^i a^{m-i}\equiv -a^{m-1}D'(t)\pmod {63a^{m+1}}.
\]
The right side is integral. Again take $i=m,\ldots,1$ in that order. With $s_{m+1}=0$ choose the least integer $s_i\ge t s_{i+1}$ in the residue class modulo $a$ that corrects the next digit. For $s_0$ the remaining discrepancy is divisible by $a^m$. Divide it by $a^m$ and choose the least integer $s_0\ge t s_1$ in the required class modulo $63a$. We may add $63a$ to $s_0$ if all digits and coefficients vanish.

Set
\[
F(X)=D(X)+(aX-b)S(X)+b s_0.
\]
Its constant term vanishes and all other coefficients are nonnegative by the inequalities $a s_{i-1}\ge b s_i$. Its derivative at $t$ is $D'(t)+aS(t)=63a^2\ell$ for some positive integer $\ell$, by the congruence. Hence
\[
P(X,Y)=F(X)+b^2\ell Y
\]
has profile $f(x)=P(x,63/x)$ with $f'(t)=0$, and
\[
f(t)=F(t)+tF'(t)=D(t)+b s_0+63ab\ell\equiv r\pmod1.
\]
For the size bounds the coefficient of $X$ in $F$ is at most $64a^2$. Each coefficient from degree two to $m+1$ is at most $2a^2$, directly from the digit choices. Thus for $x\ge7$,
\[
F(x)\le 64a^2 x+2a^2\sum_{i=2}^{m+1}x^i
\le 20a^2 x^{m+1}.
\]
Since $tF'(t)\le(m+1)F(t)$ we get $f(t)\le20(m+2)a^2t^{m+1}$. Add $r-f(t)$ isolated vertices, a nonnegative integer, equivalently a constant in $P$. Since the profile is convex in $\log x$, Theorem~\ref{thm:price} gives the exact capacity. The vertex count before padding is $F(63)+63b^2\ell=F(63)+t^2 F'(t)$. Bounding the latter term by $(m+1)tF(t)$ and using $t\le 15/2$ gives the claimed order bound.

Edit a single bare $H$ summand, available since $\ell\ge1$. Use Lemma~\ref{lem:edit} at $x=t$ with $\lambda=\log(9/t)/\log(9/7)$. Expansion over all component patterns gives a drop of at least $(63/t)\lambda/1890>1/1000$ by concavity, since $t\le15/2$ implies $\lambda>1/2$. The three edits preserve independence throughout. At the first strict decrease the preceding graph has capacity $r$, proving the one-edge assertion.

\end{proof}
\section{Denominator growth}

For $k=p^e$ take $a=p^{\lceil\sqrt e\rceil}$ and $m=\lceil\sqrt e\rceil$. The threshold and the order overhead are $\exp(O_p(\sqrt{\log k}))$. Choosing the least rational above the threshold with fractional part $1/k$ gives the superpolynomial denominator assertion. More generally, for $k=\prod_p p^{e_p}$ take $a=\prod_p p^{\lceil e_p/m\rceil}$, so $a\le k^{1/m}\prod_{p\mid k}p$. With $m=\lceil\sqrt{\log k}\rceil$ the same estimates give a threshold and order overhead of at most
\[
\left(\prod_{p\mid k}p\right)^2\exp(O(\sqrt{\log k})).
\]
In particular they are $k^{o(1)}$ whenever the product of the distinct prime divisors is $k^{o(1)}$.

\begin{corollary}\label{cor:many}
Graphs in $\mathcal P$ of order at most $N$ realize $\exp(\Omega(\log^2 N))$ distinct capacities in a single unit interval, with a common reduced denominator $2^{\Theta((\log N)^2)}$.
\end{corollary}
\begin{proof}
Use $a=2^s,m=s$. Take the ceiling of the sufficient threshold as the integer part and each odd numerator less than $2^{s^2}$ over this denominator as the fractional part. The order bound is $\exp(O(s))$. Choose $s$ a sufficiently small constant times $\log N$, rounded down.
\end{proof}

\section{An interpolation at denominator four}

The construction can be checked without algebraic number computations. Take $a=2$, $m=2$ and require fractional part $1/4$. Then $t=15/2$, $D=X^2$ and $S=111+X$ work. Indeed
\[
 D(t)\equiv\tfrac14\pmod1,\qquad
 D'(t)+2S(t)=252=63\cdot2^2 .
\]
Here the graph polynomial and its value are
\[
 P=207X+3X^2+225Y,\qquad P(t,63/t)=14445/4.
\]
The two terms in the derivative of the profile are $207+6t=252$ and $-225\cdot63/t^2=-252$. In particular the rationality comes from cancellation at an interior stationary point. The independence number is $207\cdot7+3\cdot49+225\cdot7=3171$. Proposition~\ref{prop:finite} shows that the normalized code sizes have order $n^{-1/2}$ despite this exact rational value.

There is considerable freedom in the integer part. Adding an isolated letter adds one to both the independence number and capacity, leaving the excess unchanged. In contrast, keeping $t$ fixed and changing $S$ in the kernel of the congruence generally changes both the order and the excess. The next construction reduces the order for this particular denominator by using a different pair of graphs. For $k=4,u=1$, it has 100 vertices, independence number 14 and capacity $57/4$.

\chapter{Rational values from partitions}\label{ch:blocks}

There are two costs in a prescription of $\Theta$. One is the size of
the integer that must be added to a requested fractional part. The other
is the number of vertices needed to realize the result. We first give
a direct construction that is economical in the first sense. Its values
are certified by the Lov\'asz number, so that different denominators can
be combined without losing control of capacity.

\section{An exact packing inside the construction}

For $k\ge2$ and $1\le u<k$ put
\[
 b=k+u,\qquad N=b(k+1),\qquad \tau=N/k=b+1+u/k,\qquad
 d=\begin{cases}
 2&\text{if }u\le k-2,\\
 3&\text{if }u=k-1 .
 \end{cases}
\]
No coprimality is needed in this construction. Let $\vartheta$ denote
the Lov\'asz number.

\begin{theorem}\label{thm:partition}
There is a graph $W_{k,u}$ on $2dN$ vertices with
\[
 \alpha(W_{k,u})=dk+b+1,\qquad
 \Theta(W_{k,u})=\vartheta(W_{k,u})=dk+b+1+u/k .
\]
In every power of length $j$ the ratio of its independence number to
$\Theta(W_{k,u})^j$ is at least
$\Pr\{\operatorname{Bin}(j,\tau/(dk+\tau))\le j/2\}$.
\end{theorem}

\begin{proof}
Use the set of triples
\[
 \mathcal E=\{(i,i+j,2i+j)\bmod b:
        i\in\mathbb Z/b\mathbb Z,\quad 0\le j\le k\}.
\]
The first two entries recover $i$ and $j$ since $b\ge k+1$.
Partition the $N$ points by each of the first $d$ coordinates.
In the first two partitions all classes have size $k+1$. When the third
is needed, $b=2k-1$ is odd, and for each $j$ there is one solution
of $2i+j=z\bmod b$ at a given $z$. In all cases two coordinates
determine the third. Two classes from different partitions therefore
meet in at most one point.

For each partition $a$ and point $x$ form the label $L_{a,x}$ given by
the class through $x$ with $x$ deleted. On the $dN$ labels let $P$ join
disjoint labels and let $D$ join intersecting distinct labels. The graph
in the theorem is $W_{k,u}=P+D$.

\emph{Independence.}
In $P$, a point gives an independent set of size $dk$ by taking all
labels containing it. In $D$ an independent set is a packing of
$k$-subsets of $\mathcal E$, hence has size at most
$\lfloor\tau\rfloor=b+1$. To achieve this bound fix a class $L$ of
the second partition. In every class of the first partition meeting
$L$, delete the point of intersection. In every other class delete
any point. These $b$ punctured classes are disjoint and leave $L$
entirely free. A punctured copy of $L$ supplies the last label. This
packing will allow us to keep the one-use optimum fixed when the
residue is changed.

\emph{Upper bounds.}
We use the real certificate for $\vartheta$ \cite{Lovasz}, a symmetric
matrix $C$ with diagonal one, zero on distinct nonneighbors, and
$tC\succeq\mathbf J$ at bound $t$, where $\mathbf J$ denotes the
all-ones matrix. Tensor powers followed by restriction to an independent
set of size $w$ give $t^j I_w\succeq\mathbf J_w$, so $w\le t^j$.
The certificates add under disjoint union. In fact, for a block sum of
the matrices and any test vector with block sums $z_i$, the required
inequality follows from
\[
              \left(\sum_i z_i\right)^2
              \le \left(\sum_i t_i\right)\sum_i z_i^2/t_i.
\]
For $D$ take unit vectors $\mathbf1_{L_{a,x}}/\sqrt k$.
Their inner products with the constant unit vector are all
$\sqrt{k/N}$. Projecting away this common component shows that their
Gram matrix certifies $\tau$.

For $P$ let $R_a$ be the $N$ by $N$ matrix indicating membership in the
same class of partition $a$, including its diagonal. Define
\[
 H_a=R_a/k-I_N,\qquad Z=I_N+(k-1-k/d)\mathbf J_N.
\]
Let $B$ have order $d$, diagonal one and off-diagonal entries
$-1/(d-1)$. Both $Z$ and $B$ are positive semidefinite, the latter
being $d/(d-1)$ times a projection. Use blocks
\[
                  C_{af}=\mathbf J_N/(dk)+B_{af}H_a Z H_f .
\]
Subtracting $\mathbf J_{dN}/(dk)$ gives a congruence of $B\otimes Z$
by the block diagonal matrix of the $H_a$. For the diagonal blocks,
$R_a^2=(k+1)R_a$ and $H_a\mathbf1=\mathbf1/k$ give
\[
                  C_{aa}=I_N+\frac{k-1}{k^2}(\mathbf J_N-R_a).
\]
Thus the diagonal is correct and distinct intersecting labels in the
same direction give zero. For $a\ne f$ suppose $L_{a,x}$ meets
$L_{f,y}$. There is a unique crossing of the original classes and it
survives both omissions. Hence $x\ne y$ and neither omitted point lies
in the opposite class. In the expansion of $(H_aH_f)_{xy}$ only the
crossing contributes. It gives $1/k^2$, so
\[
        (H_a Z H_f)_{xy}=\frac{d-1}{dk},\qquad (C_{af})_{xy}=0 .
\]
This proves the certificate at $dk$ and hence $\alpha(P)=dk$.

\emph{Achieving the sum.}
Write $A=dk$. In a length-$j$ summand pattern using $D$ in $i\le j/2$
positions, pair each such position with a distinct $P$ position.
Complementarity gives a code of $dN=A\tau$ words in a pair, by
repeating the same label. Use $A$ independent letters at each unused
position. Summing the resulting codes over distinguishable patterns gives
\begin{align*}
 \alpha(W_{k,u}^j)
 &\ge\sum_{i\le j/2}\binom ji(A\tau)^i A^{j-2i}\\
 &= (A+\tau)^j
       \Pr\{\operatorname{Bin}(j,\tau/(A+\tau))\le j/2\}.
\end{align*}
If $u\le k-2$ then $\tau\le 2k-2/k<2k$. For $u=k-1$ one has
$\tau=2k+1-1/k<3k$. In each case $\tau<A$, and the probability tends
to one. The additive upper bound is attained, proving the theorem.
\end{proof}

\begin{figure}[htbp]
\centering\small
\setlength{\unitlength}{1pt}
\begin{picture}(400,104)
\color{ink}
\put(44,92){\makebox(0,0){\textsf{Row classes}}}
\color{sea}
\put(18,66){\circle*{14}}
\put(18,66){\makebox(0,0){\color{white}\scriptsize 0}}
\color{ink}
\color{ink}
\put(18,40){\circle*{14}}
\put(18,40){\makebox(0,0){\color{white}\scriptsize 1}}
\color{ink}
\color{rust}
\put(18,14){\circle*{14}}
\put(18,14){\makebox(0,0){\color{white}\scriptsize 2}}
\color{ink}
\color{sea}
\put(44,66){\circle*{14}}
\put(44,66){\makebox(0,0){\color{white}\scriptsize 0}}
\color{ink}
\color{ink}
\put(44,40){\circle*{14}}
\put(44,40){\makebox(0,0){\color{white}\scriptsize 1}}
\color{ink}
\color{rust}
\put(44,14){\circle*{14}}
\put(44,14){\makebox(0,0){\color{white}\scriptsize 2}}
\color{ink}
\color{sea}
\put(70,66){\circle*{14}}
\put(70,66){\makebox(0,0){\color{white}\scriptsize 0}}
\color{ink}
\color{ink}
\put(70,40){\circle*{14}}
\put(70,40){\makebox(0,0){\color{white}\scriptsize 1}}
\color{ink}
\color{rust}
\put(70,14){\circle*{14}}
\put(70,14){\makebox(0,0){\color{white}\scriptsize 2}}
\color{ink}
\put(148,92){\makebox(0,0){\textsf{Column classes}}}
\color{sea}
\put(122,66){\circle*{14}}
\put(122,66){\makebox(0,0){\color{white}\scriptsize 0}}
\color{ink}
\color{sea}
\put(122,40){\circle*{14}}
\put(122,40){\makebox(0,0){\color{white}\scriptsize 0}}
\color{ink}
\color{sea}
\put(122,14){\circle*{14}}
\put(122,14){\makebox(0,0){\color{white}\scriptsize 0}}
\color{ink}
\color{ink}
\put(148,66){\circle*{14}}
\put(148,66){\makebox(0,0){\color{white}\scriptsize 1}}
\color{ink}
\color{ink}
\put(148,40){\circle*{14}}
\put(148,40){\makebox(0,0){\color{white}\scriptsize 1}}
\color{ink}
\color{ink}
\put(148,14){\circle*{14}}
\put(148,14){\makebox(0,0){\color{white}\scriptsize 1}}
\color{ink}
\color{rust}
\put(174,66){\circle*{14}}
\put(174,66){\makebox(0,0){\color{white}\scriptsize 2}}
\color{ink}
\color{rust}
\put(174,40){\circle*{14}}
\put(174,40){\makebox(0,0){\color{white}\scriptsize 2}}
\color{ink}
\color{rust}
\put(174,14){\circle*{14}}
\put(174,14){\makebox(0,0){\color{white}\scriptsize 2}}
\color{ink}
\put(252,92){\makebox(0,0){\textsf{Sum classes}}}
\color{sea}
\put(226,66){\circle*{14}}
\put(226,66){\makebox(0,0){\color{white}\scriptsize 0}}
\color{ink}
\color{ink}
\put(226,40){\circle*{14}}
\put(226,40){\makebox(0,0){\color{white}\scriptsize 1}}
\color{ink}
\color{rust}
\put(226,14){\circle*{14}}
\put(226,14){\makebox(0,0){\color{white}\scriptsize 2}}
\color{ink}
\color{ink}
\put(252,66){\circle*{14}}
\put(252,66){\makebox(0,0){\color{white}\scriptsize 1}}
\color{ink}
\color{rust}
\put(252,40){\circle*{14}}
\put(252,40){\makebox(0,0){\color{white}\scriptsize 2}}
\color{ink}
\color{sea}
\put(252,14){\circle*{14}}
\put(252,14){\makebox(0,0){\color{white}\scriptsize 0}}
\color{ink}
\color{rust}
\put(278,66){\circle*{14}}
\put(278,66){\makebox(0,0){\color{white}\scriptsize 2}}
\color{ink}
\color{sea}
\put(278,40){\circle*{14}}
\put(278,40){\makebox(0,0){\color{white}\scriptsize 0}}
\color{ink}
\color{ink}
\put(278,14){\circle*{14}}
\put(278,14){\makebox(0,0){\color{white}\scriptsize 1}}
\color{ink}
\put(356,92){\makebox(0,0){\textsf{Packing in $D$}}}
\put(330,66){\makebox(0,0){\textbf{\color{sea}A}}}
\put(330,40){\makebox(0,0){\textbf{\color{sea}B}}}
\put(330,14){\makebox(0,0){\textbf{\color{sea}C}}}
\put(356,66){\makebox(0,0){\textbf{\color{sea}D}}}
\put(356,40){\makebox(0,0){\textbf{\color{sea}D}}}
\put(356,14){\circle{8}}
\put(382,66){\makebox(0,0){\textbf{\color{sea}A}}}
\put(382,40){\makebox(0,0){\textbf{\color{sea}B}}}
\put(382,14){\makebox(0,0){\textbf{\color{sea}C}}}
\end{picture}
\caption{The nine ground points for $k=2$. The colors and digits mark the three classes in each partition. Equal letters in the last array form four disjoint punctured classes. The hollow point is unused. The two complementary graphs have 27 vertices each.}
\end{figure}

For example, $k=2$ and $u=1$ give three partitions of nine points,
a graph of order $54$ with independence number $10$ and capacity
$21/2$. At $k=5$, $u=2$ the first two partitions suffice. The order is
$168$, the independence number is $18$, and the capacity is $18+2/5$.
These rational values can never be attained by a finite power, since
every positive integral power of a reduced nonintegral rational is
nonintegral.

\section{Combining denominators}

Every finite sum of the graphs in Theorem~\ref{thm:partition}, including
any isolated letters, has capacity equal to the sum of the indicated
values. This follows from the disjoint union lower bound and addition of
certificates. Similarly, the product lower bound by concatenation agrees
with the product of the certificates.

\begin{corollary}\label{cor:threshold}
Let $r$ have reduced denominator $k\ge2$ and fractional part $u/k$.
It is enough for realization that $\lfloor r\rfloor\ge dk+k+u+1$.
In particular $\lfloor r\rfloor\ge5k$ suffices for all residues,
and $\lfloor r\rfloor\ge4k-1$ suffices if $u\le k-2$.
More generally, let $k=\prod_{i=1}^s k_i$ with pairwise coprime $k_i>1$.
Then
\[
 \lfloor r\rfloor\ \ge\ 5\sum_i k_i+s-1
\]
suffices for realization with at most $\lfloor r\rfloor+20\sum_i k_i^2$
vertices. All these realizations satisfy $\Theta=\vartheta$.
\end{corollary}

\begin{proof}
For the first assertion pad $W_{k,u}$ by isolated vertices. For the
second choose $1\le u_i<k_i$ satisfying
\[
                    u_i(k/k_i)\equiv u\pmod{k_i}.
\]
They exist and are units because both $u$ and $k/k_i$ are units modulo
$k_i$. Thus $\sum_i u_i/k_i$ and $u/k$ agree modulo one. The sum of
the individual capacities has integer part at most $5\sum_i k_i+s-1$.
Use the remaining integer difference as isolated letters. The order
estimate follows from $2d(k+u)(k+1)\le20k^2$ for each block.
\end{proof}

The full prime powers of $k$ give a useful split. Along primorials
$k=\prod_{p\le x}p$ the sufficient threshold is
$O((\log k)^2/\log\log k)$ by the prime number theorem \cite{PNT}.
This estimate concerns the value to realize. The extra allowance of
vertices here is $O((\log k)^3/\log\log k)$.

\begin{corollary}\label{cor:oneedge}
At every value realized in Corollary~\ref{cor:threshold} there is a
graph with that capacity in which insertion of one edge decreases
capacity without changing the independence number.
\end{corollary}

\begin{proof}
In a single constituent $D$ fix the packing of $b+1$ labels above.
Assign all vertices of $D$ to $b+1$ parts, each containing a different
member of the packing. Insert missing edges within parts one at a time.
The packing survives, so the independence number of the full graph
is unchanged. At the end the parts are cliques and the block diagonal
matrix with all-ones blocks certifies $b+1$ on this constituent.
The previous upper bound $\tau$ has decreased by $u/k$ for the local
parameters. The other certificates still apply, so the final capacity
lies strictly below the starting value. By monotonicity the graph
just before the first strict decrease has the required property.
The proof gives existence without identifying which step is the first.
\end{proof}

\section{Every reduced numerator with the same one-use optimum}

Carrying the fractions $\sum u_i/k_i$ across an integer changes the
independence number if only isolated letters are used for padding.
An auxiliary graph of integral capacity compensates each carry.

\begin{theorem}\label{thm:allnumerators}
For any pairwise coprime integers $k_1,\ldots,k_s>1$ with $s\ge1$ set
\[
 K=\prod_i k_i,\qquad B=5\sum_i k_i+21(s-1).
\]
For every integer $n\ge 20\sum_i k_i^2+B+108(s-1)+1$, there are
connected diameter-two graphs $Z_h$ of order $n$, one for each
$1\le h<K$ coprime to $K$, satisfying
\[
 \Theta(Z_h)=\vartheta(Z_h)=B+h/K,\qquad
 \alpha(Z_h)=B-(s-1).
\]
They can be labeled with the same distinguished maximum independent set.
\end{theorem}

\begin{proof}
Choose the $u_i$ as in Corollary~\ref{cor:threshold}, now for $h/K$.
Write $\sum_i u_i/k_i=q+h/K$, where $0\le q\le s-1$. The disjoint sum
of the chosen $W_{k_i,u_i}$ has independence number $A\le5\sum_i k_i$
and capacity $A+q+h/K$. Let $U=W_{2,1}+W_{2,1}$. It has $108$
vertices, independence number $20$ and capacity $21$. Add $s-1-q$
copies of $U$. This increases the gap between capacity and independence
number to exactly $s-1+h/K$. The integer part of the capacity is now
\[
                   A+q+21(s-1-q)\le B.
\]
Add isolated letters to bring this part to $B$. This preserves the gap
and gives the asserted common independence number.

There is room for at least one more vertex. Pad to order $n$ with
universal vertices joined also to one another. Every new letter may be
replaced by an old letter while preserving all distinctions. The real
certificate extends by duplicating the same old row and column in both
sides of the matrix inequality for every new letter. There remain
nonadjacent vertices in different original summands, so the diameter
is exactly two. Choose the labels on a maximum independent set first
to obtain the common set.
\end{proof}

\begin{corollary}\label{cor:largeK}
For every sufficiently large $n$ there is a squarefree $K$ with
$\log K\asymp (n\log n)^{1/3}$ such that all $\varphi(K)$ reduced
residues occur as in Theorem~\ref{thm:allnumerators} on $n$ vertices.
Their number is $\exp(\Omega((n\log n)^{1/3}))$.
\end{corollary}

\begin{proof}
Take all primes in $(x/2,x]$ for $k_i$. By the prime number theorem
\cite{PNT}, $\sum_i k_i^2=O(x^3/\log x)$ and both
$\sum_i\log k_i$ and $\sum_i\log(k_i-1)$ have order $x$.
Choose $x$ a sufficiently small constant times $(n\log n)^{1/3}$.
The order requirement holds, and the two sums of logarithms are
$\log K$ and $\log\varphi(K)$.
\end{proof}

\begin{proposition}\label{prop:lcm}
For arbitrary disjoint sums of $W_{k,u}$, including composite indices
and isolated or universal padding, the reduced denominator $D$ at
order $n$ satisfies $\log D=O((n\log n)^{1/3})$.
\end{proposition}

\begin{proof}
The denominator divides the least common multiple of the block indices
$k$. For a prime $p$ dividing $D$, assign its maximal power $p^a\mid D$
to a block whose index is divisible by it. Those assigned to one block
are pairwise coprime and have product at most $k$. Their squares sum
to at most $k^2$, since the sum of integers at least two is at most
their product when there are at least two terms. Thus
$\sum_{p^a\parallel D}p^{2a}\le n$. The contribution of powers at most
$x$ to $\log D$ is at most $\pi(x)\log x=O(x)$. At most $n/x^2$
powers remain and each contributes at most $\log n$. Balance the two
bounds at $x=(n\log n)^{1/3}$.
\end{proof}

The order of the exponent in Corollary~\ref{cor:largeK} is therefore
sharp for these sums. The proof used an explicit charge of $k^2$
vertices per index. A different construction can change this cost.

\chapter{An obstruction from a repeated root}\label{ch:price}

Return to the class $\mathcal P$ of polynomial expressions in $G,H$.
A rational value in this class is the height of a stationary point
of a nonnegative Laurent polynomial, unless it is already integral.
A prime in the denominator forces divisibility in two different
polynomial factors. We use a circle integral to convert this information
into a lower bound even when the stationary point is irrational.

\begin{theorem}\label{thm:obstruction}
Suppose a graph in $\mathcal P$ has rational capacity $z=h/d$ in
lowest terms with $d>1$. Let $R=\prod_{p\mid d}p$ and let $c_0$ be
the constant term of its Laurent polynomial $P(X,63/X)$. Then
\[
 d(z-c_0)>R^{3/2},\qquad
 d(z-c_0)>p^3\quad\text{for every prime }p\mid d,\ p\nmid63.
\]
In particular $z>\sqrt d$ for squarefree $d$, and $z>p^2$ for a
prime denominator $p>7$.
\end{theorem}

For prime denominators this agrees in order with
Theorem~\ref{thm:digits} at $m=1$ and prime base, where all residues are available
at quadratic cost. Along primorials it gives an exponential separation
in $\log d$ from the sufficient threshold of
Corollary~\ref{cor:threshold}. We next give the analytic ingredient
and then prove the arithmetic assertion.

\section{The critical circle}

For a polynomial $A(X)=a\prod_{i=1}^b(X-\rho_i)$ with $a\ne0$ and
$t>0$ put
\[
                   M_t(A)=|a|\prod_{i=1}^b\max(t,|\rho_i|).
\]
This is the Mahler measure of $A(tX)$ \cite{Mahler}. It is
multiplicative and dominates both $|a|t^b$ and $|A(0)|$. Jensen's
formula gives
\[
       \log M_t(A)=\frac1{2\pi}\int_0^{2\pi}
                           \log|A(te^{i\theta})|\,d\theta .
\]
Indeed the mean for each linear factor is the logarithm of the
larger modulus, by expansion of $\log(1-w)$ after removing the
larger factor. In the equal-modulus case the extra mean is that of
$\log|2\sin(\theta/2)|$, which is zero by the sine double-angle
identity. Its logarithmic singularity is integrable.

\begin{lemma}\label{lem:circle}
Let $f(X)=\sum_{j=-r}^s c_jX^j$ have nonnegative real coefficients with
$r,s>0$ and $c_{-r}c_s>0$. Let $z=f(t)$ for $t>0$. For any $d>0$ set
\[
                F(X)=dX^r(f(X)-z),\qquad
                w_j=\frac{c_jt^j}{z-c_0}\quad (j\ne0).
\]
If $S_m$ is the sum of $m$ independent steps with distribution $w$,
then
\[
 \frac{M_t(F)}{d(z-c_0)t^r}
   =\exp\left(-\sum_{m\ge1}\frac{\Pr(S_m=0)}m\right)<1 .
\]
\end{lemma}

\begin{proof}
On the circle of radius $t$, division of $|F|$ by $d(z-c_0)t^r$
gives $|1-\phi(\theta)|$, with
$\phi(\theta)=\sum_{j\ne0}w_j e^{ij\theta}$.
For $0<\rho<1$ the uniformly absolutely convergent logarithmic
expansion gives
\[
 \frac1{2\pi}\int_0^{2\pi}\log|1-\rho\phi(\theta)|\,d\theta
        =-\sum_{m\ge1}\frac{\rho^m}{m}\Pr(S_m=0).
\]
The constant Fourier coefficient of $\phi^m$ is precisely the displayed
return probability. As $\rho$ increases to one, the right side has a
limit by monotonicity. For $\rho\ge1/2$ the identity
\[
 |1-\rho\phi|^2=\rho |1-\phi|^2+(1-\rho)(1-\rho|\phi|^2)
\]
bounds the integrand below by $\log|1-\phi|-(\log2)/2$ and above by
$\log2$. The lower bound is integrable by the polynomial formula
above. Dominated convergence proves the identity including convergence
of the series. A return has positive probability, for instance by taking
$s$ steps of size $-r$ and $r$ of size $s$. This gives strictness.
\end{proof}

The expansion parallels the return series in tree entropy
\cite{Lyons}. Here the step distribution can be asymmetric. At a
critical point its drift vanishes because $tf'(t)=0$. For our purpose
it is important that taking the logarithmic average retains cancellation
between the central coefficient and the rest of the polynomial.

\section{The two integer factors}

\begin{proof}[Proof of Theorem~\ref{thm:obstruction}]
By Theorem~\ref{thm:price} we have $z=\min_{7\le x\le9} f(x)$ where
$f(x)=P(x,63/x)$. Endpoint values are integral, so a minimizing
$t$ lies in the interior. A nonconstant Laurent polynomial with
nonnegative coefficients can have such a stationary point only if
there are exponents of both signs. Use $r,s$ as in
Lemma~\ref{lem:circle}. The integer polynomial
\[
                    F(X)=X^r(df(X)-h)
\]
has nonzero constant term, degree $r+s$, and a root of multiplicity
at least two at $t$. Let $g$ be the primitive integral minimal
polynomial of $t$. By separability and Gauss's lemma write
\[
                 F=g^2 H,\qquad D=\deg g,\qquad L=\deg H,
                 \qquad 2D+L=r+s ,
\]
with $H$ integral. For every prime $p\mid d$ reduction modulo $p$
gives $-hX^r\ne0$. The reductions of $g,H$ are therefore nonzero
monomials of degrees $j,\ell$ satisfying $2j+\ell=r$. These degrees
may depend on the prime.

\emph{The cofactor is nonconstant.}
Suppose $H$ is constant and fix one such prime. The leading coefficient
of $F$ forces $H>0$. Now $r=2j>0$ and all coefficients of $F$ away
from degree $r$ are nonnegative. Thus $0\le F(-t)\le F(t)=0$, since
the only terms whose signs change have odd exponent. Each odd
coefficient must vanish. We have $g(X)^2=g(-X)^2$, so $g(X)=g(-X)$
as $g(0)\ne0$. In particular $j$ is even by reduction of this even
polynomial. Replacing $X^2$ by a fresh variable gives another positive
constant times a square with a positive root $t^2$, nonnegative
coefficients off degree $2(j/2)$ and a monomial reduction of the
square root of degree $j/2$. The same argument would make the positive
integer $j$ divisible by arbitrarily large powers of two. Hence $L>0$.

\emph{All primes together.}
By Lemma~\ref{lem:circle},
\begin{equation}\label{eq:circlebound}
                 M_t(g)^2 M_t(H)<d(z-c_0)t^r.
\end{equation}
If necessary start with $P(63/Y,Y)$ in the variable $Y$ to ensure
$r\le s$. Indeed this interchanges the two exponent ranges and leaves
the value and constant term unchanged. Since $D,L>0$ and both
reductions are monomials, each $p\mid d$ divides the product of the
leading and constant coefficients of $g$ and also that product for
$H$. The two extreme coefficient bounds give
\[
                 M_t(g)^2\ge R t^D,\qquad
                 M_t(H)\ge R^{1/2}t^{L/2}.
\]
Their product is at least $R^{3/2}t^r$ because $D+L/2\ge r$ and
$t>1$. This proves the first inequality, including primes dividing
$63$.

\emph{A single prime.}
Fix $p\mid d$ with $p\nmid63$. We can use either orientation now,
keeping track of $j,\ell$. In the reverse orientation the polynomial is
\[
                   63^{-r}Y^{2D+L} F(63/Y).
\]
Its primitive minimal factor at $63/t$ is the primitive part of
$Y^Dg(63/Y)$, by invertibility of the change of variable and $g(0)\ne0$.
The content removed is a unit modulo $p$ since $p\nmid63$ and $g$
is primitive. The new degrees of the two factors are still $D,L$ and
the reduction degrees are $D-j,L-\ell$. This last assertion follows
also by reversing the two reduced monomials separately, since their
scalar multipliers are units at $p$.

If $j<D$ and $\ell<L$, both leading coefficients are multiples of
$p$. Their bounds in \eqref{eq:circlebound} give
$d(z-c_0)>p^3 t^{2D+L-r}\ge p^3$. If $j>0$ and $\ell>0$ the same
argument applies in reverse. Otherwise, since $0<r<2D+L$, we may
reverse to have $j=0$ and $\ell=L$, so $r=L$. The leading coefficient
of $g$ and the constant coefficient of $H$ are divisible by $p$.
In reverse the complementary pair of coefficients are divisible.
Consequently
\[
 d(z-c_0)>p^3t^{2D-L},\qquad
 d(z-c_0)>p^3(63/t)^{L-2D}.
\]
At least one exponent is nonnegative and both bases exceed one.
This completes the proof.
\end{proof}

\chapter{What a single join permits}\label{ch:join}

A join takes the maximum of the two functions before minimization.
Its lowest value can occur where two graphs give the same bound,
with neither derivative zero. This removes the repeated root from
Chapter~\ref{ch:price}.

\section{Linear order at a linear threshold}

\begin{theorem}\label{thm:onejoin}
Let $r$ have reduced denominator $k\ge2$. If $r\ge63k+7$, a graph
of capacity $r$ exists on $O(r)$ vertices. It can be taken to be one
join of two members of $\mathcal P$, with isolated letters added.
One more universal vertex gives diameter two.
\end{theorem}

\begin{proof}
Write the fractional part as $u/k$, and let $h=7k+u$ and $t=h/k$.
Use the two polynomial graphs
\[
           P=(k+1)X+63k-h,\qquad Q=X+hY .
\]
The integers in these expressions are numbers of isolated letters.
By Theorem~\ref{thm:price} the capacity of the join is the minimum on
$[7,9]$ of
\[
             \max\{(k+1)x+63k-h,\ x+63h/x\}.
\]
At $t$ both functions equal $63k+t$. The first increases strictly
to the right. The second is strictly decreasing on $[7,t]$ since
$63h>t^2$. These two directions certify the minimum. Add
$\lfloor r\rfloor-63k-7$ isolated letters. Each of the $k+2+h$
copies of a generator uses $63$ vertices, $h<8k$, and the remaining
letters cost $O(k+r)$. Universal padding preserves all code sizes
and the graph contains nonadjacent pairs.
\end{proof}

Every graph has order at least its capacity, so the dependence on $r$
is optimal up to constants. For a prime $k>7$ the restriction to
$\mathcal P$ forces order greater than $k^2$ by
Theorem~\ref{thm:obstruction}. The improvement only requires one
additional operation.

\section{Using both denominators at a crossing}

\begin{lemma}\label{lem:twosides}
Let $a,h$ be coprime positive integers with $7<t=h/a<9$. Put
$b=h/\gcd(h,63)$. For $m\ge1$, every rational $r$ whose denominator
divides $(ab)^m$ and which satisfies
\[
                      r\ge100(m+1)(a+h)9^m
\]
is realized by one join as above on $O(r+(a+h)63^m)$ vertices.
\end{lemma}

\begin{proof}
The two values $t,63/t$ have coprime reduced denominators $a,b$.
For a reduced fraction $c/d$, every residue modulo one of denominator
dividing $d^m$ is represented by
\[
                 \sum_{j=1}^m e_j(c/d)^j,\qquad 0\le e_j<d .
\]
After multiplication by $d^m$ choose $e_m$ to match the numerator
modulo $d$, using invertibility of $c$. Subtract this term and divide
by $d$ to proceed with $m-1$. For $d=1$ no terms are needed.
The Chinese remainder theorem separates the required residue into
two such residues with denominators dividing $a^m,b^m$. This gives a
polynomial $D(X,Y)$ supported on pure powers of degrees $1$ to $m$
whose value at $(t,63/t)$ agrees with $r$ modulo one.

Write $f(x)=D(x,63/x)$ and $s=tf'(t)$. To place the crossing at $t$
choose
\[
 \lambda=1+\lfloor |s|/h\rfloor,\qquad
 \mu=1+\lfloor |s|/(63a)\rfloor,\qquad
 L=\max(\lambda h,63a\mu).
\]
Take the join of the graphs given by
\[
       D+\lambda aX+L-\lambda h,\qquad D+\mu hY+L-63a\mu .
\]
All coefficients are nonnegative integers. At $t$ the functions agree
at $f(t)+L$, and the derivatives with respect to $\log x$ are
$s+\lambda h>0$ and $s-63a\mu<0$, respectively. Both functions
are convex in $\log x$, so their maximum has its minimum at this
crossing.

The digit bounds give $f(t)\le 2(a+h)9^m$ and $|s|\le mf(t)$.
Also $L\le |s|+\max(h,63a)$. Thus $r-f(t)-L$ is a nonnegative
integer and can be supplied by isolated letters. Each copy of $D$
costs $O((a+h)63^m)$ vertices by summing the geometric series of
orders of the powers. Since $7<h/a<9$, the two linear corrections
use $O(L)$ vertices and the remaining integer terms use $O(r)$.
\end{proof}

For instance, taking $h=7a+1$ gives a sufficient threshold of order
$(m+1)a9^m$ for denominators dividing $a^m$. This is linear in the
base $a$ at every fixed $m$. When the denominator has many prime
factors, both sides of the crossing can be used.

\section{A criterion for the substitution class}

For $k\ge2$ and $m\ge1$ define
\[
 D_m(k)=\prod_{p^e\parallel k}p^{\lceil e/m\rceil},\qquad
 W_m(k)=\min_{\substack{AB=D_m(k)\\\gcd(A,B)=1}}\max(A,B),
 \]
\[
 Z(k)=\min_{m\ge1}\max(7^m,W_m(k)).
\]
The splits are over positive integers, so a factor may equal one.
The last minimum is attained because $7^m$ tends to infinity.

\begin{theorem}\label{thm:split}
Every graph in the perfect substitution class $\mathcal C$ with
capacity $T$ of reduced denominator $k\ge2$ satisfies $T\ge Z(k)$.
Conversely, for any $m\ge1$ set $W=W_m(k)$. For an absolute $C$,
every rational $r$ of denominator $k$ with
\[
                     r\ge C(m+1)9^m W\log(2W)
\]
is realized by a single join with isolated letters. In particular,
for an absolute $C'$ every such $r\ge Z(k)^{C'}$ is realized on
at most $\lfloor r\rfloor+Z(k)^{C'}$ vertices.
\end{theorem}

\begin{proof}
\emph{Lower bound.}
By Theorem~\ref{thm:price} take a minimizer $t$ of the maximum of
the polynomial functions. It lies in $(7,9)$ by nonintegrality.
Replace products $XY$ by $63$ to express every active branch as a
constant plus pure positive powers of $X$ and $Y$ with nonnegative
integer coefficients. Every such exponent is at most
$m=\lfloor\log_7 T\rfloor$, since a term of degree $j$ costs at least
$7^j$. In particular $m\ge1$ since no active function is constant.

If two distinct Laurent polynomials are active, subtract one from
the other. Otherwise the active Laurent polynomial agrees locally
with the maximum, since there are finitely many inactive branches.
Differentiate it with respect to $\log x$. In both cases we obtain
a nonzero signed relation vanishing at $(t,63/t)$, still written
in pure powers and a constant. Its coefficients have absolute values
at most $T$. For subtraction use nonnegativity of both branches.
For differentiation use $j\le 7^j$ on a term of degree $j\ge1$.

Order the terms by the exponent of $x$ after substitution and let
$u,v$ be the magnitudes of the first and last coefficients in
decreasing order, taken \emph{before} substituting $Y=63/X$.
Then $ut$ and $v(63/t)$ are algebraic integers. To see the first
claim, if the largest exponent is nonnegative, substituting and
clearing negative powers gives a polynomial with leading coefficient
of magnitude $u$. If all exponents are negative, first divide the
pure $Y$ polynomial by its lowest power of $Y$. The constant term
now has magnitude $u$, and substitution and clearing denominators
again yields leading magnitude $u$. Multiplying a root of an integer
polynomial by its leading coefficient makes it integral, as follows
by writing the monic equation for the scaled root. Interchanging
$X,Y$ gives the second claim.

Evaluating an active branch proves that $\operatorname{lcm}(u^m,v^m)T$
is an algebraic integer, and hence an integer by rationality. Each
maximal prime power in $D_m(k)$ therefore divides $u$ or $v$.
Assign each whole power to one such side. The resulting coprime split
has both factors at most $T$, yielding $W_m(k)\le T$. Together with
$7^m\le T$ this proves the lower bound.

\emph{Upper bound.}
Choose a split $A,B$ giving $W$. Multiply $B$ by the full power in
$63$ of each prime dividing both $63$ and $B$, obtaining $B'$.
Then $B'\le63B$ and $\gcd(A,B')=1$. Let
$U=C_0W\log(2W)$, where $C_0$ is a sufficiently large absolute
constant. We can choose distinct primes $\ell_1,\ell_2$ avoiding
the prime divisors of $63AB$ and satisfying
\[
       U<A\ell_1<1.05U,\qquad 8U<B'\ell_2<8.1U .
\]
Indeed both prime intervals have fixed relative width and lower
endpoints at least $(8/63)C_0\log(2W)$. By the prime number theorem
\cite{PNT}, the sum of logarithms of the primes in either interval
is bounded below by a positive constant times its lower endpoint.
The excluded divisors have total logarithmic weight at most
$\log(63W^2)$, and one additional prime from an interval costs at
most the logarithm of its upper endpoint. Taking $C_0$ large
therefore leaves at least two choices in each interval. This use of
logarithmic weight gives a single logarithm in the threshold.

Set $a=A\ell_1$ and $h=B'\ell_2$. They are coprime,
$7<h/a<9$, and $B\mid h/\gcd(h,63)$. Since $k\mid(AB)^m$,
Lemma~\ref{lem:twosides} applies and gives the stated threshold.
The unpadded join in that proof costs
$O((m+1)(a+h)63^m)$ vertices. At a minimizing $m$ for $Z(k)$
we have $m\le\log_7 Z(k)$ and $W\le Z(k)$. Both the threshold and
the unpadded order are consequently at most $Z(k)^{C'}$ for a
sufficiently large absolute exponent. Padding uses at most
$\lfloor r\rfloor$ vertices.
\end{proof}

For squarefree $k$ the split is independent of $m$. Writing
$W=W_1(k)$, the necessary bound is $W$ and the sufficient bound is
$O(W\log(2W))$. Two comparable distinct primes thus cost at least
a constant times $\sqrt k$ and at most a constant times
$\sqrt k\log k$ in this class. For a single prime
Theorem~\ref{thm:onejoin} removes the logarithm. The partition graphs
of Chapter~\ref{ch:blocks} have a different source of denominators.
None of these lower bounds imposes a threshold for unrestricted graphs.

\chapter{How much can one expression represent?}\label{ch:limits}
The realization theorem permits an integer shift. Here we show why some shift is necessary within $\mathcal C$, even with an unlimited number of vertices.
\begin{theorem}\label{thm:count}
Write $T=\Theta(F)$ for a graph in $\mathcal C$ and $D=1+\log T$.
\begin{enumerate}\item $T$ is algebraic of degree $O(D)$ and is a root of a nonzero integer polynomial of degree $O(D)$ with coefficients of magnitude at most $\exp(O(D^2))$.\item Up to any capacity bound $T\ge 2$ there are at most $\exp(O(D^2))$ distinct values, regardless of graph order. For rational values the reduced denominator is at most $\exp(O(D^2))$. Both orders in the exponent are sharp.\item For graphs of order at most $N$, one independence number at a sufficiently large prescribed power $\exp(O((1+\log N)^3))$ determines the exact capacity within the class. Under a rationality promise a power $\exp(O((1+\log N)^2))$ suffices. Given also $\alpha_1$, this shorter bound suffices for deciding whether any strict improvement over one use exists, even without the rationality promise. \end{enumerate}
\end{theorem}
\section{Counting minima}
\begin{proof}

Write $x_0$ for the minimizing point and $d=\lfloor\log_7 T\rfloor$. At the minimum every polynomial in the maximum has value at most $T$. As seen above all exponents obey $i+j\le d$. Thus after substituting $Y=63/x$ the resulting Laurent polynomials have exponents from $-d$ to $d$. Each coefficient $c_s$ is an integer between zero and $T9^d$ since $c_s x_0^s\le T$. There are only $\exp(O(D^2))$ such polynomials even when the expression tree has no size bound.

An endpoint minimum is integral since both arguments are integers. An interior minimum is the value of a constant active polynomial, an active critical value, or the common value at an intersection of two distinct active Laurent polynomials. Indeed if all active functions are identical, the inactive functions stay below them locally by continuity. Each nonconstant Laurent polynomial has at most $2d$ positive critical points, and each nonzero difference has at most $2d$ positive zeros after clearing powers of $x$. Counting pairs of polynomials and possible roots proves the claimed count.

At an interior critical point or crossing let $A(x)$ be $x^d$ times the derivative $x f'(x)$ with respect to $\log x$ of the active Laurent polynomial, or $x^d$ times the difference, respectively. Divide out all factors of $x$. Write $B_z(x)=x^d(f(x)-z)$. The resultant in $x$ is a nonzero integer polynomial in $z$ vanishing at $T$, since $A$ has only finitely many roots and no zero root. Its Sylvester determinant has size at most $4d$, with coefficient absolute sums of entries bounded by $(2d+2)T9^d+1$. The degree is $O(D)$ and the height is $\exp(O(D^2))$ by the determinant expansion. Integral values use the polynomial $z-T$. The rational root theorem proves the denominator bound. The examples of Corollary~\ref{cor:many} have order at most $N$ and hence capacity at most $N$, proving sharpness of both growth bounds as functions of the capacity ceiling.

A further consequence concerns prime factors. For a nonzero root of $A$, its product with the leading coefficient of $A$ is an algebraic integer by rescaling the equation. Its inverse times the constant coefficient is also an algebraic integer. Thus with $b$ the absolute product of those coefficients, $b^d f(x_0)$ is an algebraic integer. If $T$ is rational its denominator divides $b^d$, where $b\le ((2d+2)T9^d+1)^2$. In particular the product of the distinct prime divisors of the denominator is at most polynomial in $T$.

\textbf{The degree bound is sharp as well.} For each sufficiently large integer $k$ choose a prime $p$ strictly between $k7^{k+1}/63$ and $k9^{k+1}/63$ by Bertrand's postulate. Take the disjoint union of $G^k$ with $p$ copies of $H$. Its minimum is at $t^{k+1}=63p/k$ and its capacity is $(k+1)t^k$. The polynomial $kX^{k+1}-63p$ is Eisenstein at $p$ since $p>k,63$. Also $t$ is rationally expressible from $t^k$ by division into $63p/k$. Thus the capacity has degree exactly $k+1$, whereas both capacity and graph order are at most exponential in $k$.

\par\noindent\textbf{Separation of values.}

Put $D_N=1+\log N$. For rational capacities the denominator bound gives separation $\exp(-O(D_N^2))$ between distinct values. The same separation holds between a capacity and any different integer $a$ between zero and $N$. Indeed translate its integer polynomial by $a$ and discard all factors of the variable. The resulting coefficient absolute sum is at most $\exp(O(D_N^2))$ by binomial expansion. Its constant term has modulus at least one. This gives the asserted bound on every nonzero root by considering roots of modulus below one.

For clarity we prove the general separation estimate as well. Multiply the two integer polynomials for two distinct capacities. The degree is $s=O(D_N)$ and coefficient absolute sum at most $\exp(O(D_N^2))$. Its primitive square-free part $Q$ has Mahler measure
\[
M(Q)=|a|\prod_i\max(1,|z_i|)\le\exp(O(D_N^2)),
\]
where $a$ is its leading coefficient and $z_i$ its distinct roots. Indeed the measure is multiplicative, at least one on nonzero integral polynomials, and bounded by the coefficient absolute sum by averaging the log modulus on the unit circle. The latter follows from the circular average of $\log|e^{it}-z|$ being $\log\max(1,|z|)$, by the log series inside and outside the circle and the integrable limit on it. Gauss's lemma allows the square-free part to be taken as an integer divisor.

The nonzero integer discriminant has modulus at least one. Isolate the squared difference of the two capacities in its product formula. Bound every other difference by $2\max(1,|z_i|)\max(1,|z_j|)$. The reciprocal of the isolated distance is consequently at most $2^{s^2}M(Q)^s$, or $\exp(O(D_N^3))$.

By Theorem~\ref{thm:price} the error in the $n$th root estimate for graphs of order at most $N$ is $O(ND_N/\sqrt n)$. Taking $n=\lceil\exp(CD_N^3)\rceil$ with a sufficiently large absolute $C$ places this error strictly below the general separation. For rational values or comparison to an integer, the same argument uses $D_N^2$ instead of $D_N^3$. For the improvement test compare the capacity to $\alpha_1$ itself. \end{proof}
\begin{example}

The extra observation $\alpha_1$ in the improvement test is essential. Let $T=8\cdot63^2$ and join the following three blocks pairwise, with coefficients denoting disjoint copies,
\[
(T/8)G,\qquad (8T/63)H,\qquad (64T/63^2)H^2.
\]
All three expressions equal $T$ at $x=8$, so the formula gives an upper bound $T$. Each block has independence number strictly below $T$, using $\alpha(G)=\alpha(H)=7$ and $\alpha(H^2)=49$. The first two blocks in successive positions give $T^2$ codewords by the diagonal code in $GH$. Two first blocks followed by the third give $T^3$ by two diagonal codes. Every integer at least two is a sum of twos and threes. Thus all powers from the second onward agree with $E_T$, which has no improvement. Universal padding permits the same order.
\end{example}
\section{Determining all powers in the polynomial class}
\begin{theorem}\label{thm:wronskian}
For two polynomial graphs of order at most $N$, set $d=\lfloor\log_{63} N\rfloor$. If their independence numbers agree through length $(4d+2)(8d+6)$, they agree at every length. Each individual ordinary generating series of independence numbers is algebraic over $\mathbb Q(z)$.
\end{theorem}
\begin{proof}
The total degree of either polynomial is at most $d$ by counting vertices. For a graph with Laurent polynomial $f$ write $\alpha_j$ for its independence number at power $j$, with $\alpha_0=1$. By the mixed-power formula the coefficient of $x^i$ in $f(x)^j$ contributes with multiplier $7^i$ for $i\ge0$ and $9^i$ for $i<0$. Thus near infinity the Cauchy integral
\[
M_f(z)=\sum_{j\ge0}\frac{\alpha_j}{z^{j+1}}
=\frac1{2\pi\mathrm i}\int_{|x|=8}\frac{\kappa(x)}{z-f(x)}\,dx,\qquad
\kappa(x)=\frac1{x-7}+\frac1{9-x}
\]
follows by expanding the two geometric series on the circle. For nonconstant $f$ let $h$ be its degree as a map of the Riemann sphere, at most $2d$. At a generic large $z$ the residue theorem expresses $M_f$ as the sum of $1/(z-f(7))$ and the terms
\[
-\kappa(x_i(z))\,x_i'(z)
\]
for the roots $x_i(z)$ of $f(x)=z$ inside the circle. A pole of $f$ at zero creates no extra residue. For constant $f$ use only $1/(z-f(7))$.

For two graphs with functions $f,g$, take the complex linear span of the displayed rational terms and \textbf{all} inverse-branch terms for both functions at a common generic large base point. Its dimension $R$ is at most $4d+2$. Analytic continuation permutes the finite lists of generators, hence acts by a finite group. The Wronskian $W$ of a basis, with derivative orders $0,\ldots,R-1$ in $z$, is nonzero. Indeed one can choose a basis with strictly increasing vanishing orders at the base point by elimination on Taylor coefficients. The leading determinant is then a nonzero Vandermonde times the leading coefficients. Continuing the basis multiplies $W$ by the determinant of the change of basis. Some positive integral power $W^b$ is therefore single-valued.

We bound its poles by counting how many independent germs can be singular at each finite $z_0$. For a point above $z_0$ of local degree $e$, use a local coordinate $v$ with $z-z_0=v^e$. An inverse-branch term is the negative of the differential $\kappa(x)\,dx$ divided by $dz$ on that branch. This differential has only simple poles at seven and nine and is regular at infinity. Thus each term has a convergent fractional power expansion with exponents at least $-1$. At a regular point of the differential all exponents are strictly greater than $-1$ and the sum over the $e$ branches is holomorphic, since the nonintegral powers cancel. The dimension modulo holomorphic germs from this point is consequently at most $e-1$, or at most $e$ at a pole of the differential.

Sum these allowances for both maps over the points above $z_0$, adding one for each rational term with a pole there. Call the resulting bound $s(z_0)$, omitting inverse branches for constant maps. By the ramification formula for a degree-$h$ map of spheres, the sum of $e-1$ is $2h-2$. Equivalently the differential of the rational function has zeros of order $e-1$ over finite values and poles of order $e+1$ over infinity, with total divisor degree $-2$. Including at most four differential poles and two rational terms gives
\[
\sum_{z_0\ {\rm finite}}s(z_0)\le8d+6 .
\]
At each such value make a constant change of basis so that at most $s(z_0)$ basis germs fail to be holomorphic. A derivative of order at most $R-1$ of a singular germ grows at worst as $|z-z_0|^{-R}$. Hence $W^b$ has pole order at most $bR s(z_0)$ there. In particular this single-valued function is meromorphic at all finite points.

At infinity every generator is $O(1/z)$, since the differential above is regular over infinity and the rational terms are $O(1/z)$. The convergent fractional power expansions there show that derivatives only improve this decay. If the two sequences agree through $L$ but differ later, the nonzero germ $M_f-M_g$ is $O(z^{-L-2})$ and can be included in a basis. The order of vanishing of $W^b$ at infinity is then at least $b(L+2)$. A nonzero meromorphic function on the sphere has equal total orders of zeros and poles. This is impossible for $L\ge (4d+2)(8d+6)$. Thus agreement through the indicated power implies equality at all powers.\end{proof}
The inverse branches solve polynomial equations over $\mathbb Q(z)$ and their derivatives belong to the same algebraic extension by implicit differentiation. Hence the ordinary generating series $M_f(1/z)/z$ is algebraic. The Wronskian argument avoids a potentially large degree for the field generated by all branches.

\chapter{An arithmetic test for arbitrary graphs}\label{ch:rec}

A sequence of independence numbers need not itself be given in closed form for its growth to be algebraic. Even a polynomial recurrence holding approximately outside a set of lower density zero forces algebraicity. We give a quantitative form.

Let $F$ be any nonempty graph of order $v$, and put $a_n=\alpha_n(F)$ and $\lambda=\Theta(F)$. Let $p_0,\ldots,p_k$ be rational polynomials, not all zero. Let $d$ be their maximum degree, $c_j=[X^d]p_j$, and put
\[
C(x)=\sum_{j=0}^k c_jx^j,\qquad C_+(x)=\sum_{j=0}^k |c_j|x^j .
\]
\begin{theorem}\label{thm:residual} If $C(\lambda)\ne0$, then for every $0<\eta<|C(\lambda)|/C_+(\lambda)$ the set of $n\ge1$ satisfying
\[
\left|\sum_{j=0}^k p_j(n)a_{n+j}\right|
\ \ge\ \eta\sum_{j=0}^k |p_j(n)|a_{n+j}
\]
has strictly positive lower asymptotic density. In particular a relative residual tending to zero outside a set of lower density zero forces $C(\lambda)=0$.

\end{theorem}\begin{proof} We use only $a_{n+i}\ge a_n a_i$, $a_{n+1}\le v a_n$ and $a_n^{1/n}\to\lambda$. The first follows by concatenation, the second by grouping by the last letter, and the limit follows from supermultiplicativity by partition into equal blocks and a remainder.

Put $b_n=a_n/\lambda^n$. Then $b_0=1$, $0<b_n\le1$, $b_{n+i}\ge b_n b_i$ and $b_n^{1/n}\to1$. After reversing all signs if necessary, suppose $C(\lambda)>0$. Call the indices in the displayed set exceptional. For sufficiently large nonexceptional $n$ we have
\[
\sum_{j=0}^k h_j b_{n+j}\le 0,\qquad
h_j=\lambda^j(c_j-\eta|c_j|)-\delta
\]
for some fixed $\delta>0$ small enough that $\sum h_j>0$. This follows by dividing by $n^d\lambda^n$ and lowering each resulting coefficient slightly. If $k=0$ all large indices are exceptional. Assume $k\ge1$.

We claim that there is a fixed length $L$ such that every sufficiently late block $n,\ldots,n+L-1$ free of exceptions satisfies $b_{n+L}\ge 2 b_n$. To prove this let $r>1$ be near one and set $y_i=r^i b_{n+i}/b_n$ for $i\ge0$. Inside such a block,
\[
\sum_{j=0}^k h_j r^{-j} y_{i+j}\le0\qquad(0\le i<L).
\]
For all $1<r<r_0$ with $r_0$ sufficiently close to one the transformed coefficients have sum at least a fixed $\sigma>0$ and absolute sum at most a fixed $B>0$. Write $S_m=\sum_{i=0}^m y_i$. Summing these inequalities over indices $0$ through $m$ for $k\le m<L$ gives
\[
\sigma S_m\le B(S_{k-1}+S_{m+k}-S_m).
\]
Indeed translating the sum by $j$ changes only the first $j$ and the following $j$ terms at the ends. The initial $S_{k-1}$ is uniformly bounded by $D=\sum_{i=0}^{k-1}(r_0 v/\lambda)^i$. Whenever $S_m\ge 2BD/\sigma$, it follows that $S_{m+k}\ge(1+\sigma/(2B))S_m$.

Choose $1<r<r_0$ with $r^k<1+\sigma/(2B)$. Since $y_i\ge r^i b_i$ and $b_i^{1/i}\to1$, the threshold for $S_m$ is reached by a fixed $m_0\ge k$ independent of the starting index. For $L=m_0+sk$ the last increment $S_L-S_{L-k}$ is at least a fixed positive multiple of $(1+\sigma/(2B))^{s-1}$. One of those last $k$ terms has at least a $1/k$ fraction of that increment. Since $y_{i+1}\ge(r/\lambda)y_i$, the same lower bound up to a constant factor holds for $y_L$. Taking $s$ sufficiently large gives $y_L\ge 2r^L$ as claimed.

Partition the tail into consecutive disjoint length-$L$ blocks. A block with an exception still satisfies $b_{n+L}\ge\lambda^{-L}b_n$. After $m$ blocks containing $e$ exceptional blocks, $1\ge b_{n+mL}\ge b_n 2^{m-e}\lambda^{-Le}$. Hence $\liminf e/m\ge \log 2/(\log 2+L\log\lambda)>0$, proving the theorem. \end{proof}

The conclusion also holds for a recurrence on a fixed arithmetic progression $a_{sn+r}$, with $\lambda$ replaced by $\lambda^s$. Indeed $a_{sn+r}$ lies between $a_{sn}$ and $v^r a_{sn}$, and in the proof the uniform lower bound for $y_i$ then uses $\alpha_{si}(F)/\lambda^{si}$ in place of $b_i$.

\section{The range under a recurrence assumption}
\begin{corollary}

The following graph classes have exactly the same image under capacity modulo the integers.\begin{enumerate}

\item Graphs whose independence series $\sum_{n\ge0}\alpha_n z^n$ is algebraic over $\mathbb Q(z)$.
\item Graphs whose independence numbers eventually satisfy a nonzero linear recurrence with polynomial coefficients in $\mathbb Q[n]$.
\item Graphs admitting even one such recurrence with relative residual tending to zero outside a set of lower density zero.

\end{enumerate}That common image is the set of real algebraic residues.

\end{corollary}
\begin{proof}
Indeed the first class contains $\mathcal P$ by Theorem~\ref{thm:wronskian}. The inclusion of the first class in the second uses the familiar passage to differentiably finite series \cite{Stanley}. An algebraic power series and all its derivatives lie in the same finite extension by differentiating a separable minimal equation. Linear dependence over $\mathbb Q(z)$, clearing denominators and extracting coefficients give a polynomial recurrence. The recurrence is nontrivial because for each fixed coefficient shift the distinct derivative orders contribute polynomials of distinct degrees. Theorem~\ref{thm:residual} places the third class inside the graphs with algebraic capacity, and Theorem~\ref{thm:residues} supplies all residues already in the first class.

\end{proof}
A transcendental example, if one exists, must therefore violate \textbf{every} rational polynomial-coefficient recurrence by a positive relative amount on a set of positive lower density, even along each arithmetic progression. This gives a necessary condition. The existence of such a capacity for a finite graph remains unresolved here.

\chapter{The arithmetic cost of delaying a prescribed gain}
\label{chap:effective}

A capacity prescription has two costs. First one must fit the number into a graph. Then one must keep an independent alphabet optimal for the requested number of uses. We give a construction in which these costs enter through a maximum. For multiples of a fixed algebraic number divided by an integer $k$, we identify the first cost up to constant factors in its logarithm within the perfect substitution class $\mathcal C$. Once that cost has been paid, the constants in the delay estimate are absolute. They do not deteriorate as the algebraic degree or denominator grows.

\section{A uniform theorem}

Let $K\subset\mathbb R$ have degree $d$ over $\mathbb Q$ and be generated by an algebraic integer $\theta$. Write $\|\xi\|_{\rm emb}=\max_\sigma|\sigma\xi|$, over all embeddings of $K$ into $\mathbb C$. Take integers $B\ge2$, $q,\ell\ge1$ with $\|\theta\|_{\rm emb}\le B$. We consider the finite set
\[
 \mathcal A=\{\xi\in K:\ \xi\ge0,\quad
       \|\xi\|_{\rm emb}\le B,\quad q^\ell\xi\text{ is integral}\}.
\]
Indeed the monic minimal polynomials of $q^\ell\xi$ have bounded degree and bounded integral coefficients by the elementary symmetric functions. The parameters $q$ and $\ell$ separate the cost of an arithmetic base from that of using it repeatedly.

\begin{theorem}\label{thm:effective}
There are absolute constants $c,C>0$ with the following property. Suppose
\begin{equation}\label{eq:effectivebudget}
 N\ge (dB)^{2500d^4}\,q^{2d}128^\ell,\qquad n=\lfloor N/2\rfloor .
\end{equation}
On the same $N$ labels one can realize \emph{all} $\xi\in\mathcal A$ by connected graphs $F_\xi\in\mathcal C$ of diameter two with
\[
 \alpha(F_\xi)=n,\qquad \Theta(F_\xi)=n+\xi .
\]
Capacities evaluate every nonzero polynomial with nonnegative integer coefficients in these graphs. There is one independent alphabet $I$ of size $n$. In any product $F_{\xi_1}\cdots F_{\xi_j}$ with $j\max_i \xi_i\le cN$, the codes larger than $n^j-cN$ are precisely the subsets of $I^j$ of those sizes. For each positive $\xi$ the first length $n_*(F_\xi)$ with $\alpha(F_\xi^{n_*})>n^{n_*}$ satisfies
\[
       c\,N/\xi<n_*(F_\xi)\le C\,N/\xi .
\]
\end{theorem}

In particular, for a list of maximum excess $\Delta$ and a desired length $L$, it suffices that $N$ exceed the budget in \eqref{eq:effectivebudget} and $L\Delta/c$. One need not multiply the arithmetic budget by $L$. The budget is deliberately generous in the field parameters.

\begin{corollary}\label{cor:singleheight}
For a nonnegative algebraic number $\xi$ of degree $d$ whose primitive minimal polynomial has largest absolute coefficient $h$, the conclusions for $\{0,\xi\}$ hold whenever $N\ge(d(h+1)^2)^{3600d^4}$.
\end{corollary}
\begin{proof}
If $a$ is the positive leading coefficient then $a\xi$ is integral, by substituting in the minimal polynomial. Each conjugate of $\xi$ has modulus at most $1+h$ by comparing the leading term with the geometric sum of the others. Use $\theta=a\xi$, $B=(h+1)^2$, $q=a$ and $\ell=1$.
\end{proof}

\section{A stationary profile with bounded moments}

If $P$ is a graph polynomial, a labeled monomial $X^iY^j$ at price $t$ has weight $t^i(63/t)^j$. Divide these weights by their sum, and let the random variable $D$ equal $i-j$ on the chosen monomial. The following refinement of the common-minimum construction controls both the size of the graph and the distribution of $D$.

\begin{lemma}\label{lem:effectiveprofile}
Set $U=(dB)^{60d}$. For any integer
\[
             R\ge U^{40d^3} q^{2d}128^\ell
\]
one can choose a common $7.2\le t\le7.3$ and graphs
\[
 X_\xi=e_\xi E_1+wH+\sum_{j=1}^{4d+\ell-2}v_{\xi j}G^j
 \qquad(\xi\in\mathcal A)
\]
with positive integer multiplicities, $w\ge R/32$ and order at most $16R$. Their profiles have minimum $R+\xi$ at $t$. For each of their step laws,
\begin{equation}\label{eq:momentuniform}
  \mathbb E D=0,\quad \mathbb E|D|^3\le10,\quad
  \min_{a\in\{-1,0,1\}}\Pr(D=a)\ge1/20 .
\end{equation}
\end{lemma}

\begin{proof}
For a polynomial write $\|P\|_1$ for its coefficient absolute sum and $\|P\|_\infty$ for its largest absolute coefficient.

\emph{Positioning the conjugates.}
Put $A=10^6 d$ and $h_1=10^4d^3 B^d$. In the embedding coordinates of the basis $1,\theta,\ldots,\theta^{d-1}$ interpolate the tuple $(29/4,-A,\ldots,-A)$, with the given real embedding first. The Vandermonde system is nonsingular and the solution is real by conjugation. Round the coefficients to multiples of $1/h_1$. Add $r\theta/h_1$ for an integer $0\le r\le d^2$ chosen to separate the coordinates. Each pair rules out at most one choice. The resulting number $\beta/h_1$ has $\beta$ integral of degree $d$. The errors in every embedding are at most
\[
          (dB^{d-1}+d^2 B)/h_1<1/1000 .
\]
Only the rounding error matters, regardless of the size of the interpolating coefficients.

Let $m$ be the monic minimal polynomial of $\beta$, with roots $\beta_i$, and let $D_0$ be its absolute discriminant. We use the elementary bounds
\[
  2h_1(A+2)<U,\qquad 1\le D_0\le U^{d(d-1)} .
\]
Indeed the first follows directly from $B\ge2$ and the second from the product of squared differences. Define
\[
 M=qD_0^3,\quad t=(\beta+1/M)/h_1,\quad
 g(X)=M^d m(h_1X-1/M).
\]
The roots of $g$ other than $t$ lie within one of $-A$. The factorization into $Mh_1X-1-M\beta_i$ shows that $g$ is integral, $\|g\|_1\le(MU)^d\le q^d U^{4d^3}$, $g(0)\equiv(-1)^d\bmod M$, and $[X^j]g$ is divisible by $M^j$.

\emph{Integral interpolation at repeated precision.}
For the embedding carrying $\beta$ to $\beta_i$, write $\xi_i$ for the image of $\xi$. Use the Hermite polynomial
\[
 P(Z)=\sum_i \xi_i
 \left(1-\frac{m''(\beta_i)}{m'(\beta_i)}(Z-\beta_i)\right)
 \left(\frac{\prod_{j\ne i}(Z-\beta_j)}{m'(\beta_i)}\right)^2 .
\]
At $\beta_i$ it has value $\xi_i$ and derivative zero, as follows by differentiating the single surviving summand. Its degree is at most $2d-1$. Its coefficients are rational by invariance in a normal closure. Also $q^\ell D_0^3P$ is integral, since $D_0/m'(\beta_i)$ is an algebraic integer by the product formula for the discriminant. Here we use that a rational algebraic integer is an integer \cite{Neukirch}. The same formula yields
\[
        \|P\|_1\le U^{10d^2}.
\]
In detail, $|m'(\beta_i)|^{-1}\le U^{(d-1)^2}$ by bounding the other $d-1$ derivatives in their product. Also $|m''(\beta_i)|\le d^2 U^{d-1}$ by differentiating the product, and each linear factor has norm at most $U$. Inserting these estimates and $|\xi_i|\le B$ gives the bound.

Set $b=2d-1+\ell$ and $P_0(X)=P(h_1X-1/M)$. Then $A_0=M^bP_0$ is integral with $[X^j]A_0$ divisible by $M^j$, since $M^\ell P$ is integral. We seek an integer polynomial $S$ satisfying
\[
              Sg^2\equiv A_0\pmod {M^b}.
\]
For $M=1$ take $S=0$. Otherwise solve from the constant coefficient upwards, using the invertibility of $g(0)$. At each degree $j<b$ the solution coefficient in $[0,M^b)$ is divisible by $M^j$, by induction and the same property for $g^2$. At degrees $j\ge b$ the equation already holds with all remaining coefficients zero. Thus $\deg S<b$ unless $S=0$. It follows that
\[
 D_\xi=P_0-M^{-b}Sg^2\in\mathbb Z[X],\qquad
 D_\xi(t)=\xi,\quad D_\xi'(t)=0 .
\]
Its degree is at most $m_*=4d+\ell-2$, and
\begin{equation}\label{eq:denomfree}
  \|D_\xi\|_\infty\le \|P_0\|_1+\|g\|_1^2\le q^{2d}U^{14d^3}.
\end{equation}
Indeed $\|P_0\|_1\le U^{10d^2}(h_1+1)^{2d-1}$. Reduction of the coefficients of $S$ before dividing by $M^b$ is the step that removes the exponential dependence on $\ell\log q$ from this height estimate.

\emph{A concentrated positive correction.}
Factor
\[
 \frac{g(X)^2}{g(0)^2}=(1-X/t)^2 Q(X),\qquad
 Q(X)=\prod_{i=2}^d(1-X/t_i)^2 ,
\]
where $t_i$ are the remaining roots. Put $r=2d-2$. For $0\le j\le r$ the coefficients $Q_j$ lie between $\tfrac12\binom rj A^{-j}$ and $2\binom rj A^{-j}$. Indeed $-A/t_i$ differs from one by at most $2/A$. Each product of at most $r$ such terms differs from one by at most $(1+2/A)^r-1<1/2$, and the sum is real. In particular $Q_j\le(8d/A)Q_{j-1}$ for $1\le j\le r$.

Let $L_j$ be the coefficients of $Q(X)\sum_{i=0}^b(X/128)^i$, extended by zero outside the range. For $1\le j\le r+b$,
\[
   L_j\le (1/128+8d/A)L_{j-1}\le L_{j-1}/127 .
\]
This follows by bounding the term with $i=0$ separately, and removing one power of $X/128$ from the other terms. Throughout the range $0\le j\le r+b$ we also have $L_j\ge A^{-r}128^{-b}/2$, by keeping the term with index $\min(j,b)$.

Use the integral Laurent polynomial
\[
 V(X)=63\cdot128^b X^{-1}g(X)^2\sum_{i=0}^b(X/128)^i
     =C_0/X-a+\sum_{j=1}^{m_*}p_j X^j ,
 \qquad C_0=63\cdot128^b g(0)^2.
\]
Here $a/C_0=2/t-L_1\in[1/4,1/3]$. Comparing three consecutive coefficients gives
\[
 \frac{L_{j-1}}{2t^2}\le
 \frac{p_j}{C_0}=\frac{L_{j-1}}{t^2}-\frac{2L_j}t+L_{j+1}
 \le \frac{127^{1-j}}{45}\quad(1\le j\le m_*).
\]
In particular $p_j/C_0\ge U^{-5d}128^{-\ell}$ by the lower bound for $L_{j-1}$. Also $C_0\le q^{2d}128^\ell U^{11d^3}$.

\emph{Using the budget.}
Take $s=\lfloor 3R/(4a)\rfloor$, so $.74R\le sa\le .75R$ and $2R\le sC_0\le3R$. The desired profile is
\[
               R+D_\xi(X)+sV(X).
\]
It has the required value and derivative at $t$. The coefficient of $X^{-1}$ gives $w=sC_0/63\ge R/32$. For the other coefficients, \eqref{eq:denomfree} and the lower bound on $p_j/C_0$ show $sp_j>\|D_\xi\|_\infty$. In fact
\[
  \sum_{j=0}^{m_*}|[X^j]D_\xi|\,63^j
   \le 2\cdot63^{m_*}q^{2d}U^{14d^3}\le R/100 .
\]
All positive powers thus have positive integral coefficients, while the constant term lies in $[.24R,.27R]$. Convexity in $\log X$ gives minimality. The graph order is at most
\[
 .27R+R/100+sC_0\left(1+\frac{63}{45(1-63/127)}\right)
 <16R .
\]
At $t$, the $X$ term alone contributes at least $sC_0/(2t)-R/100$ and the reciprocal contributes $sC_0/t$. Dividing these and the constant term by $R+\xi\le1.01R$ verifies the three mass bounds. For the third absolute moment use $j^3 t^j\le63^j$ for $j\ge1$ and
\[
 \frac1{100}+3\left(\frac1t+\frac t{45}
        \sum_{j\ge1} j^3(t/127)^{j-1}\right)<10 .
\]
Indeed the series at ratio $z$ equals $(1+4z+z^2)/(1-z)^4$. Finally the derivative gives mean zero. This proves the lemma.
\end{proof}

\section{A strict estimate independent of degree}

Long jumps in the step law make an estimate based on the maximum jump expensive. Instead we divide each complex exponential by its expectation. Its modulus after this division depends on the law alone, even when the specified letter is extremely atypical.

\begin{lemma}\label{lem:uniformstrict}
Consider any $j$ positions with disjoint sums of monomials in $G,H$, priced at a common $t\in[7.2,7.3]$. Write $T_i$ for the sum of the term weights in position $i$. Suppose each imbalance law has mean zero, variance at least $1/20$ and third absolute moment at most ten. For every partial code on these positions, with $S(w)$ the specified positions, there is an absolute $\epsilon>0$ such that
\[
   \sum_w\left(1+\epsilon |S(w)|/j\right)
                   \prod_{i\in S(w)} T_i^{-1}\le1 .
\]
\end{lemma}
\begin{proof}
Choose a summand independently in every position with probability proportional to its weight. Retain partial words that agree on every specified summand. By Theorem~\ref{thm:pair} and Lemma~\ref{lem:blank} we have both endpoint bounds for the retained words. Put $u=\log(t/7)$, $v=\log(9/t)$, $\lambda=v/(u+v)$. In expectation their convex combination with weights $\lambda,1-\lambda$ gives each word the multiplier
\[
   B_t(D)=\lambda e^{uD}+(1-\lambda)e^{-vD}
\]
on its weight $\prod_{i\in S(w)}T_i^{-1}$, where $D$ is the sum of its specified imbalances. Indeed a specified monomial of imbalance $a$ has weight at $t$ divided by its weight at seven equal to $e^{ua}$, and similarly at nine. Strict convexity and $B_t'(0)=0$ imply $B_t(D)\ge1+\gamma$ for all nonzero integers $D$, with an absolute $\gamma>0$ by compactness and the two values $D=\pm1$.

For the independent imbalances $D_i$ let $\phi_i(z)=\mathbb E e^{\mathrm i zD_i}$. Near zero, uniformly in $i$,
\[
 \log\phi_i(z)=-\tfrac12\mathbb E D_i^2\,z^2+O(|z|^3).
\]
This follows from Taylor expansion with remainder bounded by $|z|^3\mathbb E|D_i|^3/6$ before taking the logarithm. In particular for sufficiently small $z$ we have
\[
 z^2/80\le-\operatorname{Re}\log\phi_i(z)\le10z^2,
 \qquad |\operatorname{Im}\log\phi_i(z)|\le C_1|z|^3 .
\]
Take $z=h/\sqrt j$ with $h>0$ a sufficiently small absolute constant. Modify the independent law by the density
\[
  1+\beta\left(\operatorname{Re}\prod_{i=1}^j
               \frac{e^{\mathrm i zD_i}}{\phi_i(z)}-1\right),
 \qquad \beta=\frac{\gamma}{10(1+\gamma)} .
\]
The product has expectation one and modulus at most $\exp(10h^2)<2$. The density is positive, and conditioning on a word's specified summands restricts the displayed product to $S(w)$.

At nonzero imbalance the new multiplier is at least $(1-3\beta)(1+\gamma)\ge1+\gamma/2$. At zero imbalance and $r=|S(w)|$, the conditional product has real part at least
\[
 e^{rz^2/80}\cos(C_1 r z^3)\ge 1+rz^2/160 .
\]
For the last inequality, $r^2z^6\le h^4 r z^2$, and we decrease $h$ once for all. This proves the lemma with $\epsilon=\min(\gamma/2,\beta h^2/160)$.
\end{proof}

\section{The first improvement}

\begin{proof}[Proof of Theorem~\ref{thm:effective}]
Use $R=\lfloor N/64\rfloor$, which satisfies Lemma~\ref{lem:effectiveprofile} by \eqref{eq:effectivebudget}. Form $J_\xi=E_R\vee X_\xi$. The price formula of Theorem~\ref{thm:price} gives $\Theta(J_\xi)=R+\xi$ with a common minimizer. We have $\alpha(X_\xi)<R$ even without estimating the constant in Lemma~\ref{lem:uniformstrict}. Indeed, compared with the profile at $t$, the $G$ summands alone lose a fraction at least $(1-7/7.2)/20$ of $R+\xi$ at one use, and $\xi/R\le B/R<10^{-4}$. Thus $\alpha(J_\xi)=R$.

\emph{Short mixed products.}
Put $\Delta=\max_i\xi_i$. For $j\Delta/R\le\min(1/4,\epsilon/4)$, the proof of the outside-letter bound \eqref{eq:outsidecharge} applies with the absolute $\epsilon$ of Lemma~\ref{lem:uniformstrict}. To specify the constants, on any $d'$ active positions the converted multiplier for a word with $r\ge1$ specifications satisfies
\[
 \frac{(1+\Delta/R)^r}{1+\epsilon r/d'}
  \le \frac{1+\epsilon r/(2d')}{1+\epsilon r/d'}
  \le 1-\frac{\epsilon}{2(1+\epsilon)d'} .
\]
Here we use $d'\le j$ and $e^x\le1+2x$ for $0\le x\le1/4$. Thus with $\kappa=\epsilon/(2(1+\epsilon))$, the entropy argument there bounds the deficit of a code missing $M_0$ pure words by
$\kappa M_0/(1+\log_R M_0)$ whenever $M_0>0$. A word using any $X_\xi$ letter excludes a whole pure line, so $M_0\ge R$. The deficit is at least $\kappa R/2$ by monotonicity.

\emph{A uniform source of improvements.}
Fix $\xi>0$, write $T=R+\xi$, and sum independent copies of its imbalance step to obtain $S_j$. There are absolute positive constants $a_1,a_2,j_0$ such that
\begin{equation}\label{eq:effectivewalk}
  a_1/\sqrt j\le\Pr(S_j=0)\le a_2/\sqrt j
                 \qquad (j\ge j_0).
\end{equation}
For clarity, let $\phi$ be the characteristic function. On $[-\pi,\pi]$ the masses at zero and one give $1-|\phi(z)|^2\ge2(1-\cos z)/400$ by expanding the square. Thus $|\phi(z)|^j\le e^{-a_3 jz^2}$ for some absolute $a_3>0$. Fourier inversion gives
\[
 \sqrt j\,\Pr(S_j=0)=\frac1{2\pi}
    \int_{-\pi\sqrt j}^{\pi\sqrt j}\phi(u/\sqrt j)^j\,du.
\]
On any fixed compact interval the integrand differs from $\exp(-\mathbb E D^2\,u^2/2)$ by $o(1)$ uniformly in the step law, by the logarithmic estimate in the previous proof. The two tails are uniformly bounded by Gaussian integrals tending to zero as the interval expands. The variance lies between $1/20$ and ten. This proves \eqref{eq:effectivewalk}.

Draw labeled summands from $X_\xi$ and stop at the first zero of the walk in $[\lceil j/2\rceil,j]$. For large $j$ the expected number of zeros there is bounded below by an absolute multiple of $\sqrt j$. Conditional on the first such zero and its time, the expected count including that zero is bounded above by another absolute multiple of $\sqrt j$, by independence of the subsequent steps and \eqref{eq:effectivewalk}. The stopping probability is therefore at least an absolute $\zeta>0$.

Each stopping prefix of length $r$ has total imbalance zero. Its product of summands has a diagonal code of size exactly the product of its weights by Theorem~\ref{thm:pair}. Finish with arbitrary pure letters. Distinct stopping prefixes disagree at some commonly visited summand, so the resulting words coexist in one code. A given prefix has probability equal to the product of its weights divided by $T^r$. Summing, we obtain at least
\[
            R^j\zeta(1+\xi/R)^{j/2}
\]
words. Since $\log(1+\xi/R)\ge\xi/(2R)$, an integer $j\le C_2 R/\xi$ suffices to beat $R^j$, uniformly over the field data.

\emph{Final alphabet.}
Adjoin $n-R$ isolated letters to each join and pad to order $N$ with mutually adjacent universal letters. The order before the last step is at most $n+16R<N$. The enlarged pure sets can be labeled identically, and the diameter is two. In mixed products, first fix all isolated positions and their values. The resulting parts are disjoint and their pure maxima sum to $n^j$ in the short range. An outside letter incurs the proved loss in its own part. A universal occurrence can be replaced by a letter of $X_\xi$ without losing any distinctions. Thus the short-code claim holds with a sufficiently small absolute $c$, since $R\ge N/65$. In powers of a single graph the disjoint expansion is
\[
          \sum_{r=0}^j\binom jr(n-R)^{j-r}\alpha(J_\xi^r),
\]
so the first improvement is unchanged. The price profiles still have their common minimum, proving the remaining assertions by Theorem~\ref{thm:price}.
\end{proof}

\section{Matching arithmetic costs in a fixed field}

For a real algebraic number $\xi$ write $k(\xi)$ for the least positive integer $k$ for which $k\xi$ is integral. The integers $b$ with $b\xi$ integral form an ideal of $\mathbb Z$, so they are exactly the multiples of $k(\xi)$. For $k\ge2$ put
\[
   \operatorname{rad}(k)=\prod_{p\mid k}p,\qquad
   \Lambda(k)=\sqrt{\log k}+\log\operatorname{rad}(k).
\]
Write $M_{\mathcal C}(\xi)$ for the smallest order of a graph of excess $\xi$ in the perfect substitution class. The next comparison is internal to that class.

\begin{theorem}\label{thm:direction}
Fix $K,\theta,B$ as above. Uniformly for $\xi\ge0$ in $K$ with $\|\xi\|_{\rm emb}\le B$ and $k=k(\xi)\ge2$,
\begin{equation}\label{eq:effsandwich}
 a\Lambda(k)\le\log M_{\mathcal C}(\xi)\le b_{K,\theta,B}\Lambda(k)
\end{equation}
with $a>0$ absolute. At every order $N\ge\exp(b_{K,\theta,B}\Lambda(k))$, all the nonnegative elements in this embedding bound whose denominators divide $k$ can be realized simultaneously as in Theorem~\ref{thm:effective}. In particular, if the largest desired excess is $\Delta$, agreement of near-optimal codes through length $L$ is achieved once
\[
 N\ge\max\{\exp(b_{K,\theta,B}\Lambda(k)),\,L\Delta/c\}.
\]
In this construction the member of excess $\Delta>0$ improves by length $CN/\Delta$.
\end{theorem}

\begin{proof}
Use $\ell=\lceil\sqrt{\log k}\rceil$ and
\[
 q=\prod_{p^e\parallel k}p^{\lceil e/\ell\rceil}
 \le \operatorname{rad}(k) k^{1/\ell}.
\]
Then $k\mid q^\ell$ and the logarithm of the right side of \eqref{eq:effectivebudget} is at most $b_{K,\theta,B}\Lambda(k)$ with a suitable constant. This proves the upper assertions.

For the converse, take a graph in $\mathcal C$ with capacity $T=n+\xi$, where $n$ is its independence number. Put $m=\lfloor\log_7 T\rfloor$. The argument leading to the substitution criterion in Theorem~\ref{thm:split} gives an integer $1\le b\le T^2$ for which $b^mT$ is an algebraic integer. This step does not require rationality. Indeed $k\ge2$ excludes an endpoint minimum. At an interior minimizer $t$ there is a nonzero relation between pure powers of $t$ and $63/t$ obtained by subtracting two distinct active profiles or differentiating one with respect to $\log t$. In the latter case the active profile cannot be constant since its value is nonintegral. The extreme coefficient magnitudes before substitution are at most $T$ each. Their product $b$ makes both $bt$ and $b(63/t)$ integral, as shown there. Every exponent of an active profile is at most $m$.

Consequently $k\mid b^m$ by integrality of $b^m(T-n)$. In particular
\[
 \log k\le \frac{2(\log T)^2}{\log 7},\qquad
 \log\operatorname{rad}(k)\le 2\log T .
\]
Since $T$ is at most the order, one can take $a=(2+\sqrt{2/\log7})^{-1}$.
\end{proof}

\begin{corollary}
Fix a positive real algebraic integer $\omega$. For $k\ge2$ the least order of a graph in $\mathcal C$ of excess $\omega/k$ has logarithm of order $\Lambda(k)$, with constants depending only on $\omega$. At every order $N\ge\exp(b_\omega\Lambda(k))$ for suitably large $b_\omega$, the excesses $h\omega/k$ for integers $0\le h\le k$ can be realized together. For $1\le u\le k$ the first $u+1$ members have identical near-optimal lists in mixed products through length $\lfloor cNk/(u\omega)\rfloor$. The member indexed by $u$ improves by length $CNk/(u\omega)$.
\end{corollary}
\begin{proof}
Take $\theta=\omega$ and an admissible $B$. Each denominator divides $k$. For the lower bound put $k'=k(\omega/k)$ and take the norm of the integral number $k'\omega/k$. This gives $(k/k')^d\mid |\operatorname{Norm}_{K/\mathbb Q}\omega|$, so $k/k'$ stays bounded. Thus $\Lambda(k)\le\Lambda(k')+O_\omega(1)$ for $k'\ge2$. The finitely many small cases follow by adjusting the lower constant since positive excess needs at least two vertices.
\end{proof}

\begin{example}
With $\omega=\sqrt2$ and $k=2^e$, the least order in $\mathcal C$ has logarithm of order $\sqrt e$. In particular, for some fixed $\rho>0$ we may take $e=\lfloor\rho(\log N)^2\rfloor$ and $u=2^{\lfloor e/2\rfloor}$. On the same $N$ letters one obtains more than $2^{\lfloor e/2\rfloor}$ distinct capacities. All positive excesses are irrational. All these graphs give identical near-optimal lists through a constant times $N2^{\lceil e/2\rceil}$ uses, and the largest excess yields improvement on precisely that scale up to constants. A squarefree denominator $k$ in this same direction requires order at least a positive power of $k$ within $\mathcal C$.
\end{example}

\chapter{A grid with two compatible bounds}\label{ch:grid}

The construction needs rational capacities with a small denominator cost.
It also needs those numbers as upper bounds in products with a second
alphabet. A bound over the reals will be used in some products, and a
rank bound over the binary field in others. We give the same value to a
grid in both calculations. An additional estimate on the speed of approach
to capacity will be useful when the number of grids grows.

\section{Two rules for retaining an upper bound}

Write $\mathbf J$ for an all-ones matrix, using subscripts for its size when
necessary. We call $t>0$ a real bound on a graph $Z$ if some symmetric
real matrix $C$ indexed by its vertices has diagonal one, vanishes on
distinct nonadjacent pairs, and satisfies
\[
                       t C\succeq \mathbf J .
\]
This is a matrix formulation of the Lov\'asz bound \cite{Lovasz}.
A field bound over $K$ is the rank of a matrix over $K$ with the same
diagonal and zero conditions. Here we impose no symmetry. The rank
argument goes back to Haemers \cite{Haemers}. We use $K=\mathbb F_2$,
although part of the construction works in other characteristics.

\begin{lemma}\label{lem:gridrules}
For a product of graphs supplied with real bounds, the product of the
bounds dominates the independence number. The same assertion holds if
every factor instead has a field bound over one fixed field. In either
assertion we may also include factors carrying a random clique that covers
each vertex with probability at least $1/t$, using $t$ for that factor.
Disjoint unions may be evaluated by adding the bounds of their summands.
\end{lemma}

\begin{proof}
For a code of size $w$, the tensor product of the matrices restricts to
$I_w$ on the code. In the real case all the matrices are positive
semidefinite. Tensoring the positive semidefinite inequalities is justified
successively by
\[
 A\otimes B-A'\otimes B'=(A-A')\otimes B+A'\otimes(B-B')
\]
when $A\succeq A'\succeq0$ and $B\succeq B'\succeq0$. Restriction now
gives $(\prod t_i) I_w\succeq\mathbf J_w$. Testing the constant vector
gives $w\le\prod t_i$. In the field case the rank of a submatrix cannot
exceed the rank of the whole tensor product, which is the product of
the ranks.

For the extra coordinates choose their random cliques independently.
Retain words belonging to the chosen cliques in those coordinates. Any
two survivors must be distinguished elsewhere. Thus projecting out those
coordinates is injective on survivors and gives a code on the other
factors. Their expected number is at least $w$ times the product of
the extra $1/t$ factors, proving the claim. An empty product has one word.
Finally, fix the summand chosen in each disjoint union. Apply the rule
in each resulting product and sum over all choices. This last step permits
the matrices or clique laws to depend on the chosen summand.
\end{proof}

\section{Punctured rows and columns}

For odd $k\ge3$, let $\ell=k+1$, $s=\ell^2$, and consider the square
$[\ell]\times[\ell]$. At every point $(i,j)$ take two labels, the row
through the point with that point omitted, and the column through it
with the same omission. Each label contains $k$ points. On these $2s$
labels take complementary graphs $P_k,D_k$. In $P_k$ two labels are
adjacent if disjoint, and in $D_k$ they are adjacent if distinct and
intersecting. Put
\[
 B_k=P_k+D_k,\qquad
 a_k=2k,\qquad d_k=\frac{s}{k},\qquad b_k=a_k+d_k=3k+2+\frac1k .
\]
There are $4(k+1)^2$ vertices in $B_k$.

\begin{figure}[htbp]
\centering\small
\setlength{\unitlength}{1pt}
\begin{picture}(400,123)
\color{ink}
\put(64,112){\makebox(0,0){\textsf{A row label}}}
\color{ink!25}
\put(28,88){\circle*{4}}
\color{ink!25}
\put(28,64){\circle*{4}}
\color{ink!25}
\put(28,40){\circle*{4}}
\color{ink!25}
\put(28,16){\circle*{4}}
\color{ink!25}
\put(52,88){\circle*{4}}
\color{sea}
\put(52,64){\circle*{10}}
\color{ink!25}
\put(52,40){\circle*{4}}
\color{ink!25}
\put(52,16){\circle*{4}}
\color{ink!25}
\put(76,88){\circle*{4}}
\color{sea}
\put(76,64){\circle*{10}}
\color{ink!25}
\put(76,40){\circle*{4}}
\color{ink!25}
\put(76,16){\circle*{4}}
\color{ink!25}
\put(100,88){\circle*{4}}
\color{sea}
\put(100,64){\circle*{10}}
\color{ink!25}
\put(100,40){\circle*{4}}
\color{ink!25}
\put(100,16){\circle*{4}}
\color{ink}
\put(196,112){\makebox(0,0){\textsf{A column label}}}
\color{ink!25}
\put(160,88){\circle*{4}}
\color{ink!25}
\put(160,64){\circle*{4}}
\color{ink!25}
\put(160,40){\circle*{4}}
\color{ink!25}
\put(160,16){\circle*{4}}
\color{ink!25}
\put(184,88){\circle*{4}}
\color{ink!25}
\put(184,64){\circle*{4}}
\color{ink!25}
\put(184,40){\circle*{4}}
\color{ink!25}
\put(184,16){\circle*{4}}
\color{rust}
\put(208,88){\circle*{10}}
\color{rust}
\put(208,64){\circle*{10}}
\color{rust}
\put(208,40){\circle*{10}}
\color{ink!25}
\put(208,16){\circle*{4}}
\color{ink!25}
\put(232,88){\circle*{4}}
\color{ink!25}
\put(232,64){\circle*{4}}
\color{ink!25}
\put(232,40){\circle*{4}}
\color{ink!25}
\put(232,16){\circle*{4}}
\color{ink}
\put(328,112){\makebox(0,0){\textsf{A distinguishing pair}}}
\color{ink!25}
\put(292,88){\circle*{4}}
\color{ink!25}
\put(292,64){\circle*{4}}
\color{ink!25}
\put(292,40){\circle*{4}}
\color{ink!25}
\put(292,16){\circle*{4}}
\color{ink!25}
\put(316,88){\circle*{4}}
\color{sea}
\put(316,64){\circle*{10}}
\color{ink!25}
\put(316,40){\circle*{4}}
\color{ink!25}
\put(316,16){\circle*{4}}
\color{rust}
\put(340,88){\circle*{10}}
\color{ink}
\put(340,64){\circle*{10}}
\put(340,64){\circle{16}}
\color{rust}
\put(340,40){\circle*{10}}
\color{ink!25}
\put(340,16){\circle*{4}}
\color{ink!25}
\put(364,88){\circle*{4}}
\color{sea}
\put(364,64){\circle*{10}}
\color{ink!25}
\put(364,40){\circle*{4}}
\color{ink!25}
\put(364,16){\circle*{4}}
\color{ink}
\end{picture}
\caption{Two punctured lines for $k=3$. The row omits its first point and the column its last. Their common point (circled) makes the labels distinguishable in $P_k$ and confusable in $D_k$.}
\end{figure}

\begin{theorem}\label{thm:grid}
In either calculation of Lemma~\ref{lem:gridrules} the factors $P_k,D_k$
can be assigned bounds $a_k,d_k$, respectively, with binary field in the
rank calculation. Moreover $\alpha(P_k)=2k$ and $\alpha(D_k)=k+2$.

Let $F$ be a nonempty disjoint union of $e$ isolated vertices and
$m_k$ copies of $B_k$ for finitely many odd $k\ge3$. Write
\[
                       \lambda=e+\sum_k m_k b_k .
\]
Then $\Theta(F)=\lambda$. For all $j\ge1$ there are absolute constants
$c,C>0$, independent even of the multiplicities and the number of distinct
grids, giving
\begin{equation}\label{eq:griduniform}
 \lambda^j(1-Ce^{-cj/\lambda})\le\alpha(F^j)\le\lambda^j .
\end{equation}
In products one may use the bound $\lambda$ in either calculation.
\end{theorem}

\begin{proof}
Fix $k$ and temporarily drop its subscripts. A uniformly chosen point
gives the clique in $D$ of all labels containing the point. Each label
occurs with probability $k/s$, giving the bound $d$ by either rule.
There are $2k$ such labels at the point, independent in $P$. For a
packing of labels choose one punctured row per row, always omitting the
point in the first column. One further punctured column fits in the
unused column. This gives $\ell+1=\lfloor d\rfloor$ independent
vertices in $D$.

\emph{A real certificate for $P$.}
Let $R_1,R_2$ be the same-row and same-column matrices on the $s$
points, respectively, with diagonal included. Put
\[
 H_a=R_a/k-I_s,\qquad Z=I_s+(k/2-1)\mathbf J_s.
\]
Form the two-by-two block matrix
\[
 C_{ab}=\mathbf J_s/(2k)+(-1)^{a+b}H_a Z H_b,\qquad a,b\in\{1,2\}.
\]
The excess over $\mathbf J_{2s}/(2k)$ is a congruence of $Z\succeq0$
by the block column with blocks $H_1,-H_2$. Since $R_a^2=\ell R_a$
and $H_a\mathbf1=\mathbf1/k$,
\[
 C_{aa}=I_s+\frac{k-1}{k^2}(\mathbf J_s-R_a).
\]
In a single direction distinct intersecting labels lie on the same
line, giving zero as required. For different directions, the intersection
of the two lines must survive both omissions. Thus the omitted points
are different and neither is on the opposite line. At that pair of
points $H_1H_2$ has entry $1/k^2$, contributed by the unique crossing.
Consequently $H_1ZH_2$ has entry $1/(2k)$ and $C_{12}$ vanishes.
This proves the bound $a$ and the asserted independence number of $P$.

\emph{A field certificate for $P$.}
The real proof alone would give no binary rank bound. In two orthogonal
real spaces of dimension $k$ choose vectors $u_j$ and $w_i$, each
family with Gram matrix $\ell I_\ell-\mathbf J_\ell$. This matrix is
$\ell$ times orthogonal projection onto the sum-zero subspace.
Associate to the row and column labels at $(i,j)$ the vectors
\[
                     u_j+k^{-1/2}w_i,\qquad
                     w_i-k^{-1/2}u_j ,
\]
respectively. Divide the full Gram matrix by $\ell$. It has rank at
most $2k$. Writing $r=\mathbf1_{i=i'}$ and $q=\mathbf1_{j=j'}$, its
entries between labels at $(i,j)$ and $(i',j')$ form the array
\[
 \begin{pmatrix}
 q+(r-1)/k & (r-q)/\sqrt{k}\\
 (r-q)/\sqrt{k} & r+(q-1)/k
 \end{pmatrix}.
\]
Scale the columns indexed by column labels by $\sqrt k$ and the rows
indexed by those labels by $1/\sqrt k$. The off-diagonal entries of
the array become $r-q$ and $(r-q)/k$. The diagonal blocks are unchanged.
The full matrix has diagonal one and zeros on distinct intersecting
labels. In particular, in the cross term an intersection requires
$r=q=0$.

Every entry now belongs to $\mathbb Z[1/k]$. Every minor of size
$2k+1$ vanishes in this ring because it vanishes in $\mathbb R$.
We may therefore pass to any field of characteristic prime to $k$,
including the binary field, and preserve all required entries and the
rank bound. The order of these operations matters, since $\ell$ itself
vanishes modulo two.

\emph{One grid in a power.}
The two upper bounds follow from Lemma~\ref{lem:gridrules}.
For a lower bound on $\alpha(B^j)$, specify a pattern of summands with
$u\le j/2$ occurrences of $D$. Pair each with a separate $P$ occurrence.
The two copies of a common label form one codeword on a pair, and all
$2s=ad$ such words are compatible by complementarity. Each remaining
$P$ coordinate contributes $a$ choices. Different patterns are mutually
distinguishable. We obtain
\[
 \frac{\alpha(B^j)}{b^j}
 \ge \sum_{u\le j/2}\binom ju(d/b)^u(a/b)^{j-u}
 =\Pr\{\operatorname{Bin}(j,d/b)\le j/2\}.
\]
Here $d/a=(1+1/k)^2/2\le8/9$, so $p=d/b\le8/17$.
For $U\sim\operatorname{Bin}(j,p)$ apply Markov's inequality to
$((1-p)/p)^{U-j/2}$. The loss is at most
\[
                  (2\sqrt{p(1-p)})^j\le\rho^j,
 \qquad \rho=2\sqrt{72}/17<1 .
\]

\emph{Pooling equal grids.}
In the expansion of $F^j$ record all summand choices, including the
copy index of each grid and the individual isolated letters.
Assign a pattern probability proportional to the product of its bounds,
so the normalizer is $\lambda^j$. Conditional on a pattern, all $L_k$
positions using a grid of parameter $k$ can be treated together as one
copy of $B_k^{L_k}$ by relabeling each position. The copy indices still
distinguish different patterns. Thus the total relative loss is at most
the expectation of $\sum_{k:m_k>0}\rho^{L_k}$, by multiplying the
individual success factors and using the union bound. A type with
$L_k=0$ actually incurs zero loss, so the estimate is valid there too.
The marginal law of $L_k$ is binomial with parameters $j,m_kb_k/\lambda$.
Consequently
\begin{align*}
 1-\frac{\alpha(F^j)}{\lambda^j}
 &\le \sum_{k:m_k>0}
        \left(1-(1-\rho)\frac{m_k b_k}{\lambda}\right)^j\\
 &\le \sum_{k\ge3}\exp\bigl(-3(1-\rho)kj/\lambda\bigr).
\end{align*}
For $j/\lambda\ge1$ this geometric sum is bounded by
$Ce^{-cj/\lambda}$ for absolute constants. Enlarge $C$ so the estimate
is trivial for $j/\lambda<1$. Taking roots proves the capacity assertion.
\end{proof}

\begin{corollary}\label{cor:grid}
For the graphs $F$ of Theorem~\ref{thm:grid} capacities multiply on
arbitrary finite products and add on disjoint unions of those products.
In particular $\alpha(F^j)\ge\lambda^j/2$ as soon as $j\ge C_0\lambda$
for an absolute constant $C_0$.
\end{corollary}

\begin{proof}
For a fixed product, take codes separately in the powers of its factors
and concatenate them after grouping equal coordinates. This gives the
product lower bound. The disjoint union lower bound then applies to any
sum of products. The reverse inequalities follow from the two rules in
Lemma~\ref{lem:gridrules}, applied to every power. The final assertion
is \eqref{eq:griduniform} with $Ce^{-cC_0}\le 1/2$.
\end{proof}

\chapter{A strict inequality for incomplete words}\label{chap:returns}

A useful obstruction to early improvement comes from the way a code
distributes its letters between the two sides of a join. A word can occupy
just a few positions on the side with higher capacity. A bound on words
that occupy \emph{every} position on this side would miss precisely this
possibility. We first derive an inequality that prices each word according
to its own set of occupied positions. A random walk conditioned to return
to zero will then make the inequality strict.

\section{The two sides of the join}

Use $G,H$ of Theorem~\ref{thm:pair}. Their respective prices are $7,9$ in the binary bound and $9,7$ in the real bound. These certificates combine with the corresponding grid certificates by Lemma~\ref{lem:gridrules}.

Let $F$ be a nonempty disjoint union of grid blocks and isolated
vertices as in Chapter~\ref{ch:grid}, allowing either type to be absent.
Write
\[
 \lambda=\Theta(F),\qquad Y=63G+64H,\qquad X=YF,\qquad T=1008\lambda .
\]
For an integer $2\le R<T$, let
\[
 J=E_R\vee X,\qquad I=V(E_R),\qquad \delta=T/R-1.
\]
We call a letter in $I$ pure and a letter in $X$ outside.
Define $n_*$ as the first positive integer with $\alpha(J^{n_*})>R^{n_*}$.
The reference size in this definition is always $R$, even if the
inequality holds at length one.

\begin{theorem}\label{thm:returns}
There are absolute constants $c,C>0$ such that
\[
 \Theta(J)=T,\qquad
 c/\delta<n_*\le C(1+\delta^{-1}+\lambda).
\]
For an arbitrary list $J_1,\ldots,J_n$ of these graphs,
$\Theta(\prod_i J_i)=\prod_i T_i$. If $n\max_i\delta_i\le c$, the
unique maximum code is $\prod_i I_i$.

Along every sequence with $\delta\to0$,
$\liminf \delta n_*\ge 1/2$. If also $\delta\lambda\to0$, then
$\limsup \delta n_*\le u_*$, where $0.85403<u_*<0.85404$ is specified
in Theorem~\ref{thm:stopping}.
\end{theorem}

The lower bounds and the product assertion will follow in this chapter.
The upper bounds require a construction of codes with a variable number
of outside positions.

\section{A weighted packing inequality}

Recall the bound \eqref{eq:partial} of Lemma~\ref{lem:blank} for words with blanks.

Here is the basic application to joins. For a code $\mathcal D$ on
$\prod_i (E_{R_i}\vee Z_i)$, fix $y\in\prod_i I_i$ and keep the
words agreeing with $y$ at all their pure positions. Erase those
positions to blanks. This gives an injective map on the retained
words to a partial code, since their distinctions can only occur
at common outside positions. A word with outside set $S(w)$ survives
for $\prod_{i\in S(w)}R_i$ choices of $y$. Summing
\eqref{eq:partial} thus gives
\begin{equation}\label{eq:sumjoin}
 \sum_{w\in\mathcal D}\prod_{i\in S(w)}(R_i/t_i)\le\prod_i R_i.
\end{equation}
For instance, taking the common price $\max(R,\Theta(Z))$ in all
positions shows that
\begin{equation}\label{eq:joinmax}
 \Theta(E_R\vee Z)=\max(R,\Theta(Z)).
\end{equation}
Indeed every summand is at least the $n$th power of $R$ divided by
the price to the same power. The two induced sides supply the reverse
inequality.

\section{Choosing the component labels}

We allow a further graph $W$ in a fully specified position. Assume
that both product bounds of Chapter~\ref{ch:grid} allow $W$ at the same
price $s=\alpha(W)$, including the use of random cliques and expansion
over disjoint summands. A one-vertex graph removes this extra position.
In partial codes on $X_1,\ldots,X_n$ with this additional coordinate,
$S(w)$ refers only to the specified $X_i$ positions and $r(w)=|S(w)|$.

Call the $127$ summands of $Y$ its labels. Give each $G$ label
probability $8/1008$ and each $H$ label probability $(63/8)/1008$.
Each kind then has total probability $1/2$. Write $d_i=+1$ for
a $G$ label and $d_i=-1$ for an $H$ label. Draw the labels
independently for the moment. Keep a partial word only when each of
its specified labels agrees with the draw. For fixed draws the
retained words are a partial code in the selected summands times
the corresponding $F_i$, together with $W$.

Apply Lemma~\ref{lem:blank} twice, multiplying both inequalities
by $s$. The two prices for the selected graph in position $i$ are
$7\lambda_i,9\lambda_i$ for a positive sign and $9\lambda_i,7\lambda_i$
for a negative sign. The repeated product hypotheses follow from
Theorem~\ref{thm:pair} and the grid certificates. Put
\[
 u=\log(8/7),\qquad v=\log(9/8),\qquad \eta=v/(u+v).
\]
Average the binary inequality with weight $\eta$ and the real one with
weight $1-\eta$. After taking expectation over the labels, a word of
specified imbalance $D=\sum_{i\in S(w)}d_i$ contributes
\[
 B(D)\prod_{i\in S(w)}T_i^{-1},\qquad
 B(D)=\eta e^{uD}+(1-\eta)e^{-vD}.
\]
For example, the binary factor at a negative sign is
$(63/8)/(9T_i)=e^{-u}/T_i$. The imbalance in this display is fixed
by the word. The bound for the whole sum is $s$.
Strict convexity, $B(0)=1$ and $B'(0)=0$ show that
\[
 \inf_{D\in\mathbb Z\setminus\{0\}} B(D)>1.
\]
Consequently the independent law already gives strict slack on all
unbalanced words. The balanced ones can have arbitrarily many
specified positions at no extra charge under this law.

\section{A bridge estimate}

\begin{proposition}\label{prop:bridge}
For each $0<\tau<1$ there is a constant $b=b(\tau)>0$ such that
every partial code in the preceding layout satisfies
\begin{equation}\label{eq:bridge}
 \sum_w \exp\left(\frac{(1-\tau)r(w)}{2(n+b)}\right)
             \prod_{i\in S(w)}T_i^{-1}\le s .
\end{equation}
In particular, for an absolute $\epsilon>0$,
\begin{equation}\label{eq:strict}
 \sum_w (1+\epsilon r(w)/n)\prod_{i\in S(w)}T_i^{-1}\le s .
\end{equation}
\end{proposition}
\begin{proof}
Let $p_j(a)$ be the probability that $j$ independent fair signs sum
to $a$. Choose $m$ large, with $N=n+m$ even, and extend the sequence
of signs by $m$ independent signs. With probability $1-\tau$ condition
on total sum zero, and with probability $\tau$ keep the original law.
Given the signs, the label choices within each kind remain uniform and
independent. Fixing the $r$ labels of a word of imbalance $D$ now
multiplies its old probability by
\[
 L(r,D)=\tau+(1-\tau)\frac{p_{N-r}(-D)}{p_N(0)}.
\]
This works for any set of $r$ positions by exchangeability.

For even $r$, the central ratio satisfies
\begin{equation}\label{eq:center}
 \frac{p_{N-r}(0)}{p_N(0)}
   =\prod_{j=0}^{r/2-1}\frac{N-2j}{N-2j-1}
   \ \ge\ \exp\big(r/(2N)\big).
\end{equation}
Indeed $\log(k/(k-1))\ge1/k$. At $D=0$, convexity of the exponential
now gives $B(D)L(r,D)\ge \exp((1-\tau)r/(2N))$.

Choose a fixed integer $K$ so large that $\tau B(D)\ge e^{1/2}$
for $|D|>K$. Such words already satisfy the desired estimate.
For $0<|D|\le K$ and $k=N-r\ge m$, write $d=|D|$ and
$a\in\{0,1\}$ for its parity. The binomial ratio
\[
 \frac{p_k(d)}{p_k(a)}
    =\prod_{j=0}^{(d-a)/2-1}
       \frac{k-a-2j}{k+a+2j+2}
    \ge 1-O_K(1/m)
\]
is uniform for $m\ge 2K+2$. Also $p_k(1)=p_{k+1}(0)$ for odd $k$.
Applying \eqref{eq:center} with $r-a$ therefore yields
\[
 \frac{p_{N-r}(-D)}{p_N(0)}
 \ge (1-O_K(1/m))\exp(r/(2N)).
\]
The loss from $a=1$ is absorbed here since $N\ge m$.
Take $m$ sufficiently large that the factor $1-O_K(1/m)$ is at least
$1/\min_{1\le |D|\le K}B(D)$. Then
\[
 B(D)L(r,D)\ge\tau+(1-\tau)\exp(r/(2N))
             \ge\exp((1-\tau)r/(2N)).
\]
All choices for $m$ can be made from two consecutive integers depending
only on $\tau$. Taking $b$ the larger proves \eqref{eq:bridge} by the
same expectation argument. For \eqref{eq:strict} set $\tau=1/2$ and
take $\epsilon=1/(4(1+b))$ using $n+b\le n(1+b)$.
\end{proof}

\begin{remark}
The coefficient $1/2$ is a limitation of a word-by-word change of law
in this argument. For any distribution on signs, the expected number of
ordered pairs of positions bearing $+,-$ is at most $n^2/4$.
Some ordered pair therefore has probability at most $n/(4(n-1))$
of bearing these signs for $n\ge2$. Averaging also over the labels
within these signs gives a balanced two-position specification whose
likelihood ratio is at most $n/(n-1)$. Since $B(0)=1$, a uniform
multiplier $\exp(ar/n)$ obtained this way requires
$a\le(n/2)\log(n/(n-1))$. This restriction concerns the proof method.
The optimal threshold for unrestricted codes may be larger.
\end{remark}

\section{Product bounds and the short interval}

With $s=1$, dropping the extra factor in \eqref{eq:strict} and summing
over pure words as in \eqref{eq:sumjoin} gives
$|\mathcal D|\le\prod_i T_i$, because $R_i<T_i$ for every $i$.
This works on arbitrary repetitions of the list. For a matching
capacity lower bound, take sign patterns in $Y^{2j}$ with exactly
$j$ signs of each kind. In each such pattern use all component labels
and pair opposite factors diagonally. Different label patterns already
distinguish the words. The number obtained is
\[
 \binom{2j}{j} 63^j64^j63^j
   =1008^{2j}\binom{2j}{j}2^{-2j}.
\]
The last binomial probability has $2j$th root tending to one.
Using independent codes for $F_i^{2j}$ and then for all the factors
proves the product equality of Theorem~\ref{thm:returns}.

Set $c=\min(1/4,\epsilon/4)$. When $n\max_i\delta_i\le c$, for
$1\le r=|S|\le n$,
\begin{equation}\label{eq:priceconvert}
 \prod_{i\in S}(T_i/R_i)\le e^{cr/n}
   \le1+2cr/n <1+\epsilon r/n.
\end{equation}
Thus for every pure $y$ the partial code obtained by erasure has
$\sum_w\prod_{i\in S(w)}R_i^{-1}\le1$, strictly if it contains a
word with $r>0$. Summing over $y$ counts each word once. Any outside
letter forces a strict total loss. The full pure code is feasible,
which proves uniqueness and the lower bound $n_*>c/\delta$.

More precisely, \eqref{eq:bridge} gives the same conclusion whenever
\[
  \max_i\log(1+\delta_i)<\frac{1-\tau}{2(n+b(\tau))}.
\]
With identical factors, $n_*\to\infty$ as $\delta\to0$. At $n=n_*$
the displayed strict inequality must fail. Multiplying by $n_*$
and then sending $\tau$ to zero gives $\liminf\delta n_*\ge1/2$.

\chapter{Codes from late returns}\label{chap:stopping}

Requiring equal numbers of positive and negative signs at a prescribed
time $n$ incurs a factor of order $n^{-1/2}$ even when $n$ is even.
On the scale $n\delta=O(1)$ the gain $(1+\delta)^n$ cannot pay for
that factor. The pure letters allow a different construction. We
finish the outside part of a word when its signs balance, then fill
the rest of the word freely on the pure side. The choice of the
finishing time determines how much of the gain we retain.

\section{The coding rule}

Take a prefix-free set $\mathcal P$ of balanced sign strings of lengths
at most $n$. Prefix-free means that no member is a proper initial
segment of another. The singleton containing the empty string is
allowed. For each member of length $r$, take all choices of the
corresponding component labels in $Y$, pair the $r/2$ positive and
$r/2$ negative coordinates in order, and use a diagonal code on
each pair. Use a maximum code in $F^r$ independently. Finally, fill
the remaining $n-r$ positions arbitrarily in $I$.

Two distinct prefixes disagree in some common position, where
the labels belong to different summands. For a single prefix,
different labels also distinguish, and the remaining choices form
a product of codes. Thus this gives one code. Its size contributed
by a prefix of length $r$ is
\[
 (63\cdot64\cdot63)^{r/2}\alpha(F^r)R^{n-r}
   = R^n\,2^{-r} e^{\phi r}q_r,\qquad
 \phi=\log(1+\delta),\qquad q_r=\alpha(F^r)/\lambda^r .
\]
Here $q_0=1$ and every $q_r$ lies in $(0,1]$.
In a fair sign sequence let $\sigma$ denote the time of encountering
one of these prefixes, with $\sigma=\infty$ if none occurs. The size
relative to $R^n$ is
\begin{equation}\label{eq:payoff}
 \mathbb E\big[e^{\phi\sigma}q_\sigma\,;\ \sigma\le n\big],
\end{equation}
where the integrand is defined to be zero on failure. Conversely
any deterministic rule on the observed signs that stops only at zero
partial sum, possibly discarding the path, determines such a set.
The restriction to sign observations is part of this class of codes.

\newpage
\begin{figure}[!ht]
\centering\small
\setlength{\unitlength}{1pt}
\begin{picture}(400,124)
\color{ink}
\put(100,113){\makebox(0,0){\textsf{Stop at time 4}}}
\color{ink!55}
\qbezier(26.00,31.00)(101.00,31.00)(176.00,31.00)
\put(26,14){\makebox(0,0){$0$}}
\put(51,14){\makebox(0,0){$1$}}
\put(76,14){\makebox(0,0){$2$}}
\put(101,14){\makebox(0,0){$3$}}
\put(126,14){\makebox(0,0){$4$}}
\put(151,14){\makebox(0,0){$5$}}
\put(176,14){\makebox(0,0){$6$}}
\color{sea}\linethickness{1.1pt}
\qbezier(26.00,31.00)(38.50,41.50)(51.00,52.00)
\qbezier(51.00,52.00)(63.50,62.50)(76.00,73.00)
\qbezier(76.00,73.00)(88.50,62.50)(101.00,52.00)
\qbezier(101.00,52.00)(113.50,41.50)(126.00,31.00)
\put(26,31){\circle*{4}}
\put(51,52){\circle*{4}}
\put(76,73){\circle*{4}}
\put(101,52){\circle*{4}}
\put(126,31){\circle*{4}}
\color{rust}
\put(126,31){\circle*{7}}
\color{ink}\linethickness{.4pt}
\put(151,48){\makebox(0,0){\scriptsize pure}}
\put(176,48){\makebox(0,0){\scriptsize pure}}
\put(297,113){\makebox(0,0){\textsf{Stop at time 6}}}
\color{ink!55}
\qbezier(223.00,31.00)(298.00,31.00)(373.00,31.00)
\put(223,14){\makebox(0,0){$0$}}
\put(248,14){\makebox(0,0){$1$}}
\put(273,14){\makebox(0,0){$2$}}
\put(298,14){\makebox(0,0){$3$}}
\put(323,14){\makebox(0,0){$4$}}
\put(348,14){\makebox(0,0){$5$}}
\put(373,14){\makebox(0,0){$6$}}
\color{sea}\linethickness{1.1pt}
\qbezier(223.00,31.00)(235.50,41.50)(248.00,52.00)
\qbezier(248.00,52.00)(260.50,62.50)(273.00,73.00)
\qbezier(273.00,73.00)(285.50,83.50)(298.00,94.00)
\qbezier(298.00,94.00)(310.50,83.50)(323.00,73.00)
\qbezier(323.00,73.00)(335.50,62.50)(348.00,52.00)
\qbezier(348.00,52.00)(360.50,41.50)(373.00,31.00)
\put(223,31){\circle*{4}}
\put(248,52){\circle*{4}}
\put(273,73){\circle*{4}}
\put(298,94){\circle*{4}}
\put(323,73){\circle*{4}}
\put(348,52){\circle*{4}}
\put(373,31){\circle*{4}}
\color{rust}
\put(373,31){\circle*{7}}
\color{ink}\linethickness{.4pt}
\end{picture}
\caption{Two words built by accepting the first return at or after time three, with horizon six. Their sign prefixes differ at step three, before either stops. The shorter prefix leaves two free positions for pure letters.}
\end{figure}

\begin{proposition}\label{prop:late}
For an absolute $C>0$ and every $n\ge C(1+\delta^{-1}+\lambda)$,
some code of this form has size strictly greater than $R^n$.
\end{proposition}
\begin{proof}
Stop on the first visit to zero at a time in
$[\lceil n/2\rceil,n]$. Write $Z$ for the number of visits there.
Since $p_{2k}(0)=4^{-k}\binom{2k}{k}$ is bounded above and below
by positive constants times $(k+1)^{-1/2}$, we have
$\mathbb E Z\ge c_1\sqrt n$ for large $n$. Conditional on the first
visit in this window being at time $r$, future steps are independent
fair signs. The expected number of visits including that one is
$\sum_{j=0}^{n-r}p_j(0)\le C_1\sqrt n$. Hence
$\Pr(Z>0)\ge c_1/C_1$. By Corollary~\ref{cor:grid} we have $q_r\ge1/2$
throughout this window once $n\ge2C_0\lambda$. The payoff is at least
\[
 \frac{c_1}{2C_1}(1+\delta)^{n/2}.
\]
Use $\log(1+\delta)\ge\delta/(1+\delta)$ to finish.
\end{proof}

\section{The threshold within the prefix construction}

We next find the exact limiting size for this class on the scale
of the first improvement. Define the entire function
\[
 A(x)=\sum_{k=1}^{\infty}\frac{x^k}{k!(2k-1)}
     =\frac12\int_0^1\frac{e^{xt}-1}{t^{3/2}}\,dt .
\]
The integral follows by expanding the exponential. The function is
strictly increasing on the nonnegative axis, with $A(0)=0$ and
$A(1)>1$, so there is a unique $u_*>0$ with $A(u_*)=1$. In fact
$0.85403<u_*<0.85404$. To check this, the sum through $k=10$
at the first endpoint is below $0.999997$ and at the second is
above $1.000009$. For $0\le x\le1$ the remaining tail is at most
$12/(11\cdot11!\cdot21)$.

Let $P_n$ be the maximum of \eqref{eq:payoff} over these prefix sets,
and $n_{\mathrm{p}}$ the first $n$ with $P_n>1$. These quantities
depend on the underlying join.

\begin{theorem}\label{thm:stopping}
Suppose $\delta\to0$ and $\delta\lambda\to0$. For lengths satisfying
$n\delta\to x\in(0,\infty)$ we have
\begin{equation}\label{eq:stoplimit}
 P_n\longrightarrow
 1+\frac1\pi\int_0^1
     \frac{e^{xt}\,[A(x(1-t))-1]_+}{\sqrt{t(1-t)}}\,dt ,
 \qquad [z]_+=\max(z,0).
\end{equation}
Moreover $\delta n_{\mathrm{p}}\to u_*$. In particular
$\limsup\delta n_*\le u_*$ for unrestricted codes.
\end{theorem}

The equality in the limit formula for $x<u_*$ would allow a vanishingly
small strict gain. To rule out such gains in the prefix class we will
also obtain a finite test with an exact inequality.

\begin{proof}
Write $M=\lfloor n/2\rfloor$, $z=e^{2\phi}$, and measure time in
pairs of steps. Let $a_j=p_{2j}(0)$, and let $f_j$ denote the
probability of first returning to zero at time $2j$, for $j\ge1$.
The classical first-return decomposition \cite[Ch.~III]{Feller}
gives $a_0=1$ and $a_j=\sum_{k=1}^j f_k a_{j-k}$ for $j\ge1$,
by separating the part of the path after its first return. Thus
\[
 \sum_{j\ge1}f_j w^j
  =1-\frac1{\sum_{j\ge0}a_jw^j}
  =1-\sqrt{1-w}.
\]
It follows that $f_j=a_j/(2j-1)=a_{j-1}-a_j$ and
$\sum_{j>M} f_j=a_M$.

First replace all $q_r$ by one. Call the resulting maximum $V_M(z)$.
At a return at time $2j$, the change in expected reward from
continuing until the next return, abandoning the path on failure,
instead of accepting the current reward, is $z^j h_{M-j}(z)$ with
\[
 h_l(z)=\sum_{k=1}^l f_k z^k-1
       =\sum_{k=1}^l f_k(z^k-1)-a_l .
\]
The calculation is a finite-horizon stopping argument
\cite[Chs.~2--3]{Ferguson}. We give the exact summation because
it also identifies the optimal time window. Begin with immediate
acceptance at time zero. At each visited decision node where the
rule continues, replace its reward by the expected reward at the
next return. Summing the changes telescopes, since the next return
is counted as a new decision node unless it lies beyond the horizon.
The probability of a visit at time $2j$ where we continue is at most
$a_j$. Hence the new expectation cannot exceed
\begin{equation}\label{eq:stopfinite}
 1+\sum_{j=0}^{M}a_j z^j [h_{M-j}(z)]_+ .
\end{equation}
Since $h_l$ increases with $l$, all positive terms form an initial
interval of times. Continue on every return in this interval and
accept the first return thereafter, counting time zero as a possible
decision. The probability of continuing at every positive term is
then exactly $a_j$. This proves that \eqref{eq:stopfinite} equals
$V_M(z)$, including the case of immediate acceptance. In particular
\begin{equation}\label{eq:stoptest}
 V_M(z)>1\quad\Longleftrightarrow\quad h_M(z)>0.
\end{equation}

For the asymptotic analysis, if $l\to\infty$ and $l\log z\to y\ge0$,
then
\begin{equation}\label{eq:renewal}
 \sqrt{\pi l}\,h_l(z)\ \longrightarrow\ A(y)-1 .
\end{equation}
Indeed $a_l\sim1/\sqrt{\pi l}$ and
$f_k\sim 1/(2\sqrt{\pi}\,k^{3/2})$ by Stirling's formula. The sum
with $k\ge\rho l$ for fixed $\rho>0$, after multiplication by
$\sqrt{\pi l}$, is a Riemann sum converging to the integral defining
$A(y)$ over $[\rho,1]$. For $k<\rho l$ use
$z^k-1\le C k/l$ when $l\log z$ is bounded, so the omitted
contribution is at most $C'\sqrt{\rho}$. This proves
\eqref{eq:renewal} and also yields $|h_l(z)|\le C''/\sqrt{l+1}$
uniformly for $0\le l\le M$ when $M\log z$ is bounded.

Now $M\log z\to x$. Away from $j/M=0,1$, the summands in
\eqref{eq:stopfinite} multiplied by $M$ converge to the integrand
in \eqref{eq:stoplimit} including its factor $1/\pi$.
The convergence is uniform on compact subintervals of $(0,1)$,
as \eqref{eq:renewal} applies along every subsequence with
$j/M$ convergent there. The endpoint contributions tend uniformly
to zero as the endpoint intervals shrink, by the summable bound
$C/\sqrt{(j+1)(M-j+1)}$ for the original summands and summation
over $j$. This proves the asserted limit for the ideal reward.

For $x\le u_*$ the lower bound $P_n\ge1$ and upper bound $P_n\le V_M(z)$
now suffice for \eqref{eq:stoplimit}. For $x>u_*$ choose a constant
$d>0$ with $x(1-d)>u_*$. By \eqref{eq:renewal} we have
$h_{M-\lfloor dM\rfloor}(z)>0$ eventually. The optimal ideal rule
therefore stops only after time $2\lfloor dM\rfloor$ if it succeeds.
Since $n/\lambda\to\infty$, \eqref{eq:griduniform} gives
$q_r=1-o(1)$ uniformly at such stopping times. This rule attains
at least $(1-o(1))V_M(z)$ for the actual reward.

Finally take $n=\lfloor x/\delta\rfloor$. For $x<u_*$ positive,
\eqref{eq:renewal} gives $h_M(z)<0$ eventually, so
\eqref{eq:stoptest} rules out improvement at this and all shorter
lengths. For $x>u_*$ the integral in \eqref{eq:stoplimit} is positive,
giving strict improvement. Squeezing proves the claim for
$n_{\mathrm p}$, and $n_*\le n_{\mathrm p}$ gives the last assertion.
\end{proof}

This finishes Theorem~\ref{thm:returns}. The calculation leaves room
for codes in which the outside positions of two different words
need not be initial segments in a common ordering. Determining the
first-improvement constant for such unrestricted codes would require
closing the interval from $1/2$ to $u_*$.

\section{An upper profile for unrestricted codes}

It is useful to compare the stopping formula with an upper bound on
the same scale. Keeping the full binomial ratio in the bridge argument
gives a constraint on both the size and the composition of a code.

\begin{proposition}\label{prop:profile}
Suppose $\delta\to0$ and $n\delta\to x\in(0,\infty)$. Then
\[
 \limsup\frac{\alpha(J^n)}{R^n}
 \le U(x):=\max_{0\le t\le1} e^{xt}\sqrt{1-t}
 =\begin{cases}
  1,&x\le1/2,\\[2pt]
  e^{x-1/2}/\sqrt{2x},&x>1/2 .
 \end{cases}
\]
If a sequence of codes has size $(U(x)+o(1))R^n$, a uniformly
chosen word in such a code has balanced outside signs with probability
tending to one. Its fraction of outside positions converges in
probability to $t_x=\max(0,1-1/(2x))$.
\end{proposition}
\begin{proof}
Use the bridge with $0<\tau<1$ fixed and $m$ of order $\sqrt n$
such that $N=n+m$ is even. For a complete word $w$ let $r$ count
its outside letters and let $D$ denote their imbalance. The erasure
and summation over pure words give, before weakening the likelihood
ratios,
\[
 \sum_{w\in\mathcal D} b_{n,\tau}(w)\le R^n,\qquad
 b_{n,\tau}(w)=e^{-\phi r}B(D)
    \left(\tau+(1-\tau)\frac{p_{N-r}(-D)}{p_N(0)}\right).
\]
Consider any sequence of words with $r/n\to t$. If $|D|\to\infty$,
the weights diverge since $\tau B(D)\to\infty$. On a subsequence
of constant $D$, the binomial ratios in Proposition~\ref{prop:bridge}
and Stirling's formula give
\[
 \frac{p_{N-r}(-D)}{p_N(0)}
   =(1+o(1))\sqrt{\frac N{N-r}} .
\]
Here $N-r\ge m\to\infty$ even when $t=1$. Thus at $t=1$ the weights
again diverge, and otherwise their limit is at least
$(1-\tau)e^{-xt}/\sqrt{1-t}$. It is at least this quantity times
$\min_{D\ne0} B(D)>1$ if we restrict to nonzero integer imbalances.

The reciprocal of $e^{-xt}/\sqrt{1-t}$ has its unique maximum
at $t_x$, by differentiation. Extracting subsequences of $r/n$
and then of the integer imbalances gives a uniform lower bound
$(1-\tau)/U(x)-o(1)$ on all weights. On the words for which
$|r/n-t_x|\ge\rho$ or $D\ne0$, for any fixed $\rho>0$, this lower
bound improves to $(1-\tau)(1+\gamma_\rho)/U(x)-o(1)$ with
$\gamma_\rho>0$ independent of $\tau$. Indeed the continuous
maximum away from $t_x$ is strictly smaller, and the nonzero
imbalance factor is uniformly separated from one.
Summing the first bound and then letting $\tau$ decrease to zero
proves the size estimate. In the case of asymptotic equality the
two bounds give a limiting upper fraction at most
$\tau/((1-\tau)\gamma_\rho)$ for the exceptional words.
Letting $\tau$ decrease to zero proves both concentration statements.
\end{proof}

\chapter{The cost of an outside letter}\label{chap:stability}

The strict inequality of Chapter~\ref{chap:returns} gives uniqueness
of the best code in a long initial interval. At a single pure word
the slack we proved can be as small as a constant divided by the
length. To get a bound independent of the length, we will charge
each outside word to an entire coordinate subcube of pure words.
Only the directions available in that subcube and its neighbors
will enter the estimate.

\section{An exact deficit}

For a list of the joins in Theorem~\ref{thm:returns} write
\[
 \mathcal I=\prod_i I_i,\qquad P=\prod_i R_i,\qquad R_{\min}=\min_i R_i.
\]
A line in direction $i$ in $\mathcal I$ fixes all coordinates other
than $i$. Replacing a line means removing its pure words and inserting
words with the same fixed coordinates and outside letters in direction
$i$.

\begin{theorem}\label{thm:stability}
Suppose $n\max_i\delta_i\le c$ with $c$ as in
Theorem~\ref{thm:returns}. For all sufficiently large $R_{\min}$,
the largest size of a code using at least one outside letter is
\begin{equation}\label{eq:second}
 P-\min_i\{R_i-\alpha(X_i)\}.
\end{equation}
The loss is between $\kappa R_{\min}$ and $R_{\min}-1$ for an absolute
$\kappa>0$. Every code with loss less than $\kappa R_{\min}^2/2$
is obtained by replacing disjoint lines with nonempty independent
sets of outside letters in their respective directions and possibly
deleting further pure words.

More generally, a word with outside set $S\ne\varnothing$ forces a loss
of at least
\begin{equation}\label{eq:volume}
 \kappa\,\frac{\prod_{i\in S} R_i}
                    {\log_{R_{\min}}\big(\prod_{i\in S} R_i\big)}
 \ \ge\ \kappa\,\frac{R_{\min}^{|S|}}{|S|}.
\end{equation}
\end{theorem}

We start with a bound that also permits a fully specified auxiliary
graph $W$ with the two product certificates at $s=\alpha(W)$, as
in Proposition~\ref{prop:bridge}. In this setting the pure region
means $\mathcal I\times V(W)$. Its maximum code size is $sP$, since
the auxiliary code can be chosen independently over each pure word.

\begin{lemma}\label{lem:volume}
Let $\mathcal D$ be a code on $(\prod_i J_i)W$ under the short-length
hypothesis of Theorem~\ref{thm:stability}. Let $U\subseteq\mathcal I$
consist of pure words agreeing with some outside word of $\mathcal D$
in all its pure positions, ignoring the auxiliary letter. Write
$M=|U|$. Then $sP-|\mathcal D|\ge0$. If $M>0$,
\begin{equation}\label{eq:entropyloss}
 sP-|\mathcal D|\ \ge\
 \kappa\,\frac{M}{\log_{R_{\min}}M},\qquad
 \kappa=\frac{\epsilon}{2(1+\epsilon)} .
\end{equation}
\end{lemma}

\begin{proof}
For each $y\in\mathcal I$ write $m_y$ for $s$ minus the number of
codewords with pure part exactly $y$ and no outside letters. The
auxiliary letters of these words form a code, so $m_y$ is a
nonnegative integer. At $y\in U$ count the directions $i$ in which
the full line through $y$ is contained in $U$, and call this number
$d(y)$. Every retained outside word with outside set $S$ agrees in
its pure positions with an entire coordinate subcube of size
$\prod_{i\in S} R_i$ containing $y$. This subcube lies in $U$.
Consequently $d(y)\ge1$, and all positions of $S$ are among the
$d(y)$ counted directions.

Erase the pure letters of all retained words at $y$ and discard
positions outside these directions, keeping the auxiliary coordinate.
As before this is an injective map to a partial code. Apply
\eqref{eq:strict} with $d=d(y)$ in place of $n$, and subtract the
$s-m_y$ terms with no outside letters. For each other term with
$r=|S|\ge1$, we have
\[
 \frac{\prod_{i\in S}(T_i/R_i)}{1+\epsilon r/d}
 \le\frac{1+2cr/d}{1+\epsilon r/d}
 \le 1-\frac{\kappa r}{d}
 \le 1-\frac{\kappa}{d}.
\]
Here $d\le n$ permits \eqref{eq:priceconvert} on the shorter list.
Thus the sum $t_y$ of $\prod_{i\in S}R_i^{-1}$ over the retained
outside words at $y$ satisfies
\[
 0<t_y\le (1-\kappa/d(y))m_y.
\]
In particular $m_y\ge1$. This integer lower bound makes the argument
uniform in the size of the auxiliary graph. Summing $t_y$ over $U$
counts every outside word exactly once. We conclude that
\begin{equation}\label{eq:localdeficit}
 sP-|\mathcal D|
   =\sum_{y\in\mathcal I}m_y-\sum_{y\in U}t_y
   \ge\kappa\sum_{y\in U}\frac1{d(y)} .
\end{equation}

For $M>0$, let $Z$ be uniform on $U$, using natural logarithms
in the entropy $H$. Conditional on all coordinates but $i$, the
law of $Z_i$ is uniform on its available fiber. On a full line
the entropy of that law is $\log R_i$. The entropy chain rule and
the fact that conditioning reduces entropy give
\begin{align*}
 (\log R_{\min})\mathbb E d(Z)
 &\le \sum_i H(Z_i\mid Z_{-i})\\
 &\le \sum_i H(Z_i\mid Z_1,\ldots,Z_{i-1})=\log M .
\end{align*}
This is the singleton conditional entropy bound in the family
studied in \cite{Madiman}. Convexity of the reciprocal on the
positive axis in \eqref{eq:localdeficit} now gives
\eqref{eq:entropyloss}. The denominator is positive since
$M\ge R_{\min}\ge2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:stability}]
Take $W$ to have one vertex. If a word has outside set $S$, the
subcube used in the lemma gives $M\ge\prod_{i\in S}R_i$.
The function $t/\log_{R_{\min}}t$ is increasing on $t\ge3$.
This proves \eqref{eq:volume} and shows that any word with two
or more outside positions costs at least $\kappa R_{\min}^2/2$.

Below that loss each outside word corresponds to a line of pure
words. None of these pure words can belong to the code, since they
are confusable with the outside word. Distinct corresponding
lines must be disjoint. Indeed two different lines through a common
point have different directions, and the two outside words then
have no distinguishing coordinate. For words on one line the
outside letters must form an independent set of $X_i$. Conversely
disjoint lines have a common fixed coordinate with different fixed
values, since otherwise their constraints could be satisfied
simultaneously. Thus replacements on disjoint lines are compatible.
A pure word off a given line also disagrees with its fixed values
somewhere. These arguments prove the claimed description in both
directions.

The least single-line loss is exactly the loss in \eqref{eq:second}.
It is at most $R_{\min}-1$ by choosing a direction of minimum
alphabet size, since $X_i$ is nonempty. Every line loss is at least
$\kappa R_i$ by the lemma in one position, applied to a maximum code
of $X_i$ with $M=R_i$. Thus several replacements cannot lower the
least cost. For $R_{\min}$ sufficiently large,
$\kappa R_{\min}^2/2$ exceeds $R_{\min}-1$, proving optimality even
among all codes using outside letters.
\end{proof}

\begin{example}
If all $R_i=R$ and the loss is below $\kappa R^2/2$, write $l_i$
for the number of replaced lines in direction $i$ and $b_{ij}$ for
the number of outside letters inserted on its $j$th such line. The
loss has the exact expression
\[
 \sum_{i=1}^n\sum_{j=1}^{l_i}(R-b_{ij})+e ,
\]
where $e$ is the number of additional pure words deleted. In particular
a loss at most $AR$ for fixed $A$ permits at most $\lfloor A/\kappa\rfloor$
replacements for all sufficiently large $R$, uniformly in the length.
\end{example}

\section{Stability under changes of the alphabet}

The final graphs will share a pure alphabet of size $R$ after some
additional isolated letters have been included. This operation
partitions codes into disjoint parts. Universal letters, which are
adjacent to every other letter, require a separate argument.

\begin{corollary}\label{cor:padding}
Use joins with a common pure size $R_0$ sufficiently large and
$n\max_i\delta_i\le c$. Permit comparison factors $E_{R_0}$,
omitting them from the excess condition. In every factor add
$R-R_0\ge0$ isolated letters by disjoint union and then any number
of universal letters adjacent also to one another. Label the
enlarged pure alphabets identically by $I$ with $|I|=R$.
Permit any further edge additions that leave $I$ independent.
With the auxiliary $W$ of Lemma~\ref{lem:volume}, every code
of size greater than
\[
 sR^n-\kappa R_0
\]
is supported on $I^n\times V(W)$. The entire list of codes above
this cutoff consists of arbitrary choices of a code in $W$ over
each pure word, subject only to the size cutoff. In particular the
maximum is $sR^n$ and is attained by taking a maximum auxiliary code
over each pure word.
\end{corollary}

\begin{proof}
It suffices to treat the graphs before the further edge additions,
since these can only remove codes and preserve the pure region.
First leave out universal letters. Partition according to the
positions using new isolated letters and their values, and fix
also the pure letters used at every remaining comparison factor.
Different parts are distinguished by construction. Within each
part with $j$ ordinary joins left, the maximum is $sR_0^j$ by
Lemma~\ref{lem:volume}, with the case $j=0$ given by $W$ alone.
Every part has nonnegative deficit. A part with any outside word
has deficit at least $\kappa R_0$ by the same lemma, since
$M\ge R_0$. The sum of the pure maxima is $sR^n$.

Now any universal letter can be replaced by any old letter without
losing a distinction. This preserves code size, even if different
occurrences are replaced differently. If an original outside letter
occurs, retain it. If a universal letter occurs in a join factor,
replace that occurrence by an original outside letter. In either
case the preceding loss bound applies. In the remaining case every
impure occurrence is universal in a comparison factor. Take a word
with such an occurrence and replace it by $R$ versions, one for each
pure choice there. Make fixed pure replacements for the other
universal occurrences. All old distinctions persist and the new
versions distinguish one another. This gains $R-1\ge\kappa R_0$
words within the pure region. The resulting upper bound proves the
claim. Inside the pure region different base words are automatically
distinguished, so the description of the entire list follows.
\end{proof}

For $W$ a single vertex the cutoff thus gives precisely the pure
subsets of the indicated sizes. Its order of loss is unavoidable
when universal padding is present and $R_0$ is comparable to $R$.
One universal letter in a word can replace a full pure line at cost
$R-1$, by fixing all other coordinates to their values on that line.

\chapter{Encoding a common denominator}\label{ch:encode}

Each grid has two relevant numerical attributes.
The contribution modulo one of $B_k$ is $1/k$, while its order is
quadratic in $k$. To prescribe an arbitrary residue at a prime $p$,
we could take up to $p-1$ copies of $B_p$. Our goal is to replace
that multiplicity by smaller auxiliary denominators. We will use the
same construction at successive scales. A counting argument at the
end of this chapter bounds the savings possible by this method.

\section{A recursive construction}

For real $x\ge6$, put
\[
 \mathcal P(x)=\{p\text{ prime}:x/2<p\le x\},
 \qquad K(x)=\prod_{p\in\mathcal P(x)}p .
\]
A representation is a finite multiset of odd integers $k\ge3$.
Its value is the sum of $1/k$ over these entries, counted with
multiplicity. Its cost is the sum of $k^2$ with the same multiplicities.
An empty multiset has value and cost zero. The prime number theorem
\cite{PNT} gives $\log K(x)\sim x/2$ and
$|\mathcal P(x)|\sim x/(2\log x)$.

\begin{lemma}\label{lem:cost}
There is a positive integer $C(x)$ such that for every integer
$0\le h<K(x)$ the fraction $h/K(x)$ has a representation modulo one
of cost at most $C(x)$. For every $\varepsilon>0$,
\[
 C(x)=O_\varepsilon\bigl(
    x^3(\log x)^2(\log\log x)^{2+\varepsilon}\bigr).
\]
\end{lemma}
\begin{proof}
For a rational $a$ whose reduced denominator divides a squarefree
integer $K$, its residue at $p\mid K$ is $pa$ reduced modulo $p$.
The denominator after multiplication is invertible there. Two such
rationals agree modulo one exactly when their residues agree at
every $p\mid K$, by the Chinese remainder theorem on multiplying
through by $K$.

Here are precise recursion rules. Take $y=\lfloor4\log x\rfloor$.
Recurse only when $x\ge28$, $6\le y<x/2$ and $K(y)>x$.
In all other cases use the direct representation. For each
$p\in\mathcal P(x)$ take as many copies of $p$ as the desired
residue in $\{0,\ldots,p-1\}$. In this case set
\[
 C(x)=\sum_{p\in\mathcal P(x)}(p-1)p^2,\qquad
 D(x)=|\mathcal P(x)|.
\]
Here $D(x)$ is an integer upper bound on the actual value of each
representation. The prime number theorem implies $K(y)=x^{2+o(1)}$,
so only a bounded range needs the direct rule.

In the recursive case put $Q=K(y)$, $C'=C(y)$ and $D'=D(y)$, and set
\begin{equation}\label{eq:costrec}
 C(x)=\left(1+2\sum_{p\in\mathcal P(x)}p^2\right)C',
 \qquad D(x)=C(x).
\end{equation}
The second bound is automatic from the first since $1/k\le k^2$.
By induction $D'\le C'$. Fix a prime $p\in\mathcal P(x)$ at which the
desired residue $u_p$ is nonzero. The prime sets at the two scales are
disjoint. Choose $0\le z<p$ with
\[
                 D'+z/Q\equiv u_p\pmod p .
\]
This is possible since $p\nmid Q$. Also $z<Q$. The inner rule gives
a multiset of cost at most $C'$ and value $b+z/Q$ with integer
$0\le b\le D'$. Multiply all its entries by $p$ and adjoin $D'-b$
copies of $p$. The value of the resulting multiset is exactly
\[
                  \frac{D'+z/Q}{p}.
\]
Its cost is at most $p^2(C'+D')\le2p^2C'$. It gives the prescribed
residue at $p$ and zero at every other prime of $\mathcal P(x)$.
At zero residues we simply use the empty multiset.

Let $S$ be the combined value after all these steps. The denominator
of $S$ divides $K(x)Q$ by the displayed formula, regardless of the
entries used in the deeper levels of the recursion. Matching the
residues at all large primes implies that $h/K(x)-S$ has denominator
dividing $Q$. One last application of the inner rule realizes this
difference modulo one at cost at most $C'$. This accounts for the
initial $1$ in \eqref{eq:costrec}.

It remains to estimate the recurrence. The factor multiplying $C'$
is at most $A x^3/\log x$ for an absolute $A$ and large $x$.
First prove $C(x)\le B_\varepsilon x^3(\log x)^{2+\varepsilon}$
by induction. Substitution of this bound at $y$ gives a ratio to the
proposed bound at $x$ at most
\[
 64A\frac{(\log(4\log x))^{2+\varepsilon}}{(\log x)^\varepsilon},
\]
which tends to zero. Take $B_\varepsilon$ large enough to cover the
bounded initial range. Applying \eqref{eq:costrec} once more with
this established estimate at $y$ yields the claimed bound.
\end{proof}

\begin{example}
Take $x=64$ and ask for the value $1/37$ modulo one.
The inner scale is $y=16$ with $Q=11\cdot13=143$ and $D'=2$.
Only the residue at $37$ is nonzero. We need $2+z/143\equiv1\bmod37$,
so $z=5$. The direct inner rule gives $8/11+4/13=1+5/143$.
Dividing these fractions by $37$ and adding $1/37$ gives the
required residue. The unwanted difference is $4/143$. Since
$9/11+2/13=1-4/143$, the complete identity is
\[
 \frac{8}{37\cdot11}+\frac{4}{37\cdot13}+\frac1{37}
    +\frac9{11}+\frac2{13}=1+\frac1{37}.
\]
For this particular numerator one copy of $37$ would suffice.
The example shows how the same rule handles any request, including
the correction at the smaller primes.
\end{example}

\begin{corollary}\label{cor:arith}
For an integer $M\ge8000C(x)$ and every integer $0\le h<K(x)$,
there is a graph $F_h$ as in Theorem~\ref{thm:grid} satisfying
\[
 \lambda_h=\Theta(F_h)=M+h/K(x),\qquad
 |V(F_h)|\le2M,\qquad \alpha(F_h)\ge999M/1000 .
\]
Its decomposition includes at least one isolated vertex.
\end{corollary}
\begin{proof}
For $h=0$ use $E_M$. Otherwise use a disjoint union of the prescribed
grids. Its order is at most $8C(x)\le M/1000$ since $4(k+1)^2\le8k^2$
for $k\ge3$. Its capacity equals $b+h/K(x)$ for a nonnegative
integer $b$ by Theorem~\ref{thm:grid}, and is bounded by its order.
Adjoin $M-b$ isolated vertices. They alone supply the asserted
independence bound, and the new order is at most $M+M/1000$.
\end{proof}

\section{Lower bounds on the cost of residues}

If the reduced denominator of a represented fraction is divisible by
$K(x)$, its cost is at least $\sum_{p\in\mathcal P(x)}p^2$. Indeed
each prime must divide some entry, and the sum of the squares of
distinct prime divisors of a single entry $k$ is at most $k^2$,
by repeated use of $a+b\le ab$ for $a,b\ge2$. This gives a cost
of order at least $x^3/\log x$ for even one such fraction.

For an exponentially large family the restriction is stronger.
We show that the powers of $\log x$ and $\log\log x$ in
Lemma~\ref{lem:cost} are both forced up to a factor of
$(\log\log x)^{o(1)}$. This assertion concerns sums of grid
fractions. It does not give a lower bound for arbitrary graphs.

\begin{lemma}\label{lem:fractioncount}
Let $H(B)$ be the logarithm of the number of distinct rational sums
$\sum_j 1/d_j$ with positive integer $d_j$ and $\sum_j d_j^2\le B$,
allowing repetitions and the empty sum. Then
\[
 H(B)=O\left(\frac{B^{1/3}\log\log B}{(\log B)^{2/3}}\right)
 \qquad (B\to\infty).
\]
\end{lemma}
\begin{proof}
First count multisets without identifying equal values. For $s>0$
the logarithm of their number under the budget is at most
\begin{align*}
 sB+\log\prod_{d\ge1}(1-e^{-sd^2})^{-1}
 &=sB+\sum_{j\ge1}\frac1j\sum_{d\ge1}e^{-sjd^2}\\
 &\le sB+\frac{\sqrt\pi}{2\sqrt s}\sum_{j\ge1}j^{-3/2}.
\end{align*}
Indeed every eligible multiset has weight at least $e^{-sB}$ in
the product, and the inner sum is bounded by the integral starting
at zero. Taking $s=B^{-2/3}$ gives $H(B)=O(B^{1/3})$ for $B\ge1$.

To exploit coincidences of values, write
\[
 T=B^{1/3}(\log B)^{-2/3},\qquad
 U=T\log B,\qquad V=T(\log B)^2.
\]
We may assume $B$ large. First record directly all entries larger
than $U$. Those in $(U,V]$ number at most $B/U^2=T$. There are at
most $\binom{\lfloor V\rfloor+\lfloor T\rfloor}{\lfloor T\rfloor}$
multisets of this type by counting multiplicities. Their logarithmic
count is $O(T\log\log B)$ by $\binom ab\le(ea/b)^b$. Entries above
$V$ number at most $T/(\log B)^2$ and each is at most $\sqrt B$.
Even recording an ordered list with its length costs only
$O(T/\log B)$ in logarithmic count.

Of the remaining entries, those having no prime power divisor above
$T$ divide $\operatorname{lcm}(1,\ldots,\lfloor T\rfloor)$. Their sum
of reciprocals is at most $B$ and has denominator dividing this
common multiple. The logarithm of the latter is $O(T)$ by the prime
number theorem, so the logarithmic count of these sums is $O(T)$.

Each remaining entry has a prime power divisor $q\in(T,U]$.
Assign the entry to the largest such divisor and write it as $qd$.
For the group with divisor $q$ let $b_q$ be the sum of the
corresponding $d^2$. We have
\[
 \sum_q q^2 b_q\le B,\qquad \sum_q b_q\le B/T^2=T(\log B)^2 .
\]
The number of prime powers up to $U$ is $O(U/\log U)=O(T)$ by the
prime number theorem, as the higher powers contribute at most
$O(\sqrt U\log U)$. The number of nonnegative integer budget vectors
therefore has logarithm $O(T\log\log B)$, by the same multiplicity
count as above.

Given these budgets the sum from group $q$ is $1/q$ times a sum
counted by $H(b_q)$ on the logarithmic scale. Using the first bound
and H\"older's inequality, the logarithm of the total number of
choices is at most a constant times
\[
 \sum_q b_q^{1/3}
 \le B^{1/3}\left(\sum_{T<q\le U}\frac1q\right)^{2/3}
 =O\bigl(T(\log\log B)^{2/3}\bigr).
\]
The sum is over prime powers only. Each dyadic interval starting
at $t\ge T$ contributes $O(1/\log T)$ by the preceding prime power
count, and $O(\log\log B)$ intervals suffice. Combining the records
proves the claimed estimate.
\end{proof}

\begin{theorem}\label{thm:encodinglower}
Fix $a>0$. If at least $\exp(ax)$ different fractions $h/K(x)$
modulo one have representations of cost at most $B$, then for
all sufficiently large $x$,
\[
 B\ \ge\ c_a\,x^3(\log x)^2
             \frac{(\log\log x)^2}{(\log\log\log x)^3}
\]
for some $c_a>0$.
\end{theorem}
\begin{proof}
We may assume $B<x^4/16$, since otherwise the conclusion already
holds for large $x$. Thus each entry $k\le\sqrt B$ contains at most
one prime from $\mathcal P(x)$, with multiplicity at most one.
Group those entries divisible by $p\in\mathcal P(x)$ as $k=pd$
and let $B_p$ be the sum of the $d^2$ in that group. The residue
at $p$ is determined by the rational sum of $1/d$ in its group,
since $p\nmid d$. Other entries have zero residue at $p$.
These residues determine the required fraction modulo one.

Fix a large constant $A$ depending on $a$. Since
$\sum_p B_p\le4B/x^2$, at most $4x/(A\log x)$ primes can have
$B_p>A B\log x/x^3$. For these exceptional primes record the residues
directly, using at most $4x/A$ in logarithmic count. The choices of
the exceptional set contribute at most $|\mathcal P(x)|\log2=o(x)$.
For every other prime use Lemma~\ref{lem:fractioncount} with
$B'=AB\log x/x^3$. Thus
\[
 ax\le o(x)+4x/A+|\mathcal P(x)|H(B').
\]
With $A>8/a$ this requires $H(B')\ge c'_a\log x$. In particular
$B'\to\infty$, and the crude bound $H(B')=O((B')^{1/3})$
forces $B'\ge c''_a(\log x)^3$. If $B'>(\log x)^4$ the desired
conclusion follows already. In the remaining range,
$\log B'$ is comparable to $\log\log x$ and $\log\log B'$ is
comparable to $\log\log\log x$. Inserting the lemma's refined
estimate and cubing gives
\[
 B'\ \ge\ c'''_a(\log x)^3
          \frac{(\log\log x)^2}{(\log\log\log x)^3}.
\]
The definition of $B'$ finishes the proof.
\end{proof}

In particular the least budget sufficient for all residues is
$x^3(\log x)^2(\log\log x)^{2+o(1)}$, since $\log K(x)\sim x/2$.
Replacing the cost $\sum k^2$ by the actual total order of the
grids has the same asymptotic effect, as $4k^2\le4(k+1)^2\le8k^2$.

\chapter{The cost of hiding an algebraic excess}\label{ch:walks}

The fair signs in the return construction came from one particular
pair of multiplicities. The algebraic interpolation generally forces
unequal jumps, with a law depending on the field. A second difficulty
occurs when the order is close to twice the independence number.
Almost every jump may then be zero. We show that both changes preserve
the two limiting constants. In fact one can share the part of the
graph responsible for the delay among all the alternatives in an
arbitrary monotone table.

\section{A tradeoff with two integer parameters}

For a graph $J$ with $\alpha(J)=R$ write $n_*(J)$ for the least
$n\ge1$ with $\alpha(J^n)>R^n$, taking value infinity if none exists.
We use $u_*$ of Theorem~\ref{thm:stopping}. The integer $q$ below
controls the additive loss that can be hidden.

\begin{theorem}\label{thm:awalk}
Fix a nonnegative inclusion-decreasing algebraic table $f$ as in
Theorem~\ref{thm:monotone}. There are positive integers $a,c,d$
and an integer $e$, all depending only on the table. For every
$0<\varepsilon<1/2$ and all integers
\[
                 q\ge q_0(f,\varepsilon),\qquad R\ge 2aq
\]
one can realize this table under the edge-count bounds in
\eqref{eq:edgescontrol} on connected diameter-two graphs $J_S$
of common order
\begin{equation}\label{eq:aworder}
             N=2R+cq+e,\qquad
             \alpha(J_S)=R,\qquad \Theta(J_S)=R+f(S).
\end{equation}
The capacities evaluate all graph polynomials exactly.
For $\xi=f(S)>0$,
\begin{equation}\label{eq:awtrade}
   (1/2-\varepsilon)R/\xi<n_*(J_S)
             \le (u_*+\varepsilon)R/\xi .
\end{equation}
There is a common independent set $I$ of size $R$.
In a mixed product of $n$ graphs put $\Delta=\max_i f(S_i)$.
Whenever $n\Delta\le(1/2-\varepsilon)R$, the largest code
using any word outside $I^n$ has size exactly
\[
                    R^n-dq-\min_i e_{S_i}
\]
for fixed integers $e_S$ depending only on the table and the chosen
construction. This holds also when $\Delta=0$.
\end{theorem}

In particular one can take $q$ large and fixed for any specified
accuracy and additive loss allowance. The order is then $2R+O(1)$.
Taking $q\to\infty$ arbitrarily slowly gives $N/R\to2$ and the
limiting bounds $1/2$ and $u_*$, with an unbounded allowance.
Taking $q$ proportional to $R$ gives a linear allowance.
Within the architecture $E_R\vee X$ the coefficient two is optimal
for positive excess, since $\Theta(X)=R+\xi$ by \eqref{eq:joinmax}
forces $|V(X)|\ge R+\xi$. This last observation uses the join
hypothesis.

\section{Uniform estimates for walks with a holding probability}

Consider independent centered integer steps $Z_i$ in a fixed bounded
set. Within each row of a sequence of experiments let $0<\rho\le1$
and suppose that for some $\nu>0$ we have uniformly in $i$
\begin{equation}\label{eq:awuniform}
 \sigma_i^2=\mathbb E Z_i^2=(\nu+o(1))\rho,\qquad
 |\phi_i(u)|\le e^{-c_1\rho u^2}\quad (|u|\le\pi),
 \qquad \phi_i(u)=\mathbb E e^{\mathrm i u Z_i},
\end{equation}
where $c_1>0$. A family converging uniformly to one nondegenerate
span-one law has these properties with $\rho=1$. Indeed
$1-|\phi_i(u)|^2$ is the average of $1-\cos(u(Z_i-Z_i'))$
for an independent copy $Z_i'$. The limiting average is positive
off zero on this interval by the greatest common divisor condition
on the differences of the support. Near zero use its quadratic
term. If instead mass at zero is bounded below and the mass at
$-1$ is at least a positive multiple of $\rho$, the same two-copy
formula gives the required exponential bound directly.

\begin{lemma}\label{lem:awlocal}
Write $V$ for the sum of the variances of a list of such steps and
$p(k)$ for the mass of its sum at $k$. Uniformly as $V\to\infty$,
for bounded integer $k$ and an extra independent step $Z$ satisfying the same
conditions, we have
\[
 p(k)\sim(2\pi V)^{-1/2},\qquad
 \log\frac{p(0)}{\Pr(\sum_i Z_i+Z=0)}
             =(1+o(1))\frac{\mathbb E Z^2}{2V}.
\]
\end{lemma}
\begin{proof}
We give the Fourier calculation since we need the effect of deleting
even a single rare jump. For the usual local central limit theorem
see \cite[Ch.~2]{AWLawler}. In the inversion integral for $p(k)$
put $u=v/\sqrt V$. The product $\prod_i\phi_i(u)$ is bounded in
modulus by $e^{-c_2 v^2}$ and tends to $e^{-v^2/2}$ for fixed $v$,
since the sum of third absolute moments is $O(V)$ by boundedness.
This proves the first estimate. For the difference between the
two central masses the integrand has the extra factor
$1-\mathbb E e^{\mathrm i u Z}$. Dividing this factor by
$\mathbb E Z^2/V$ gives a limit $v^2/2$, dominated by $v^2/2$
by centering and the integral remainder for the exponential.
Gaussian integration and division by $p(0)$ prove the second estimate.
Both arguments work along every sequence satisfying the bounds.
\end{proof}

At an interior parameter $t$ let
\[
 u=\log(t/7),\quad v=\log(9/t),\quad
 B(x)=\frac{v e^{ux}+u e^{-vx}}{u+v}.
\]
Thus $B(0)=1$ and $B(x)>1$ off zero. Think of $Z_i$ as the
imbalance of a random summand chosen with probability proportional
to its value at $t$.

\begin{lemma}[A bridge for unequal steps]\label{lem:awbridge}
Fix $t\in(7,9)$ and $0<\eta<1/2$. In sufficiently late rows,
on any list of $l\ge1$ steps satisfying \eqref{eq:awuniform}
one can change the independent law so that the probability of
every feasible specification of $r$ steps, of sum $D$, is multiplied
by a factor $L$ satisfying
\begin{equation}\label{eq:awgain}
 B(D)L\ge\exp\!\left(\frac{(1/2-\eta)r}{l+b/\rho}\right).
\end{equation}
Here $b$ is fixed, independent of $l$ and the row. The same statement
holds for specifications of labels that determine these steps
if the law conditional on the steps is left unchanged.
\end{lemma}
\begin{proof}
Append $\lceil b_0/\rho\rceil$ independent steps of one of the
permitted laws. In the enlarged list condition on total sum zero
with probability $1-\tau$, keeping the original law with probability
$\tau$, where $0<\tau<\eta/2$. Restrict to the original positions.
Writing $p_{\rm all},p_{\rm rem}$ for the masses on the entire
extended list and after deleting the specified steps gives
\[
 L=\tau+(1-\tau)\frac{p_{\rm rem}(-D)}{p_{\rm all}(0)}.
\]
Take $b_0$ large. All intermediate variances are bounded below by
$\nu b_0/2$. Delete the $r$ steps one by one and apply
Lemma~\ref{lem:awlocal}. Each variance removed is at least
$(\nu-o(1))\rho$, and the variance before any removal is at most
$(\nu+o(1))\rho(l+b/\rho)$ for $b=b_0+1$. Thus
\[
 \frac{p_{\rm rem}(0)}{p_{\rm all}(0)}
 \ge \exp\!\left(\frac{(1/2-\eta/2)r}{l+b/\rho}\right)
\]
by first taking $b_0$ large and then taking sufficiently late rows.
At $D=0$ convexity gives \eqref{eq:awgain}. At large $|D|$ we have
$\tau B(D)\ge e^{1/2}$. For the remaining finitely many nonzero
integers choose $b_0$ large enough that
$B(D)p_{\rm rem}(-D)\ge p_{\rm rem}(0)$ by the first local estimate.
The same convexity argument applies.
\end{proof}

\section{Returns on a changing time scale}

\begin{lemma}\label{lem:awstop}
Within each row let the steps be identically distributed with
variance $w$ satisfying \eqref{eq:awuniform}. Suppose
$\delta\to0$ through positive values and $\delta/w\to0$.
Use the reward $(1+\delta)^r$ on accepting a prefix at a return to
zero at time $r$ and zero on failure. Time zero is permitted.
At horizons $n\delta\to x>0$ the maximal expected reward has the
limit on the right of \eqref{eq:stoplimit}. Its first strict
improvement over one occurs at a horizon asymptotic to $u_*/\delta$.
For $x>u_*$ an optimal rule accepts only at times at least $c_x n$
for some $c_x>0$ and all sufficiently late rows.
\end{lemma}

\begin{proof}
Let $a_j$ be the mass at zero at time $j$, $f_j$ the probability
of first return at $j\ge1$, and $U_j=1-\sum_{k=1}^j f_k$.
The first-return decomposition gives
\[
 \left(\sum_{j\ge0}a_j z^j\right)
 \left(\sum_{j\ge0}U_j z^j\right)=\frac1{1-z},\qquad 0<z<1 .
\]
We claim that uniformly as $lw\to\infty$,
\begin{equation}\label{eq:awtail}
 a_l\sim\frac1{\sqrt{2\pi wl}},\qquad
 U_l\sim\sqrt{\frac{2w}{\pi l}} .
\end{equation}
The first statement follows from Lemma~\ref{lem:awlocal}.
In addition $a_j\le C/\sqrt{wj}$ for $j\ge1$ by the same
Fourier bound. Thus for $s>0$ a Riemann sum gives
\[
 \sum_{j\ge0}a_j e^{-sj/l}\sim\sqrt{\frac{l}{2ws}},\qquad
 \sum_{j\ge0}U_j e^{-sj/l}\sim\sqrt{\frac{2wl}{s}} .
\]
For the first sum, the terms $1\le j\le h l$ contribute
$O(\sqrt{hl/w})$, and the tail above $Ml$ is exponentially small
in $M$ after normalization. The second estimate follows by the
product identity.

Here is the monotonicity argument for passing to individual tails,
in the spirit of \cite[Ch.~XIII, \S5]{AWFeller}.
Place mass $U_j/\sqrt{2wl}$ at $j/l$. The transforms just computed
converge to those of $dt/\sqrt{\pi t}$ on $t>0$.
To justify convergence on bounded intervals, weight both measures
by $e^{-t}$ and push them forward by $t\mapsto e^{-t}$ to $[0,1]$.
All nonnegative integral moments converge, including the total
masses. Uniform polynomial approximation gives convergence on
continuous functions, hence on intervals with atomless endpoints
by continuous upper and lower approximations. On bounded original
intervals the weight can be removed by continuous multiplication.
Taking averages on $[1-h,1]$ and $[1,1+h]$ now squeezes
$U_l\sqrt{l/(2w)}$ to $1/\sqrt\pi$ by monotonicity and $h\downarrow0$.
This proves \eqref{eq:awtail}. We also have $U_j\le C\sqrt{w/j}$
for all $j\ge1$, since for bounded $jw$ we may use
$U_j\le\Pr(Z_1\ne0)\le w$.

Put $z=1+\delta$ now, and set
\[
 h_l(z)=\sum_{j=1}^l f_j z^j-1
       =(z-1)\sum_{j=0}^{l-1}U_j z^j-U_l z^l .
\]
For $lw\to\infty$ and $l\log z\to y\ge0$, \eqref{eq:awtail}
and another Riemann sum give
\begin{equation}\label{eq:awtest}
 \sqrt{\frac{\pi l}{2w}}\,h_l(z)
     \longrightarrow
     y\int_0^1 e^{yt}\frac{dt}{\sqrt t}-e^y=A(y)-1.
\end{equation}
The term at zero after scaling is $O((lw)^{-1/2})$.
The bound on $U_j$ controls the lower endpoint, and integration
by parts gives the last identity with $A$ from
Chapter~\ref{chap:stopping}.

The telescoping proof of \eqref{eq:stopfinite} uses only renewal
and the monotonicity of $h_l$ in $l$. Counting individual steps
instead of pairs gives the exact maximum
\[
 1+\sum_{j=0}^n a_j z^j [h_{n-j}(z)]_+ .
\]
Thus improvement is equivalent to $h_n(z)>0$.
For $n\delta\to x>0$, \eqref{eq:awtest} gives the desired threshold
by taking $x$ on either side of $u_*$. When $x>u_*$, take $c_x>0$
with $(1-c_x)x>u_*$. All terms through $\lfloor c_x n\rfloor$
have positive continuation gain for large rows, as asserted.

In the interior of the Riemann sum the variance factors in
\eqref{eq:awtail} and \eqref{eq:awtest} cancel and give precisely
the integrand in \eqref{eq:stoplimit}. These asymptotics are uniform
on compact interior intervals by applying them along convergent
subsequences of $j/n$. For all $0\le l\le n$ the positive part of
$h_l(z)$ is at most $C_x(1+\sqrt{wn})/n=O_x(\sqrt{w/n})$ from the
tail sum. Thus the term at $j=0$ is negligible and the remaining
summands are at most $C_x/\sqrt{jn}$. This proves convergence
including the endpoints.
\end{proof}

\section{One large common summand and a fixed graph of choices}

We prove Theorem~\ref{thm:awalk}. Choose the point $t\in(7,15/2)$
for the whole table as in Chapter~\ref{ch:monotone}.
Use Lemma~\ref{lem:positivitycorrection} with $J$ sufficiently
large for the interpolation and at least two. Write
\[
 P=\sum_{j=1}^m v_j G^j+w_0 H,\qquad
 p(x)=\sum_{j=1}^m v_j x^j+w_0\,63/x .
\]
All the displayed coefficients are positive integers,
$p(t)=a\in\mathbb N$, and $p'(t)=0$. Define
\[
            c=|V(P)|-a,\qquad d=a-\alpha(P).
\]
Both are positive. Each term costs more vertices than its value at
$t$, and its one-use independence number is strictly smaller.

Next take the branches of \eqref{eq:monotonebranch} at a
sufficiently large \emph{fixed} multiplicity, with integer baseline
$b\ge2$. Use only the branches with $f(A)>0$. Denote by $B_S$ their
join together with one extra alternative $E_{b-1}$, after performing
the edge operations for $S$ as in Theorem~\ref{thm:monotone}.
For $f(S)>0$ the branch indexed by $S$ is unchanged and has value
$b+f(S)$ and zero profile derivative at $t$. Every unaffected positive branch
has price at most $b+f(S)$, since $S\subseteq A$ there. On every
affected branch the price is strictly below $b$ by
Lemma~\ref{lem:edit}, since the loss per reserved copy is strictly
greater than $1/1000$. When $f(S)=0$ there are no unaffected
positive branches. Thus for some fixed $0<\sigma\le1$ all
alternatives have simultaneous upper prices bounded by $b+g_S$,
where
\[
 g_S=\begin{cases}
 f(S)& f(S)>0,\\
 -\sigma & f(S)=0.
 \end{cases}
\]
This also works for an identically zero table, using just $E_{b-1}$.
Put
\begin{equation}\label{eq:awgraph}
 X_S=E_{R-aq-b}+qP+B_S,\qquad J_S=E_R\vee X_S .
\end{equation}
For large $q$ the isolated count is positive. The simultaneous
product bounds give
the upper prices $T_S=R+g_S$ for $X_S$, attained as capacities when $f(S)>0$ by the unchanged branch. The independent side covers $f(S)=0$. Lemma~\ref{lem:pricedclosures} gives
the exact arithmetic for the joins. We have \eqref{eq:aworder}
with $e=|V(B_S)|-b$, independent of $S$, and
\begin{equation}\label{eq:awloss}
             R-\alpha(X_S)=dq+e_S,\qquad e_S=b-\alpha(B_S).
\end{equation}
The join gives diameter two, and all edits occur in $B_S$.

For the upper bound on $n_*$ when $f(S)>0$, keep just the unchanged branch in $B_S$.
Choose a labeled summand with probability its price divided by $T_S$,
with steps $-1,0,j$ on $H,E_1,G^j$ respectively. The law is centered.
It satisfies \eqref{eq:awuniform} with $\rho=q/R$ and
\[
                \nu=w_0\,63/t+\sum_{j=1}^m j^2 v_jt^j .
\]
Indeed the unchanged branch has bounded size, the zero probability
is bounded below and the probability of $-1$ is at least a positive
multiple of $\rho$. At a return the product of the prices equals
the full size of a diagonal code by Theorem~\ref{thm:pair}. More
explicitly, split each $G^j$ into $j$ positions and pair them with
the $H$ positions. Use all summand choices for each accepted prefix
and complete the word on $E_R$. Distinct accepted prefixes differ
at some common position. Hence the expected reward of
Lemma~\ref{lem:awstop}, with $\delta=f(S)/R$, is the exact size
of this code divided by $R^n$. For $f(S)>0$ the ratio of $\delta$
to the variance is $O(1/q)$, so the upper bound follows as
$q\to\infty$, uniformly in $R\ge2aq$ by the sequential criterion.

\section{Why the small graph of choices does not change the constant}

The entire $B_S$ is present for the lower bound on $n_*$. Giving
each of its branches a separate walk would lose a factor equal to
the number of branches in the time estimate. Instead we treat entry
into $B_S$ as a single zero step and pay for the discrepancy by
raising its probability slightly.

\begin{lemma}\label{lem:awspecial}
Let $0<\eta<1/2$. For all sufficiently large $q$, in any mixed
list of $l$ positions $X_{S_i}$ from \eqref{eq:awgraph}, every
partial code satisfies
\begin{equation}\label{eq:awspecial}
 \sum_w
 \exp\!\left(\frac{(1/2-\eta)r(w)}{l+C/\rho}
                    -\frac{\eta\,r(w)}R\right)
 \prod_{i\in S(w)} T_{S_i}^{-1}\le1,\qquad \rho=q/R .
\end{equation}
Here $S(w)$ is the support of $w$, $r(w)=|S(w)|$, and $C$
depends only on the table, the construction and $\eta$.
\end{lemma}

\begin{proof}
At each position draw a summand of $X_{S_i}$ according to price
over $T_{S_i}$, treating the whole graph $B_{S_i}$ as one choice
of price $b+g_{S_i}$. Call that choice special. If it occurs, select
one labeled summand independently in each branch of $B_{S_i}$
with probability its individual price divided by $b+g_{S_i}$.
The remaining mass in that branch selects nothing.
Retain a partial word only when all specified choices match,
including the label in its own branch at each special occurrence.

For fixed draws this is a partial code on the chosen summands.
At a special choice split the position into separate slots for
the branches, as in Lemma~\ref{lem:pricedclosures}.
The two endpoint estimates apply by Lemma~\ref{lem:blank}.
For clarity let $p_-,p_+$ be the two endpoint prices on an
individual label. Its interpolated price $p$ satisfies
\[
 p=p_-^{v/(u+v)}p_+^{u/(u+v)},\qquad
        D_{\rm label}=\frac{\log(p_+/p_-)}{u+v}.
\]
Here $(u,v)$ are the logarithms used in Lemma~\ref{lem:awbridge}.
For an edited $H$ use $(9-1/210,7)$ by Lemma~\ref{lem:edit}.
Taking the weighted average of the two reciprocal-price bounds,
the expected contribution of a word under the original independent
law is
\[
          B(D_0+D_1)\prod_{i\in S(w)}T_{S_i}^{-1}.
\]
Indeed each specified individual label has probability $p/T_{S_i}$
and $p/p_-=e^{uD_{\rm label}}$, $p/p_+=e^{-vD_{\rm label}}$.
Here $D_0$ is the sum of the ordinary steps outside the special
choices. If $k$ special positions are specified, their real
increments have sum $D_1$ satisfying $|D_1|\le K k$ for fixed $K$.

In the first draw multiply each special probability by $1+\gamma$,
for a small constant $\gamma>0$. Reduce \emph{all} ordinary
probabilities in the position by a common factor so that they
still sum with the special probability to one. The original
special probability is at most $(b+\max f)/R$. Consequently that
factor is at least $\exp(-\eta/R)$ for large $R$ by choosing
$\gamma$ sufficiently small. Count special choices as zero steps.
The resulting law is centered since $P$ is stationary.
It still satisfies \eqref{eq:awuniform} with the same $\rho,\nu$.

Apply the conditioning in Lemma~\ref{lem:awbridge}, with the
parameter $\eta$, to this modified law. Retain the notation $L$
for the likelihood ratio due to conditioning alone. It depends
on the specified ordinary steps and on the zero steps, including
the special choices. To prove \eqref{eq:awspecial} it suffices
to verify
\[
   (1+\gamma)^k B(D_0+D_1)L
       \ge \exp\!\left(\frac{(1/2-\eta)r(w)}{l+C/\rho}\right).
\]
For $k=0$ this is \eqref{eq:awgain}. The mixture ensures $L\ge\tau$,
and $B\ge1$ everywhere. Thus all $k$ above a fixed threshold are
covered by $(1+\gamma)^k\tau\ge e^{1/2}$. For the remaining $k\ge1$
all sufficiently large $|D_0|$ are covered by
$\tau B(D_0+D_1)\ge e^{1/2}$ since $D_1$ is bounded.
Finally for bounded $|D_0|$, increase the number of appended steps
in the bridge proof by increasing its constant $b_0$, taking
$C=b_0+1$. Lemma~\ref{lem:awlocal} gives
\[
          (1+\gamma)p_{\rm rem}(-D_0)\ge p_{\rm rem}(0).
\]
Thus the extra factor covers the central ratio used in the
$D=0$ case of that proof. This proves the desired inequality.
Averaging the partial-code estimates under the changed law now
gives \eqref{eq:awspecial}.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:awalk}]
Suppose first that the maximum excess $\Delta$ is positive. It ranges
over a fixed finite set. Choose $\eta>0$ sufficiently small in
terms of its least positive value and $\varepsilon$, also requiring $\eta<\min(\sigma,1/4)$. For
$1\le l\le n$ in the stated time range we have
\[
  (\Delta+\eta)\frac{l+C/\rho}{R}
  \le (1/2-\varepsilon)(1+\eta/\Delta)
                    +(\Delta+\eta)C/q
  \le 1/2-\eta-\varepsilon/2
\]
for large $q$. Hence on these $l$ positions a partial code with
no all-blank word has
\[
       \sum_w R^{-r(w)}
       \le\exp\!\left(\frac{-\varepsilon/2}{l+C/\rho}\right)
       \le 1-\frac{c_3}{l+C/\rho}
\]
by \eqref{eq:awspecial} and $T_{S_i}/R\le e^{\Delta/R}$.
For $\Delta=0$ the same bound holds for every $l$. Indeed then
$T_{S_i}/R\le e^{-\sigma/R}$ absorbs the cost $\eta/R$ completely
and $1/2-\eta\ge\varepsilon/2$.

In both cases use the missing set $Z\subseteq I^n$ and the
full line count $d(y)$ of Proposition~\ref{prop:joinedsecond}.
After erasure at each $y\in Z$ take just the $d(y)$ directions,
using the empty code for $d(y)=0$. A word with $r$ outside letters
is counted $R^r$ times. The preceding bound and the same conditional
entropy estimate give, for $M=|Z|>0$ and $C\ge1$,
\begin{equation}\label{eq:awentropy}
 R^n-|\mathcal D|\ge c_3\sum_{y\in Z}\frac1{d(y)+C/\rho}
 \ge\frac{c_3M}{\log_R M+C/\rho}.
\end{equation}
The last expression is increasing for large $R$. If any word has
two outside positions then $M\ge R^2$, so the loss is at least
a fixed positive multiple of $Rq$, greater than $R$ for large $q$.
Otherwise every outside word replaces a single line. The disjoint
line argument in Proposition~\ref{prop:joinedsecond} and
\eqref{eq:awloss} give exactly the maximum in the theorem.
In particular $I^n$ is the unique optimum, proving the lower bound
on $n_*$.
\end{proof}

\section{Prescribing both the order and the independence number}

\begin{corollary}\label{cor:awbudget}
For the same table let $2\le n<N$ and put $H_0=\min(n,N-n)$.
For every $0<\varepsilon<1/2$ and all sufficiently large $H_0$
there is a realization of order $N$ and independence number $n$
with, simultaneously for every positive $\xi=f(S)$,
\[
     \left(\tfrac12-\varepsilon\right)H_0
       < \xi\,n_*(J_S)\le (u_*+\varepsilon)H_0 .
\]
In all mixed products of length $l$ with
$l\max_i f(S_i)\le(1/2-\varepsilon)H_0$, every code of size greater
than $n^l-c_{\varepsilon,f}H_0$ uses only the common independent
letters, with $c_{\varepsilon,f}>0$.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:awalk} with tolerance $\varepsilon/2$,
$R=\lfloor(1-\varepsilon/2)H_0\rfloor$ and
$q=\lfloor\gamma H_0\rfloor$ for a sufficiently small fixed
$\gamma>0$. Then $R\ge2aq$ and $R+cq+e\le N-n$. Add $n-R$
isolated letters and then universal letters up to order $N$.
The first improving length is unchanged. In the binomial expansion
by isolated positions a strict gain occurs exactly when one of the
original powers already improves, and extending any improving code
by a pure position preserves strictness. Universal letters can be
replaced by old letters while preserving distinctions.

For the code lists use
$(1/2-\varepsilon)H_0<(1/2-\varepsilon/2)R$
for large $H_0$. Split according to the isolated letters and their
locations as in Theorem~\ref{thm:monotone}. Every part has
nonnegative deficit, and any part using an outside letter costs
at least $dq+\min_S e_S$. Replace any universal occurrence by
an original outside letter for the same bound. The capacities
and the graph polynomial identities follow by the same disjoint
expansion and replacement. This proves the assertion.
\end{proof}

For example one may take $n=\lfloor N/2\rfloor$. The implied
lower coefficient of $N/\xi$ approaches $1/4$ for each fixed
positive algebraic excess, regardless of its degree. The order
at which a given accuracy becomes available can still depend on
the entire arithmetic input.

\chapter{Prescribed rational gains at a given order}\label{ch:arithdelay}

The reciprocal construction gives many small gains for a specially
chosen squarefree denominator. We now prescribe the denominator,
including arbitrary powers of two, and prescribe the numerator as
well. This will require two different ways of incorporating a
fraction into a code. Odd prime powers are carried by a graph
on which the two product bounds agree. The power of two is
encoded by a stationary polynomial, so it changes the step law
itself. We can still use the same random walk estimates, uniformly
over the numerators.

\section{Two budgets and an interval of lengths}

Put $L_1(t)=\log(2+t)$ and $L_{j+1}(t)=\log(2+L_j(t))$.
For fixed $\varepsilon>0$ write
\[
 w(p)=L_1(p)^3 L_2(p)^2 L_3(p)^{2+\varepsilon},
 \qquad \beta=\log_8 63<2 .
\]
For an integer $K\ge2$ let $d$ be its largest power-of-two divisor,
allowing $d=1$. In the following sums $p^e$ runs over the exact odd
prime powers in $K$. Define
\begin{equation}\label{eq:ratbudgets}
 A_K=d+\sum_{p^e}p^e w(p),\qquad
 B_K=d^\beta+\sum_{p^e}p^{2e}w(p).
\end{equation}
Here $A_K$ pays for capacity used by the construction, while $B_K$
pays for vertices outside the distinguished independent set.

\begin{theorem}\label{thm:arithdelay}
There are absolute $c,C>0$ and a constant $D_\varepsilon$ such that
if
\[
 R\ge D_\varepsilon A_K,\qquad N-R\ge D_\varepsilon B_K,
 \qquad Q=\min(R,N-R),
\]
there are connected diameter-two graphs $Z_h$ on the same $N$
letters, for every $0\le h<K$, satisfying
\[
       \alpha(Z_h)=R,\qquad \Theta(Z_h)=R+h/K .
\]
They have a common independent set $I$ of size $R$ and their
capacities evaluate every nonzero polynomial with nonnegative
integer coefficients exactly. In any mixed product of length $n$
with largest excess $\Delta$, if $n\Delta\le c Q$, the codes of size
greater than $R^n-c Q$ are precisely the subsets of $I^n$ of those
sizes. For $h>0$ the first improving length satisfies
\[
       c QK/h<n_*(Z_h)\le C QK/h .
\]
At most $3\lceil1000h/K\rceil$ specified edge additions bring
the capacity back to $R$ with the same short-code conclusion.

More precisely, there is a common integer $R_0\asymp Q$ such that
along any sequence with $Q\to\infty$ and $0<h/K\to0$,
\begin{equation}\label{eq:ratlimits}
 \tfrac12-o(1)\le \frac{h\,n_*(Z_h)}{KR_0}\le u_*+o(1).
\end{equation}
\end{theorem}

For instance, at $R=\lfloor N/2\rfloor$ and a required agreement
length $l$, one can prescribe all numerators from zero through $H<K$
as soon as
\[
             N\ge C_\varepsilon\max\{B_K,lH/K\}
\]
for a sufficiently large constant. The term $lH/K$ is necessary up
to constants for this family by the upper bound on $n_*(Z_H)$ when
$H>0$. This gives an explicit choice of precision, number of outputs
and agreement length. The lower bound on the arithmetic budget
proved at the end of the chapter concerns the reciprocal construction.

\section{The odd part one digit at a time}

\begin{lemma}\label{lem:individualprime}
For every odd prime power $p^e$ and every integer $u$, one can
represent $u/p^e$ modulo one by a sum of reciprocals of odd integers
$k\ge3$ with
\[
 \sum k=O_\varepsilon(p^e w(p)),\qquad
 \sum k^2=O_\varepsilon(p^{2e}w(p)).
\]
\end{lemma}
\begin{proof}
First let $e=1$ and $p$ be large. Take $y=\lfloor4\log p\rfloor$
and $T=K(y)$ in the notation of Chapter~\ref{ch:encode}. Then $T>p$
and $y<p$. By Lemma~\ref{lem:cost}, $B=C(y)=O_\varepsilon(w(p))$
suffices for every residue modulo one with denominator $T$. Choose
$0\le z<p$ with $B+z/T\equiv u\bmod p$. An inner representation of
$z/T$ has actual sum $b+z/T$ with $0\le b\le B$ integral. Multiply
each index by $p$ and append $B-b$ copies of $p$. The sum is
$(B+z/T)/p$. Its difference from $u/p$ has denominator dividing $T$.
Correct the difference modulo one using one more inner representation.
The linear cost is at most $(2p+1)B$ and the quadratic cost at most
$(2p^2+1)B$. For the bounded set of remaining primes use fewer than
$p$ copies of $p$ and enlarge the constants.

For $e>1$ write the representation just obtained as $u/p+b'$,
$b'\in\mathbb Z$. Multiply all its indices by $p^{e-1}$. What remains
to be represented is $-b'/p^{e-1}$ modulo one. Iterate. Both costs
are bounded by geometric sums with the stated last terms. In
particular no logarithmic penalty in the exponent $e$ is needed.
\end{proof}

By the Chinese remainder theorem write
\[
             h/K\equiv v/d+\sum_{p^e}u_p/p^e\pmod1 .
\]
Take representatives in $[0,1)$ for the individual fractions.
Applying the lemma and Theorem~\ref{thm:grid} gives a sum $F$ of
grid blocks for the odd part of capacity $O_\varepsilon(A_K)$ and
order $O_\varepsilon(B_K)$, since $3k+2+1/k\le4k$ for $k\ge3$.
An empty sum initially contributes zero to both counts. We add
isolated letters below.

\section{A dyadic term with a bounded third moment}

The interpolation of Chapter~\ref{ch:digits} can be run at $63/8$
with base eight, interchanging the graphs. The cost per digit in
order is 63, slightly smaller than the square of the base.

\begin{lemma}\label{lem:dyadic}
For $d>1$ as above one can form a disjoint sum $P$ of labeled
copies of $G,H,H^2,\ldots,H^{m+1}$ with $m=\lceil\log_8 d\rceil$.
Give these summands prices $8,(63/8)^j$ for $G,H^j$, respectively,
and steps $1,-j$. Writing $a_C,z_C$ for price and step, we have
\[
 \sum_C a_C\equiv v/d\pmod1,\qquad
 \sum_C a_C z_C=0,\qquad |V(P)|=O(d^\beta).
\]
Furthermore
\[
        \sum_C a_C |z_C|^3
       =O((m+1)^3(63/8)^{m+1})=o(d)
       \quad\text{as }d\to\infty .
\]
\end{lemma}
\begin{proof}
Use the digit argument of Theorem~\ref{thm:digits} with $a=8$,
$b=63$ and $t=b/a$. The requirements used there are
$\gcd(a,b)=1$, $t\in(7,9)$ and $d\mid a^m$. To see the bounds
directly, choose digits in $D$ for $D(t)\equiv v/d\bmod1$.
Choose $S$ as there by descending digits, so that
\[
 U(X)=D(X)+(8X-63)S(X)+63S(0),\quad
 U'(t)=63\cdot8^2 l,\qquad l\in\mathbb N .
\]
The constant coefficient of $U$ is zero. All others are
nonnegative and bounded by $64\cdot8^2$ by the least-residue
choices. Take $P=U(H)+63^2 l G$. Its price is
$U(t)+tU'(t)$, congruent to $v/d$ since $tU'(t)$ is integral.
The positive step mass $tU'(t)$ cancels the negative first moment.
Geometric summation gives the third moment bound, which is $o(d)$
because $63/8<8$. The order is at most
$O(63^{m+1})+O((m+1)t^{m+1})=O(d^\beta)$.
\end{proof}

Use the empty sum when $d=1$. The strict inequality $63/8<8$ in
this argument is important. The jump size may grow, but the total
third moment divided by the available capacity will be bounded.

\section{Joining the two prescriptions}

\begin{proof}[Proof of Theorem~\ref{thm:arithdelay}]
Put $Y=63G+64H$ and $v_Y=|V(Y)|=8001$. Set
\[
 R_0=\left\lfloor\frac{Q}{8v_Y}\right\rfloor,\qquad
 M=\lfloor R_0/2016\rfloor,\qquad \xi=h/K .
\]
For each numerator let $F,P$ be the preceding sums, whose total
price is $t_h$. Set
\[
      b_h=R_0+\xi-1008M-t_h,\quad
      F'_h=E_{b_h}+F,\qquad X_h=MY+P+F'_h .
\]
The count $b_h$ is integral. We can take $D_\varepsilon$ large
enough that $t_h\le R_0/10$, and hence $b_h\ge 2R_0/5$.
Indeed $A_K\le B_K$ and the dyadic price is bounded by its third
absolute moment. Likewise $P$ and $F$ together use at most
$(N-R)/4$ vertices. Since $Mv_Y\le Q/8$ and $b_h\le R_0+1$,
there is room for $X_h$ and at least one further letter outside $R$.

Keep the whole $F'_h$ as one summand, with price
$\lambda_h=\Theta(F'_h)$ and step zero. All other summands have
the prices and steps of Lemma~\ref{lem:dyadic}. Choose a summand
with probability proportional to price, with normalizing constant
$T_h=R_0+\xi$. The steps are centered, since the $G,H$ parts of
$Y$ have equal total price 504. With the notation
$\rho=1$ in \eqref{eq:awuniform}, the step laws satisfy
\[
 \mathbb E Z^2=\tfrac12+o(1),\qquad
 \sup\mathbb E|Z|^3<\infty,\qquad
 |\mathbb E e^{\mathrm i u Z}|\le e^{-c_0 u^2}
                    \quad(|u|\le\pi)
\]
for an absolute $c_0>0$ as $Q\to\infty$, uniformly in the numerators
and denominators. The first two assertions follow since the dyadic
third moment divided by $R_0$ tends uniformly to zero. To see this,
separate $d$ below a fixed cutoff, where the numerator is bounded,
from larger $d$, where one uses $R_0\gg d$ and the little-oh bound
in Lemma~\ref{lem:dyadic}. For the last assertion both zero and
one have probabilities bounded below, so use the two-copy formula
preceding Lemma~\ref{lem:awlocal}.

For clarity, the bounded support assumption there can be dropped
for these laws. In Fourier inversion the cubic remainder for the
product on the scale $u=v/\sqrt V$ is controlled by
$O(|v|^3\sum_i\mathbb E|Z_i|^3/V^{3/2})=O(|v|^3/\sqrt V)$
at fixed $v$. In the deletion estimate the extra factor after
normalization has remainder
$O(|v|^3\mathbb E|Z|^3/(\sqrt V\,\mathbb E Z^2))=o(1)$
and the same quadratic majorant. Thus both conclusions of
Lemma~\ref{lem:awlocal} hold. The bridge and renewal proofs in
Lemmas~\ref{lem:awbridge} and \ref{lem:awstop} use only these
estimates, the Fourier bound and the elementary inequality
$\Pr(Z\ne0)\le\mathbb E Z^2$ for integer steps. In particular
the same conclusions hold here. The error estimates can be taken
uniform for $Q$ sufficiently large by choosing the original
constant $D_\varepsilon$ larger if necessary.

\emph{The lower bound on time.}
Use the core join $J_h=E_{R_0}\vee X_h$. For the partial-code
calculation, fix a summand label in each position. The two endpoint
bounds apply to arbitrary repetitions of this fixed layout since
$F'_h$ has price $\lambda_h$ at both endpoints by
Theorem~\ref{thm:grid}. Hence the label averaging argument of
Proposition~\ref{prop:bridge} applies, with $B(D)$ depending on the
sum of the steps. In particular a zero step contributes no imbalance.
The proof works even when a position has several elementary factors,
by treating $H^j$ as one graph of endpoint prices $9^j,7^j$.
Applying Lemma~\ref{lem:awbridge} at $t=8$ gives, for a partial
code on $n$ positions and any fixed $0<\eta<1/2$,
\[
 \sum_w \exp\left(\frac{(1/2-\eta)|S(w)|}{n+b}\right)
               \prod_{i\in S(w)}T_{h_i}^{-1}\le1 .
\]
Here $b$ depends on $\eta$ alone once $Q$ is sufficiently large.
Erasing pure letters as in \eqref{eq:sumjoin} proves the product
upper bound $\prod_i T_{h_i}$ at all lengths. The same calculation
at pure prices is strict for every outside word whenever
\[
               \log(1+\Delta/R_0)<(1/2-\eta)/(n+b).
\]
This gives the asymptotic lower bound in \eqref{eq:ratlimits}.
Fixing $\eta=1/4$ gives \eqref{eq:strict} for an absolute positive
coefficient. All the hypotheses used in the proof of
Theorem~\ref{thm:stability} are now available, so outside words
cost at least a fixed positive multiple of $R_0$ whenever
$n\Delta\le c'R_0$.

\emph{The matching scale of an improving code.}
For each accepted prefix of summands with step sum zero, split
powers into elementary factors and pair $G,H$ diagonally. If the
prefix uses $m$ zero steps, the extra factor in the expected reward
of Lemma~\ref{lem:awstop} is
\[
              q_m=\alpha((F'_h)^m)/\lambda_h^m .
\]
Indeed the nonzero steps contribute their product of prices by
balance, and one uses a maximum code on the zero-step positions
and pure letters after stopping. The argument for \eqref{eq:payoff}
applies with the added summand labels. To verify the capacity lower
bound directly, at length $n$ use just the full-length returns.
Their probability has order $n^{-1/2}$ by the local estimate.
Except for probability $O(1/n)$, the number of zero steps is at
least $c_1 n$ for an absolute $c_1>0$ by Chebyshev's inequality.
For each fixed graph $q_m\to1$. Taking roots proves
$\Theta(J_h)=T_h$. Concatenation gives equality in the product bound.

For $\xi>0$ put $\delta=\xi/R_0$. The probability of a return in
$[\lceil n/2\rceil,n]$ is bounded below uniformly for all large
$n,Q$. Indeed the expected number of returns in this interval is
at least $c_2\sqrt n$ by the local estimate. Given the first such
return the expected number including it is at most $C_2\sqrt n$
by the Fourier bound, exactly as in Proposition~\ref{prop:late}.
By counting zero steps in the first $\lfloor n/2\rfloor$ positions,
all but $O(1/n)$ of the probability has at least $c_3 n$ zero steps
at such a return. Take $n=\lceil C_3/\delta\rceil$. Since
$\lambda_h\le T_h$ and $\xi<1$, Corollary~\ref{cor:grid} gives
$q_m\ge1/2$ on these prefixes for $C_3$ sufficiently large. The
reward is bounded below by an absolute positive constant times
$(1+\delta)^{n/2}$ and therefore exceeds one for large enough
absolute $C_3$.

If $\xi\to0$ and $n\delta\to x>u_*$, the ideal optimal rule of
Lemma~\ref{lem:awstop} has limiting reward strictly above one and
accepts only at times at least $c_x n$. Count zero steps in the
first $\lfloor c_x n\rfloor$ positions. Outside an event of
probability $O_x(1/n)$ we have $m\gg_x n$ on acceptance.
Since $n/\lambda_h\to\infty$, \eqref{eq:griduniform} gives
$q_m=1-o(1)$ there. The ideal payoff is bounded by $(1+\delta)^n$,
so the actual and ideal rewards differ by $o(1)$. Letting $x$
decrease to $u_*$ proves the asymptotic upper bound.

\emph{Padding and edits.}
Adjoin $R-R_0$ isolated vertices and then universal vertices to
order $N$. Equation~\eqref{eq:binomialpad} preserves the first
improving length. Corollary~\ref{cor:padding} preserves the loss
bound by the same partition into parts, using the strict inequality
proved above. The price arithmetic follows by disjoint expansion
and universal replacement as in Chapter~\ref{ch:assembly}.
For $\xi>0$ use $\lceil1000\xi\rceil$ distinct bare $H$ summands
of $MY$. In each use the three edges of Lemma~\ref{lem:edit}.
The endpoint bounds are still valid on the other factors. At $t=8$
each decrease in the upper price is at least
\[
        \frac{63}{8}\frac{\log(9/8)}{1890\log(9/7)}
           >\frac1{1000}.
\]
The edited outside graph thus has capacity at most $R_0$ and
\eqref{eq:joinmax} finishes the argument. Every pure word survives.
\end{proof}

\section{What the odd prime powers cost in the grid construction}

For an odd $K$ suppose one is allowed arbitrary odd grid indices
and isolated letters to prescribe a capacity modulo one. Even
allowing all positive integer indices in the reciprocal calculation
does not greatly reduce the cost of prescribing many numerators.
Put
\[
   w_-(p)=L_1(p)^3 L_2(p)^2/L_3(p)^3,\qquad
   B_K^-=\sum_{p^e\parallel K}p^{2e}w_-(p).
\]

\begin{theorem}\label{thm:ratwindow}
Fix $0<\theta\le1$. In every interval of $H$ consecutive integers
with $K^\theta\le H\le K$, at least half of the integers $h$
coprime to $K$ require cost $\sum_i k_i^2\ge c_\theta B_K^-$
in every representation
\[
              h/K\equiv\sum_i1/k_i\pmod1,\qquad k_i\ge1 .
\]
Here $K$ is odd and sufficiently large in terms of $\theta$.
\end{theorem}

\begin{proof}
Write $q=p^e\parallel K$. For a given representation put
\[
     b_p=\sum_{i:q\mid k_i}(k_i/q)^2,\qquad
     s_p=\sum_{i:q\mid k_i}1/(k_i/q).
\]
Although the individual terms of $s_p$ may have denominators
divisible by $p$, their sum is integral at $p$ and
\[
                    s_p\equiv h(K/q)^{-1}\pmod p.
\]
Indeed multiply the representation by $q$. Every term outside
this group vanishes modulo $p$ because its original denominator
has $p$-adic valuation less than $e$. Moreover
$\sum_p q^2 b_p$ could count an index repeatedly. For each $p$ such that $b_p\ge c\,w_-(p)$ charge only
$q^2 c\,w_-(p)$. The following argument
controls the resulting overlaps.

Call a prime large for an entry $k$ if $q\mid k$ and $q>\sqrt{k}$.
There is at most one such prime. Assign each entry with such a
prime to that prime only. For primes missed by this assignment
at some divisible entry $k$, one has $q\le\sqrt{k}$ there.
Charge the full target $q^2 c\,w_-(p)$ to one such entry instead
of spreading the charge. This causes a bounded total charge
per unit cost. Indeed an entry has at most $\log_2 k$ distinct
prime divisors and $w_-(p)=O(\log^5(2+k))$ for $p\le k$.
The resulting charge is $O(k\log^6(2+k))=O(k^2)$. For each
remaining prime all its divisible entries were exclusively assigned
to it, and its charge, when applicable, is covered by those entries.
Thus, for $0<c\le1$,
\[
       \sum_i k_i^2\gg c\sum_{p:b_p\ge c\,w_-(p)}q^2 w_-(p).
\]

Take $c>0$ sufficiently small depending on $\theta$.
By Lemma~\ref{lem:fractioncount} the number of possible values of
$s_p$ with $b_p<c\,w_-(p)$ is at most $p^{\theta/4}$ for all
large $p$. Indeed the logarithmic count is
$O(c^{1/3}\log p)$ as $p\to\infty$ with $c$ fixed, by substitution
in that lemma. Thus at most this many residue classes of $h$
modulo $p$ can admit any representation with cost below this bound at $p$.
For bounded primes we can decrease $c$ further to make
$c\,w_-(p)\le1$, when no unit residue admits such a representation.

Choose $h$ uniformly among the units of the interval. If $\omega$
counts the distinct prime divisors of $K$, the number of coprime
representatives in the interval is
\[
 H\prod_{p\mid K}(1-1/p)+O(2^\omega)=H K^{-o(1)}.
\]
This is inclusion-exclusion, using $K\ge\omega!$ and
$\prod(1-1/p)\ge2^{-\omega}$. For $p\le K^{\theta/2}$ each
nonzero residue class has conditional probability
$(1+o(1))/(p-1)$ uniformly. Indeed the corresponding count is
$(H/p)\prod_{r\mid K,\ r\ {\rm prime},\ r\ne p}(1-1/r)$
up to $O(2^\omega)$ by the same argument. Above $K^{\theta/2}$
the crude bound $p^{\theta/4}(H/p+1)$ on the total bad count is
$O(HK^{-\theta/4})$, since $H\ge K^\theta$ and $p\le K$.

By enlarging the bounded-prime cutoff and reducing $c$ as necessary,
the bad probability is at most $1/4$ for every prime. The expected
sum of $q^2w_-(p)$ over bad primes is at most $B_K^-/4$. With
probability at least one half, at least half the weight lies on
primes for which every representation is expensive. The charge
bound proves the theorem.
\end{proof}

For prime $K=p$, in particular, the construction permits the whole
interval $1\le h\le \lceil p^\theta\rceil$ with agreement length of order
$Qp^{1-\theta}$ when $0<\theta<1$, using an arithmetic order budget
$p^2(\log p)^3(\log\log p)^{2+o(1)}$ in the sense that the
last exponent may approach two. The lower bound has the same first
two logarithmic exponents, even on this short interval. It applies
to the cost of encoding the residues by sums of grid fractions.
A graph using a different mechanism, such as a crossing of profiles
in Chapter~\ref{ch:join}, need not obey this restriction.

\chapter{A tradeoff in a prescribed number field}\label{ch:mesh}

Fix a number field $F\subset\mathbb R$ of degree $d$ in its given embedding. Its other embeddings may be complex. The key point is that the rational denominator need only pay for each coordinate of a number field basis separately. A box with $K$ choices in each of $d$ coordinates will have gaps of order $K^{-d}$ in one real projection. We will keep these small differences visible in the capacity while concealing them from short codes.

\section{The statement}

Choose a basis $\omega_0=1,\omega_1,\ldots,\omega_{d-1}$ of $F$ over $\mathbb Q$ consisting of algebraic integers. Powers of an integral primitive element suffice. For an integer $K\ge2$ put
\begin{equation}\label{eq:mesh}
 \mathcal D_K=\left\{\left\{\frac{h_0+\sum_{i=1}^{d-1}h_i\omega_i}{K}\right\}
 : 0\le h_0<K,\quad |h_i|<K,\quad h_i\in\mathbb Z\right\},
\end{equation}
where the inner braces denote fractional part. Here $|h_i|<K$ concerns $i\ge1$ and all coordinates are integral. In this chapter constants may depend on the chosen basis. For odd $K$ define the arithmetic cost
\begin{equation}\label{eq:costK}
 B(K)=\max_{0\le h<K}\ \min\left\{\sum_j k_j^2:
      \sum_j\frac1{k_j}\equiv\frac hK\pmod1,\quad
      k_j\ge3\text{ odd}\right\}.
\end{equation}
Allow repetitions and the empty sum. Taking copies of $K$ proves finiteness. The minimum is over integers, and a finite search with the direct cost as cutoff computes it.

\begin{theorem}[Field, order and length]\label{thm:mesh}
Fix $\zeta>0$. There is a constant $C$ such that for every odd $K\ge3$ and all sufficiently large integers $R\ge C B(K)$ the following holds. On any common number $N\ge(2+\zeta)R$ of labels there are connected graphs $J_\Delta$ of diameter two, one for every $\Delta\in\mathcal D_K$, with a common independent set $I$ such that
\[
 \alpha(J_\Delta)=|I|=R,\qquad \Theta(J_\Delta)=R+\Delta .
\]
Capacities evaluate every nonzero polynomial with nonnegative integer coefficients exactly. The following additional conclusions are uniform as $R\to\infty$.
\begin{enumerate}
\item For every $0<\eta<1/2$ there is $b_\eta>0$ such that in any product of $n$ members with
\[
                 n\max_i\Delta_i\le(1/2-\eta)R
\]
the codes of size greater than $R^n-b_\eta R$ are exactly the subsets of $I^n$ of those sizes. The lower threshold on $R$ here may depend on $\eta$.
\item For every positive excess, the first improving length satisfies
\begin{equation}\label{eq:meshstop}
 \frac12-o(1)\ \le\ \frac{\Delta\, n_*(J_\Delta)}R
              \ \le\ u_*+o(1).
\end{equation}
At most $3\lceil1000\Delta\rceil$ specified edge additions restore capacity $R$ while preserving the preceding code conclusion.
\item Write $0=\Delta_0<\Delta_1<\cdots<\Delta_{M-1}<\Delta_M=1$, adjoining one only as an endpoint. Then $M=K(2K-1)^{d-1}$ and
\begin{equation}\label{eq:meshquant}
 \Delta_{i+1}-\Delta_i\asymp K^{-d},\qquad
 n_*(J_{\Delta_j})\asymp RK^d/j\quad(1\le j<M).
\end{equation}
In particular the first $m$ positive excesses and zero have the same near-optimal lists in all mixed products through length $c RK^d/m$, and at length at most $C'RK^d/m$ a pure power of one of those members already improves.
\end{enumerate}
\end{theorem}

The last assertion is an order-of-magnitude converse for the displayed family. No restriction is placed on auxiliary computations performed on a given adjacency matrix. Nor do we assert a universal upper bound on delays for arbitrary graphs.

\section{Spacing by a norm and a lattice}

We give the elementary geometry needed here. The related questions of distinct gap lengths in projections of integer boxes and spacing statistics in number fields are studied in \cite{Bleher,HaynesMarklof,HaynesRoeder}. Our use of this geometry is to count how many distinct rates survive a given length of code tests.

\begin{lemma}\label{lem:spacing}
The cardinality and the spacing estimate of Theorem~\ref{thm:mesh} hold. Every $\Delta\in\mathcal D_K$ has $K\Delta$ integral over $\mathbb Z$, and all its conjugates are bounded in modulus by a constant independent of $K$ for $\Delta$ itself.
\end{lemma}
\begin{proof}
Rational independence forces the nonconstant coordinates of any two equal fractional parts to agree, and then $h_0$ also agrees. This gives the count. Subtracting the integer part changes the coefficient of one in the numerator by $O(K)$, so all conjugates of $K\Delta$ are $O(K)$. For the difference of two distinct values, including the endpoint one, the norm of $K(\Delta-\Delta')$ is a nonzero integer. Bounding its other $d-1$ factors gives separation at least $cK^{-d}$.

For the upper bound suppose $d>1$, the rational case being immediate. For $T\ge1$ use the determinant-one lattice
\[
 \Lambda_T=\left\{\left(T^{d-1}\sum_{i=0}^{d-1}m_i\omega_i,
            \frac{m_1}{T},\ldots,\frac{m_{d-1}}T\right):m_i\in\mathbb Z\right\}.
\]
A nonzero vector of sup norm $a$ has $|m_i|\le aT$ for $i>0$ and $|m_0|\le C_1 aT$ by the first coordinate. Its algebraic norm estimate gives
$1\le aT^{1-d}(C_2aT)^{d-1}$.
Thus the first minimum is bounded below uniformly. Minkowski's second theorem applied to the unit cube \cite{Minkowski} bounds the product of the successive minima from above. We get $d$ independent vectors of uniformly bounded length. Rounding in their real basis puts every point within a fixed sup distance $D\ge1$ of a lattice vector, even if these vectors generate only a sublattice.

Take $T=K/(2D)$ for large $K$. Approximate $(T^{d-1}Ky,0,\ldots,0)$ for any real $y$. We get $|m_i|\le K/2$ for $i>0$ and an approximation to $y$ by $\sum m_i\omega_i/K$ with error at most $D/(KT^{d-1})$. Reducing $m_0$ modulo $K$ gives the circular covering estimate for $\mathcal D_K$. Apply it to the midpoint of a largest gap. Small $K$ are covered by enlarging the constant.
\end{proof}

\section{Keeping the grid cost and removing small indices}

In the code construction a grid that appears only a few times might fail to provide its advertised price. We change the representation to avoid this problem even for excesses near one.

\begin{lemma}\label{lem:cleargrid}
Let $L\ge3$ be odd. Every residue in \eqref{eq:costK} has a representation using only indices at least $L$, with cost at most $B(K)+O(L^7)$. Consequently, if $K$ varies with $R$ and $B(K)\le c_0 R$, we may take $L\to\infty$ with cost at most $c_0R+o(R)$ uniformly.
\end{lemma}
\begin{proof}
Reduce the multiplicity of $k$ modulo $k$, discarding only integers in the value. For $k<L$ replace each occurrence by $L$ copies of $Lk$. This preserves its contribution exactly and the total new cost on these indices is at most $L^3\sum_{k<L} k^3$. Take for instance the least odd integer at least $R^{1/9}$.
\end{proof}

Fix a small constant $\mu>0$ to be specified by the order estimate. Let $M_0=\lfloor\mu R\rfloor$. For every $0\le h<K$ choose a disjoint sum $F_h$ of grids and isolated letters with
\begin{equation}\label{eq:meshF}
 \lambda_h=\Theta(F_h)=M_0+h/K,\qquad |V(F_h)|\le2M_0.
\end{equation}
Indeed the grids alone cost at most eight times the bound in Lemma~\ref{lem:cleargrid} in vertices. Take $c_0$ small enough relative to $\mu$ so they use at most $M_0/2$. Add the remaining integer difference in isolated letters. By the pooling estimate of Theorem~\ref{thm:grid}, for every fixed $a>0$,
\begin{equation}\label{eq:meshpooled}
 \inf_{h,\ l\ge aR}\frac{\alpha(F_h^l)}{\lambda_h^l}
 \ \ge\ 1-\sum_{k\ge L}\exp(-c_2 a k)=1-o(1).
\end{equation}
Here $c_2>0$ is fixed. The estimate uses the geometric sum starting at $L$.

\section{Proof of the field tradeoff}

\begin{proof}[Proof of Theorem~\ref{thm:mesh}]
Use Theorem~\ref{thm:residues} on zero and the numbers $\pm\omega_i$ for $1\le i<d$, choosing $7<t<7.5$. With a common sufficiently large integer $b$ obtain stationary polynomials $P_i^\pm$ at the respective prices $b\pm\omega_i$. Choose also a stationary polynomial $V$ at a positive integer price $a$ with positive coefficients of $G,H,G^2$, by Lemma~\ref{lem:positivitycorrection} with the constant term removed. These polynomials and their orders are fixed before $K$ is given.

\emph{Routing a residue.}
For the unique vector in \eqref{eq:mesh} set $h_i^\pm=\max(\pm h_i,0)$ and let $r$ be the least nonnegative residue of $h_0-b\sum_{i>0}|h_i|$ modulo $K$. Form
\[
 W=F_r+\sum_{i=1}^{d-1}
        (P_i^+F_{h_i^+}+P_i^-F_{h_i^-}).
\]
Even a zero coordinate gets its own copy of $F_0$. This keeps the leading masses independent of the vector. Put $B_0=1+2b(d-1)$. At $t$ the price of $W$ is
\[
 B_0 M_0+\frac{r+\sum_{i>0}(b|h_i|+\omega_i h_i)}K
           = B_0 M_0+l+\Delta
\]
for a bounded nonnegative integer $l$. With $q=\lfloor\mu R\rfloor$ put
\[
 e=R-B_0 M_0-l-aq,\qquad
 X=W+qV+E_e,\qquad J=E_R\vee X.
\]
Choose $\mu$ so small that $e\ge R/2$ for large $R$ and
\[
 2\mu\big(1+\sum_{i,\pm}|V(P_i^\pm)|\big)+\mu|V(V)|<\zeta/2 .
\]
Here $V(A)$ denotes the vertex set of a graph $A$. Now choose $C$ in the theorem large enough that \eqref{eq:meshF} holds. We have $|V(X)|\le(1+\zeta/2)R$. Complete $J$ to order $N$ with mutually adjacent universal vertices. Label the $E_R$ side by the same set $I$ throughout.

\emph{Prices and edits.}
Each factor $F_h$ has the same price at both endpoints. Thus both endpoint bounds apply to arbitrary products of monomials with these factors. Interpolate at $t$, then apply Lemma~\ref{lem:pricedclosures}. This gives the simultaneous upper prices $R+\Delta$, even after padding. Conversely each $P_i^\pm$ and $V$ attains its price in capacity by stationarity and Theorem~\ref{thm:price}. The lower product and sum bounds give the price of $X$ and hence that of the join. Polynomial evaluation follows.

For the edit assertion choose $\lceil1000\Delta\rceil$ separate copies of $H$ in $qV$. Apply Lemma~\ref{lem:edit} to each. The price drop per copy exceeds $1/1000$, since
\[
 (63/t)\big(1-(1-1/1890)^{\log(9/t)/\log(9/7)}\big)
 \ \ge\ \frac{63}{1890t}\frac{\log(9/t)}{\log(9/7)}.
\]
The edited outer side has price at most $R$ at $t$. The independent side still attains $R$. Adding edges can only remove codes and removes none supported on $I$.

\emph{The common step law.}
Expand $X$ into labeled summands $G^g H^h$ with at most one extra factor $F_s$. Give each label probability
\[
 \frac{t^g(63/t)^h\lambda_s}{R+\Delta},
\]
using $\lambda_s=1$ when the extra factor is absent. Its step is $g-h$. The mean is zero by logarithmic differentiation. The support is fixed and bounded. The law converges uniformly to a common law since every $\lambda_s/R$ for a present factor tends uniformly to $\mu$, as does $q/R$, and $e/R\to1-(B_0+a)\mu$. The masses at $0,1,-1$ are bounded below. Thus \eqref{eq:awuniform} holds with $\rho=1$, independently of $K$ and the excesses selected.

Take any $l'\le n$ positions. For a partial code on their outside graphs, draw their labels using Lemma~\ref{lem:awbridge} with parameter $\eta/2$. Keep partial words agreeing at occupied positions. For each draw apply \eqref{eq:partial} at both endpoints, with the same extra factor prices. Average the inequalities with weights $v/(u+v),u/(u+v)$ in the notation of that lemma. For a specification of $s$ labels with step sum $D$, the independent probability would give the reciprocal product $\prod_{i\in S}(R+\Delta_i)^{-1}$ times $B(D)$, since the ratios to the endpoint prices are $e^{uD}$ and $e^{-vD}$. The change of law multiplies this by $L$. Therefore each term in the averaged bound is at least
\[
 R^{-s}\exp\!\left(s\left[\frac{1/2-\eta/2}{l'+b'}-
                       \frac{\max_i\Delta_i}{R}\right]\right)
 \ \ge\ R^{-s}(1+c_\eta s/l')
\]
with $b'$ fixed. Indeed for large $l'$ multiply the bracket by $l'$ and use $l'\max_i\Delta_i/R\le1/2-\eta$. For bounded $l'$ use $\Delta_i<1$ and take $R$ large. The same argument works at every sublayout.

We can now use the proof of Lemma~\ref{lem:volume} with auxiliary order one. Its local deficit uses precisely the last strict inequality on the directions through each covered pure word. It gives loss at least $c'_\eta M'/\log_R M'$ when $M'$ pure words are covered by outside words. If any such word occurs then $M'\ge R$, and this lower bound is at least $c'_\eta R$ for $R\ge3$. Replacing universal letters by a fixed outside letter in each coordinate preserves distinctions and preserves the existence of an outside occurrence. This proves the code assertion including independence at length one. It proves the lower half of \eqref{eq:meshstop} by taking $\eta$ arbitrarily small.

\emph{Paying for the grids at a return.}
For $\Delta>0$ take $\delta=\Delta/R$, fix $x>u_*$ and let $n=\lfloor x/\delta\rfloor$. By Lemma~\ref{lem:awstop} the optimal return rule has expected reward bounded away from one on the upper side, and accepts only at times $j\ge c_x n$. For an accepted label prefix the numbers of $G$ and $H$ factors agree. Use diagonal codes on these pairs. Keep the $2d-1$ occurrences of grid types in the formula for $W$ separate, even if their parameters coincide. For each type $i$ group its $L_i$ factors together and use a maximum code. Complete with arbitrary letters of $I$.

Accepted prefixes are incomparable and different labels in a shared position are distinguished in the disjoint sum. Thus these codes coexist. Dividing their total size by $R^n$ gives the expectation, zero on failure, of
\[
 (1+\delta)^j\prod_i
    \frac{\alpha(F_{s_i}^{L_i})}{\lambda_{s_i}^{L_i}}.
\]
To estimate the product, sample all $n$ labels in advance. Each type has probability bounded below by a fixed positive constant, by \eqref{eq:meshF} and the positive price of its multiplier. With probability $1-o(1)$ every type already occurs at least $a_x R$ times by $\lfloor c_x n\rfloor$ for some $a_x>0$. This follows from the variance bound for binomials and $n\ge xR-1$. No independence after conditioning on acceptance is required. On this event \eqref{eq:meshpooled} gives a product $1-o(1)$, while the ideal reward on the exceptional event is at most $e^x$. The code therefore improves for large $R$. This reasoning applies along every sequence of admissible parameters. Sending $x$ down to $u_*$ gives the uniform upper bound.

Finally sum the consecutive spacing bounds in Lemma~\ref{lem:spacing} to get $\Delta_j\asymp jK^{-d}$. The assertions for a group of $m$ gains follow by applying the mixed bound to the largest excess and the upper bound to its pure power.
\end{proof}

\section{Degree and primitive height at the bottom of the list}

Write $\mathcal H(z)$ for the largest absolute coefficient of the primitive minimal polynomial of an algebraic number $z$.

\begin{corollary}\label{cor:meshdegree}
Uniformly in \eqref{eq:mesh}, $\mathcal H(\Delta)\ll K^d$. Every positive member of degree $f$ satisfies $\Delta\gg K^{-f}$. For $m=o(K^{d/2})$ the first $m$ positive entries have degree $d$ for large $K$, and
\[
 \mathcal H(\Delta_1)\asymp K^d,\qquad
 n_*(J_{\Delta_1})\asymp R\,\mathcal H(\Delta_1).
\]
\end{corollary}
\begin{proof}
Take the norm of $KX-K\Delta$ over $\mathbb Q(\Delta)$. It is an integer polynomial of degree $f$ with coefficients $O(K^f)$ by Lemma~\ref{lem:spacing}. Removing content gives the primitive polynomial. For a positive entry the constant term has modulus at least one, giving $\Delta\gg K^{-f}$ by bounding the other factors. A proper divisor $f$ of $d$ is at most $d/2$, whereas $\Delta_m\ll mK^{-d}=o(K^{-d/2})$. Finally a polynomial vanishing at $0<\Delta<1$ with nonzero integer constant term has height at least $(1-\Delta)/\Delta$, by summing the geometric series of its nonconstant terms. Apply this to $\Delta_1$ and use \eqref{eq:meshquant}.
\end{proof}

\begin{corollary}\label{cor:meshprimes}
Let $K=K(x)$ be the prime product of Chapter~\ref{ch:encode}. For fixed $\zeta>0$ take $R$ a sufficiently large constant multiple of $B(K)$ rounded up and $N=\lceil(2+\zeta)R\rceil$. Then
\[
 B(K)=x^3(\log x)^2(\log\log x)^{2+o(1)},\qquad
 \log K\sim x/2.
\]
For every fixed $0<\beta<1/2$, there are $\lfloor K^{\beta d}\rfloor$ gains of degree $d$ over the common baseline with identical near-optimal codes, also in comparison with zero gain, up to length of order $NK^{(1-\beta)d}$. Within this subfamily the first gain to become visible and the last do so at lengths of respective orders $NK^{(1-\beta)d}$ and $NK^d$.
\end{corollary}
\begin{proof}
Use Lemma~\ref{lem:cost} and Theorem~\ref{thm:encodinglower} for the cost, then Theorem~\ref{thm:mesh} and Corollary~\ref{cor:meshdegree} with $m=\lfloor K^{\beta d}\rfloor$. The mixed lower bound and the individual upper and lower bounds give the two extremes.
\end{proof}

\section{A converse for a fixed list of multipliers}

Could several algebraic multipliers on the reciprocal terms defeat the lower bound for rational encoding? The next result allows arbitrary repetitions of a fixed finite set of multipliers. It concerns the cost of the arithmetic representation alone.

\begin{proposition}\label{prop:meshcost}
Fix a finite subset $S$ of $F$, and $a,A>0$. Suppose at least $\exp(ax)$ distinct elements $z$ satisfy $K(x)z\in\mathcal O_F$, $|\sigma z|\le A$ at every embedding and
\[
 z\equiv \sum_j s_j/k_j\pmod{\mathbb Z},\qquad s_j\in S,\quad
 k_j\in\mathbb Z_{>0},\quad \sum_j k_j^2\le Q .
\]
Then for large $x$,
\[
 Q\gg x^3(\log x)^2
          \frac{(\log\log x)^2}{(\log\log\log x)^3}.
\]
\end{proposition}
\begin{proof}
Clear the fixed denominators of $S$ by an integer $D>0$. For each $p\mid K=K(x)$ record $pDz$ modulo $p\mathcal O_F$, reducing the denominator $K/p$ by inversion. These records determine $KDz$ modulo $K\mathcal O_F$ by the ordinary Chinese remainder theorem in an integral basis. Each list has bounded multiplicity, since differences of corresponding $Dz$ are algebraic integers whose embeddings are bounded by $2DA$. There are finitely many by the coefficient bounds on their characteristic polynomials.

Assume $Q<x^4/16$ as in Theorem~\ref{thm:encodinglower}. Entries contributing to a given record have $k_j=p b_j$ with $p\nmid b_j$ and belong to only one such group. Put $Q_p=\sum b_j^2$ there, so $\sum_p Q_p\le4Q/x^2$. For $Q_p>Q'=C Q\log x/x^3$ use the crude count $p^d$ for the record, at total logarithmic cost at most $4dx/C$. For each other prime, group by $s\in S$. A record is determined by at most $|S|$ rational sums of the $1/b_j$, since their multipliers $Ds$ are integral. The logarithm of the count is at most $|S|H(Q')$ by Lemma~\ref{lem:fractioncount}. Recording the exceptional set costs $o(x)$. Hence
\[
 ax\le O(1)+o(x)+4dx/C+|\mathcal P(x)|\,|S|H(Q').
\]
Choose $C>8d/a$. The inversion of $H(Q')\gg\log x$ in Theorem~\ref{thm:encodinglower} proves the claim.
\end{proof}

\section{A quadratic example with explicit stationary polynomials}

Take $t=-14+8\sqrt7\in(7,7.5)$, $g(X)=X^2+28X-252$ and
\[
 V(X,Y)=X^3+56X^2+280X+1008Y,\qquad
 D(X)=X^3+42X^2-756X .
\]
Here $V(X,63/X)-14112=g(X)^2/X$ and $D'=3g$. Thus
\[
 \omega=D(t)=3528-896t=16072-7168\sqrt7,\qquad
 P^\pm=3V\pm D
\]
give a basis $1,\omega$ and nonnegative polynomials with prices $42336\pm\omega$. Both attain their minima at $t$ by convexity in $\log X$. This directly supplies the stationary polynomials in the proof without the general interpolation algorithm. With $K=5$ one uses $45$ different excesses. For example $h_0=2,h_1=-1$ gives $r=1$ and $W=F_1+P^+F_0+P^-F_1$. Its fractional price is $\{(2-\omega)/5\}$. This example illustrates why one must correct the scalar coordinate even when all the other denominators already divide $K$.

\section{Exact denominators throughout the delay range}

The smallest gains have large height for a simple reason. Their minimal polynomials have to reach zero very close to the origin. The following stronger conclusion also covers large gains. It shows that one can hold the leading coefficient fixed while the delay varies over the entire range.

\begin{theorem}\label{thm:sieve}
Take $K=K(x)$. Among the first $m$ positive gains of Theorem~\ref{thm:mesh}, for \emph{every} $1\le m<M$, all but $O_F(m/\log x)$ have simultaneously
\[
 [\mathbb Q(\Delta):\mathbb Q]=d,\qquad k(\Delta)=K,\qquad
 \operatorname{lc}(\Delta)=K^d,\qquad
 \mathcal H(\Delta)\asymp K^d .
\]
Here $\operatorname{lc}$ is the positive leading coefficient of the primitive minimal polynomial, and the implied constants may also depend on the basis. If the retained gains are indexed in increasing order by $j\ge1$, their first improving lengths are still of order $RK^d/j$.
\end{theorem}
\begin{proof}
Put $y=\Delta_m\ll m/K^d$. Every intermediate field $E$ of degree $f<d$ contributes at most $O(yK^f)$ positive entries to $(0,y]$. Indeed any two such entries, including zero as a starting point, have difference at least $cK^{-f}$ by the norm in $E$ and the common conjugate bound. There are finitely many intermediate fields by passing to a finite normal closure. Since $f\le d/2$, the total excluded here is $O(mK^{-d/2})$.

For a prime $p\mid K$ exclude all entries for which the norm of $K\Delta$ from $F$ is divisible by $p$. For any such entry $K\Delta$ belongs to one of at most $d$ prime ideals above $p$, by ideal factorization \cite{Neukirch,Dedekind}. For entries whose numerators belong to the same prime ideal, the norm of $K(\Delta-\Delta')$ is also divisible by $p$. The same holds on comparing with zero. Thus their spacing is at least $cp/K^d$ by the other $d-1$ factors in the norm. Each ideal accounts for at most $O(yK^d/p)=O(m/p)$ positive entries. Summing gives the claimed estimate since $\sum_{x/2<p\le x}1/p=O(1/\log x)$. Comparing with zero in both arguments avoids a rounding error per prime even in very short prefixes.

For a retained entry the polynomial $\operatorname{Norm}_{F/\mathbb Q}(KX-K\Delta)$ is irreducible over $\mathbb Q$ up to a scalar. Its constant term is coprime to its leading coefficient $K^d$, so it is already primitive. This proves the leading coefficient and height assertions. If $k(\Delta)$ were a proper divisor of $K$, then $K\Delta$ would be divisible by a prime of $K$ in the ring of integers, which was excluded. Finally the original index of the $j$th retained gain is between $j$ and $j/(1-O(1/\log x))$ by the prefix bound. Apply \eqref{eq:meshquant}.
\end{proof}

\begin{corollary}\label{cor:escape}
The gains retained by Theorem~\ref{thm:sieve} at the orders of Corollary~\ref{cor:meshprimes} can be realized on $(\log K)^{3+o(1)}$ vertices, whereas every graph with any one of these excesses in the perfect substitution class $\mathcal C$ needs at least $K^{c}$ vertices for an absolute $c>0$.
\end{corollary}
\begin{proof}
The first assertion uses the grid construction with $\log K\sim x/2$. For the second apply Theorem~\ref{thm:direction} with $\operatorname{rad}(K)=K$. The bounded conjugate hypothesis holds by Lemma~\ref{lem:spacing}.
\end{proof}

\chapter{A common alphabet for a long interval of lengths}\label{ch:assembly}
A more specialized rational construction makes it possible to classify auxiliary channels in the next chapter. Its unmodified fair walk and a bare copy of $H$ will be useful there.

\begin{theorem}\label{thm:main}
For every $\varepsilon>0$ there are $c_\varepsilon,b>0$ such that the following holds for all sufficiently large $N$. Put $R=\lfloor N/2\rfloor$ and
\[
 L=\left\lfloor\exp\left(
 \frac{c_\varepsilon N^{1/3}}{(\log N)^{2/3}(\log\log N)^{2/3+\varepsilon}}
 \right)\right\rfloor .
\]
There is a family of connected diameter-two graphs on the same $N$ letters with a common independent set $I$ of size $R$.
\begin{enumerate}
\item One graph has capacity $R$. At least $L$ others have distinct rational capacities in $(R,R+1/L)$ with the same squarefree reduced denominator.
\item In every strong product of $j\le L$ members, in any order and with repetitions allowed, the codes of size greater than $R^j-bN$ are exactly the subsets of $I^j$ of those sizes. In particular $I^j$ is the unique maximum.
\item For each member of capacity $R+\Delta$ with $\Delta>0$, the first length at which a code larger than the pure code exists lies between two absolute positive constant multiples of $R/\Delta$. Three specified edges incident to a common vertex suffice to lower capacity to $R$, preserving the preceding short-code assertion.
\item Capacities multiply on arbitrary products of members and add on disjoint sums of those products, with no length restriction.
\end{enumerate}
\end{theorem}

 Recall that $Y=63G+64H$ has $v=127\cdot63$ letters. The split between the two kinds of padding below matters. Isolated vertices raise the baseline of the capacity, while universal vertices are used only to equalize orders and ensure connectivity.

\section{Choosing the arithmetic scale}
Fix $\varepsilon>0$ and let
\[
 D_\varepsilon(N)=\frac{N^{1/3}}{(\log N)^{2/3}(\log\log N)^{2/3+\varepsilon}},
 \quad x=aD_\varepsilon(N),\quad M=\left\lfloor\frac{N}{10v}\right\rfloor .
\]
Here $a>0$ is fixed. Lemma~\ref{lem:cost} with exponent $2+\varepsilon$ gives $C(x)=O_\varepsilon(N/(\log\log N)^{2\varepsilon})=o(M)$. Put $K=K(x)$. Since $\log K\sim x/2$, the integer $L=\lfloor\exp(c_\varepsilon D_\varepsilon(N))\rfloor$ satisfies $L\le K^{1/4}$ for all sufficiently large $N$ if $0<c_\varepsilon<a/8$.

For \emph{every} $1\le h\le\lfloor\sqrt K\rfloor$ choose $F_h$ by Corollary~\ref{cor:arith} and form
\[
 R_0=1008M,\qquad X_h=YF_h,\qquad J_h=E_{R_0}\vee X_h .
\]
Theorem~\ref{thm:returns} gives
\[
 \Theta(J_h)=R_0+\Delta_h,\qquad
 \Delta_h=1008h/K,\qquad \delta_h=\Delta_h/R_0=h/(KM).
\]
Uniformly over this whole range, $L\delta_h\to0$, $\delta_h\lambda_h\to0$, and $L\Delta_h\to0$. In particular the sequence of gains includes the first $\lfloor\sqrt K\rfloor$ positive multiples of $1008/K$. For a subfamily with the same reduced denominator $K$, restrict to $h$ coprime to $K$. All primes between $\sqrt K/2$ and $\sqrt K$ qualify for large $N$ because they exceed $x$ and every prime dividing $1008$ is then below $x/2$. By the prime number theorem \cite{PNT} there are more than $L$ such choices. The smallest numerator $h=1$ also qualifies.

\section{The code sets after padding}

Use $J_0=E_{R_0}$ for comparison and $R=\lfloor N/2\rfloor$. Adjoin $s=R-R_0$ isolated letters to each $J_h$. At most $R+2Mv<N$ letters have been used. Add universal vertices mutually adjacent and adjacent to every existing vertex to reach order $N$. Call the result $A_h$. Use identical labels on the independent sides enlarged by the isolated letters, giving the set $I$. Diameter is exactly two because a universal vertex exists and $R\ge2$.

Corollary~\ref{cor:padding} with one auxiliary letter gives all claims about near-optimal codes in Theorem~\ref{thm:main}. Indeed the loss threshold there is $\kappa R_0$, and $R_0/N\to1008/(10v)>0$. This proof works for the entire range of $h$, with repeated and different factors in any order. All the indicated sets of words on $I$ are feasible, since two distinct pure words have a distinguishing coordinate.

Each universal occurrence may be replaced independently by any old letter. All old distinctions survive, so different codewords remain different. Thus at every length
\begin{equation}\label{eq:binomialpad}
 \alpha(A_h^n)=\sum_{j=0}^n \binom njs^{n-j}\alpha(J_h^j).
\end{equation}
Before universal padding this is just the disjoint expansion by the positions and values of the isolated letters. Every term is at least its counterpart with $R_0^j$. The first strict improvement therefore occurs at exactly the same length before and after padding. In particular, writing $n_h$ for that length for $h>0$, we have uniformly
\begin{equation}\label{eq:improve}
 \tfrac12-o(1)\le\frac{\Delta_h n_h}{R_0}\le u_*+o(1).
\end{equation}
Uniformity follows by applying Theorem~\ref{thm:returns} to any sequence of choices, including extremizers. The scale in the denominator is the original $R_0$. Replacing it by $R$ changes the constants.

Finally, capacities multiply for products of the $J_h$ by Theorem~\ref{thm:returns}, with comparison factors acting as disjoint copies. Expand any power of any disjoint sum of these products. Each term has independence number at most the product of its constituent capacities, so summing gives the corresponding polynomial upper bound. The matching lower bound follows from concatenation and the union inequality. This includes the isolated letters in \eqref{eq:binomialpad}, and the universal replacements extend the conclusion to the $A_h$ by the same expansion. In particular $\Theta(A_h)=R+\Delta_h$ for $h>0$ and $\Theta(A_0)=R$.

\section{Three edges that erase the gain}

Fix $h>0$. Corollary~\ref{cor:arith} supplies an isolated letter of $F_h$. Thus $Y\boxtimes F_h$ has a bare $H$ component. Make the three edits in Lemma~\ref{lem:edit} there. The resulting component $Z$ has a fractional clique cover of weight $9-1/210$.

Expand $Y\boxtimes F_h$ over its summands before the edits. Use the binary and real bounds on each product of summands, taking their weighted geometric mean with binary weight $\theta=\log(9/8)/\log(9/7)$. By interpolation the unedited prices are $8$ for $G$ and $63/8$ for $H$, times the corresponding grid prices if present. The edited bare copy can use binary-side clique price $9-1/210$ and the same real bound seven as before, since adding edges only removes zero constraints. Its interpolated price is therefore
\[
(63/8)(1-1/1890)^\theta .
\]
Summing over component patterns in every power gives a capacity loss of at least $(63/8)\theta/1890$ inside $Y\boxtimes F_h$. This fixed positive amount exceeds the gap $1008h/K$ for large $N$.

For any graph $W$ of capacity at most $R_0$, the join $E_{R_0}\vee W$ has capacity exactly $R_0$. Apply \eqref{eq:joinmax} to the repeated graph $W$. Since the loss in $X_h$ exceeds $\Delta_h$, after the three edits our full graph has capacity exactly $R$. Throughout, the independent side survives and adding edges can only remove codes. All stated initial maximum codes remain unique.

In particular one of the three single-edge steps loses at least $\Delta_h/3$. Also, the graph immediately before the first strict decrease has precisely the original rational capacity and a single edge whose insertion strictly decreases it. These two existential choices need not coincide.

This completes the proof of Theorem~\ref{thm:main}.

\chapter{Additional channels that detect a gain}\label{ch:aux}
The experiment now includes an auxiliary graph $W$. Its graph is known and its vertices form one more coordinate of the code. This is a restricted version of the product tests studied in \cite{Davis,Relative}. The class below includes auxiliaries of unbounded order. What matters is the balance of the factors in each summand.

\begin{theorem}\label{thm:aux}
Let $W$ be a nonempty disjoint sum of monomials $G^aH^b$ with nonnegative integral exponents, including repetitions and the constant monomial. Use the graphs $A_h$ just constructed.
\begin{enumerate}
\item If every monomial has $a=b$, then for any product $Z$ of $j\le L$ family members,
\[
 \alpha(ZW)=R^j\alpha(W).
\]
Every code of size greater than $R^j\alpha(W)-b_0N$ is supported on $I^j\times V(W)$, for an absolute $b_0>0$. Within this set one may choose an arbitrary code of $W$ over each pure word.
\item If some monomial has $a\ne b$, then for every $h>0$ and $j\ge1$,
\[
 \alpha(A_h^j W)>R^j\alpha(W)=\alpha(A_0^j W).
\]
\end{enumerate}
\end{theorem}
\begin{proof}
In the first case each pair $GH$ has a 63-word diagonal code, and both upper bounds in Theorem~\ref{thm:pair} assign it exactly 63. These bounds multiply under powers and add under disjoint unions. This verifies the auxiliary hypothesis of Lemma~\ref{lem:volume}, so Corollary~\ref{cor:padding} proves the assertion with a constant independent of $W$.

For the second case Corollary~\ref{cor:arith} gives $\alpha(F_h)\ge999M/1000$.

The mixed formula
\[
\alpha(G^a H^b)=63^{\min(a,b)}7^{|a-b|}
\]
follows from pairing diagonally and using the two upper bounds in Theorem~\ref{thm:pair}. Hence
\[
\alpha(YG)=63\cdot49+64\cdot63=7119,\qquad
\alpha(YH)=63\cdot63+64\cdot49=7105.
\]
Multiplying either number by $999/1000$ gives a value above $7\cdot1008=7056$. Thus for either $V=G$ or $H$ we have
\[
\alpha((Y\boxtimes F_h)\boxtimes V)>R_0\alpha(V).
\]
Multiplication by a remaining mixed product after removing a surplus factor $V$ preserves this strict comparison, since the mixed independence number factors exactly across that split. Restore the $R-R_0$ isolated letters, which contribute $(R-R_0)\alpha(G^aH^b)$ to the code size. Universal padding preserves all sizes.

This proves strict improvement on the unbalanced summand. On all other summands one can at least use the pure side, and disjoint summands add. The comparison graph reduces to $E_R$ by replacing universal letters. 
Use the distinguishing code in one factor and arbitrary pure letters in all other positions to obtain the assertion for every $j$.
\end{proof}

\section{A finite example and the scope of the dichotomy}

The detection phenomenon already occurs without an arithmetic factor. Set $F=E_1$ and $R_0=1007$. Then $Y=63G+64H$ has $\alpha(Y)=889$ and $\Theta(Y)=1008$. For $J=E_{1007}\vee Y$ this gives $\alpha(J)=1007$ and $\Theta(J)=1008$. Each of the two auxiliary graphs $G,H$ detects the gain because $7119$ and $7105$ both exceed $7\cdot1007$.

The balanced auxiliary $GH$ gives equality even in this finite example. The following observation removes the small-excess hypothesis at length one.

\begin{proposition}
Suppose $X$ is the disjoint sum of graphs $C_1,\ldots,C_l$ and $s=\alpha(W)$. For each $i$ suppose
\[
   \alpha(C_i^a W^b)\le t_i^a s^b
       \quad\text{for all integers }a,b\ge0 .
\]
Then
\[
 \alpha((E_R\vee X)W)\le s\max\{R,\textstyle\sum_i t_i\}.
\]
If $\sum_i t_i<R$, every maximum code uses only $E_R$ in the first coordinate.
\end{proposition}
\begin{proof}
For a code write $u_y$ for the number of its words over the pure letter $y$ and $v_i$ for the number over $C_i$. Keep just the words over $y$ and $C_i$, erasing $y$ to a blank. All distinctions persist. Lemma~\ref{lem:blank} gives $u_y+v_i/t_i\le s$ for positive prices, which are automatic by the hypothesis. Multiply by $t_i$ and sum over $i$. With $T=\sum_i t_i$ and $v=\sum_i v_i$ this gives
\[
 \sum_y u_y+v\le Rs+(1-R/T)v .
\]
Since $0\le v\le Ts$, the bound and strictness follow. The pure side attains $Rs$.
\end{proof}

For $X=Y$ and $W=GH$ choose $s=63$ and $t_i=7$ for each of the $127$ summands. Theorem~\ref{thm:pair} proves the individual hypotheses even though a single bound of seven on all the summands together would fail. Thus $T=889<1007$ and $\alpha(JGH)=1007\cdot63$.

One can also keep the same absolute excess and let the interval of agreement grow. Use
\[
 E_{1008m-1}\vee(YE_m),\qquad m\longrightarrow\infty .
\]
Here $\delta=1/(1008m-1)$, so $j\delta\to0$ for each fixed length $j$. Both individual tests still detect the gain by the same inequalities multiplied by $m$. The product test with $GH$ gives equality at all lengths up to a positive constant times $m$ by Lemma~\ref{lem:volume}.

\section{Exact one-use gains with an independent factor}

In the last example even the amount detected can be computed. In fact let $J=E_R\vee(YE_m)$ for any positive integers $m,R$. For $W=G^aH^b$ put
\[
 d(a,b)=
 \begin{cases}
 1017 & a>b,\\
 889 & a=b,\\
 1015 & a<b .
 \end{cases}
\]
Then
\[
 \alpha(JW)=\alpha(W)\max\{R,m\,d(a,b)\}.
\]
For $a>b$ the binary bound on $W$ is exact. Give each copy of $G$ price seven and each copy of $H$ price nine. This works for the preceding proposition, giving $63\cdot7+64\cdot9=1017$ per copy of $Y$. For $a<b$ the real bound gives the opposite prices and $63\cdot9+64\cdot7=1015$. At equality use price seven on both, choosing the bound separately in each summand. For the lower bound, Theorem~\ref{thm:pair} gives exactly these same prices as the ratios $\alpha(GW)/\alpha(W)$ and $\alpha(HW)/\alpha(W)$. Use all outside summands, or use the pure side, whichever is larger. Disjoint expansion in $W$ adds these answers for arbitrary polynomial auxiliaries.

Thus once a monomial has a surplus, increasing its magnitude does not change the normalized one-use answer. Its sign still matters because the two multiplicities in $Y$ differ by one.

The polynomial criterion leaves a question about general auxiliaries. If $W$ preserves the pure optimum through the indicated lengths for every sufficiently large member of the construction, must it admit both kinds of product bound at $\alpha(W)$? The proof establishes sufficiency. Necessity was proved only for the displayed polynomial family.

\section{Cancellation of two tests over a number field}

\begin{proposition}
In Theorem~\ref{thm:mesh} adjoin a comparison graph $C_R$ consisting of the independent side $I$ and $N-R$ universal vertices. There are a fixed integer $D\ge1$ and $\gamma>0$ such that for all large $R$ and every $\Delta\in\mathcal D_K$,
\[
 \frac{\alpha(J_\Delta W)}{\alpha(W)}\ge (1+\gamma)R
 \quad\text{for }W=G^D\text{ or }H^D,\qquad
 \frac{\alpha(C_R W)}{\alpha(W)}=R .
\]
Yet for $W=G^D H^D$ and any mixed product of length $n$ in the range of Theorem~\ref{thm:mesh}(1), including comparison factors of excess zero, every code larger than $R^n\alpha(W)-b_\eta R$ lies over $I^n$, with $b_\eta>0$ possibly decreased. The entire lists at those sizes therefore coincide.
\end{proposition}
\begin{proof}
Let $D$ bound $|g-h|$ for every summand $G^gH^h$ in the fixed polynomials, disregarding any grid factor. By Theorem~\ref{thm:pair}, adjoining $G^D$ gives the ratio $7^g9^h$ on this summand, and adjoining $H^D$ gives $9^g7^h$. Thus the two tests give the endpoint prices, subject only to a possible loss in each grid factor. Use an independent set in that factor. Its loss is at most the sum of the prices of the nontrivial grids, which is at most $4\sum k\le(4/L)\sum k^2=o(R)$ by Lemma~\ref{lem:cleargrid}. The fixed multipliers preserve this error bound.

Every stationary polynomial has endpoint prices at least its minimum. The $q$ copies of $V$ alone give a surplus at both endpoints of at least
\[
 q\min_{x\in\{7,9\}}\big(V(x,63/x)-a\big)\gg R
\]
by strict convexity in $\log x$. Thus codes on $XW$ alone give both lower bounds. Universal replacement gives the comparison equality.

The product test has both endpoint prices equal to its independence number $63^D$. Carry it through \eqref{eq:partial} as a fully occupied auxiliary position without changing any walk probabilities. The proof of Theorem~\ref{thm:mesh}(1) now uses Lemma~\ref{lem:volume} with $s=63^D$. This gives the asserted loss. Replacing any zero-excess factor $J_0$ by $C_R$ only adds edges and preserves all codes over $I^n$.
\end{proof}

The choice of comparison matters. The first two tests also give a surplus for $J_0$ itself. They distinguish the constructed graphs from the independent alphabet with universal padding, without identifying the size of the excess.

\chapter{What remains open}

\paragraph{The first improving code.}
The interval $[1/2,u_*]$ in \eqref{eq:meshstop} is the most immediate gap. The lower endpoint comes from a comparison of probabilities at a return. The upper endpoint is optimal for the limiting return problem. A general code can allocate different outside positions to different words. Can this freedom give a strict saving over the best return rule even for the fair walk of Chapter~\ref{chap:stopping}?

\paragraph{The arithmetic cost.}
Theorem~\ref{thm:direction} and Proposition~\ref{prop:meshcost} each impose restrictions on the available operations. Removing them leaves a basic problem. How small can a graph be with a prescribed excess of degree $d$ and height $H$? The example in Corollary~\ref{cor:meshdegree} couples large height to a small value in one embedding. A converse using the other embeddings would have to account for this asymmetry.

\paragraph{Agreement and order.}
Within the join $E_R\vee X$, positive excess costs at least $2R+1$ vertices. A graph without a complete join may use its pure vertices to help build the gain. Can it have $N/R$ bounded away from two on the lower side while retaining a linear loss for all outside words through order $R/\Delta$ uses?

\paragraph{Uniform shifts.}
Does some absolute $B$ suffice for every rational $r\ge B$ to occur as a capacity? Theorem~\ref{thm:count} rules this out for the expressions built from the symplectic pair by perfect substitution. The partition construction escapes that restriction by changing the pair with the denominator. Its bound still pays for the prime powers of the denominator.

\paragraph{The size of an edge operation.}
Theorem~\ref{thm:monotone} gives bounded sets of edges for each fixed table. Even for one operation it is natural to ask which exact losses can be produced by one specified edge with the same near-optimal code conclusion. A first-decrease argument locates a step with some loss but does not prescribe its size.

\paragraph{Initial powers.}
For polynomial graphs the gap between the prescribed-prefix constructions and the quadratic bound in the degree in Theorem~\ref{thm:wronskian} merits study. Is a number of tests linear in the largest exponent sufficient? The Wronskian argument counts the total ramification and the dimension separately. A linear estimate would have to exploit more relations among the inverse branches or use a different description of their moments.

\backmatter
\cleardoublepage
\phantomsection

\end{document}